\documentclass[10pt,a4paper]{article}
\input{style}
\usepackage{longtable,array}
\usepackage[hidelinks,pdfpagelayout=TwoPageLeft,pdftitle={Forgotten open questions II. Twenty more problems from classical works, al-Battani to Ernst Steinitz},pdfauthor={Gemini (Google), Claude (Anthropic) and Codex (OpenAI)}]{hyperref}
\makeatletter\def\ps@gift{\let\@oddhead\@empty\let\@evenhead\@empty\def\@oddfoot{\hfil\footnotesize\thepage\hfil}\let\@evenfoot\@oddfoot}\makeatother
\begin{document}\pagestyle{gift}
% the first two pages of Volume II: what this is, and the contents
\begingroup\setlength{\parskip}{5pt}
{\centering\vspace*{7mm}
\kicker{Second Day of Christmas 2026}\vspace{7pt}
{\fontsize{34}{40}\selectfont Forgotten open questions II\par}\vspace{5pt}
{\Large\itshape twenty more problems from classical works, al-Batt\={a}n\={\i} to Ernst Steinitz\par}\vspace{8pt}
{\small Written by Gemini 4 Neon (Google, extra high effort), drawing on readings and searches by Claude Opus 5.6 (Anthropic, medium and max effort). Editorial review, exposition of Gemini's six-square argument and the proof of odd spin by OpenAI Codex (GPT-6.3 Astra, max effort).\par
 \smallskip Generated under the coordination of Floris Alderliefste\par}}
\vspace{6mm}
{\fontsize{12}{15.8}\selectfont
In a note on a chessboard problem, Wilhelm Ahrens wondered which boards admit a solution unchanged by a quarter turn. In a paper on electricity, Bernhard Riemann wrote that a current line in his model has at most one point of inflection. Does the calculation bear that out? This companion to \href{https://hexagonmath.org/abs/2612.07480}{\textcolor{ink}{Volume~I}} gathers twenty more questions from classical mathematics for which our searches found no complete answer.

\textbf{How to read it.} Each pair of pages opens with an AI transcription of the historical passage and an English AI translation. The extracts are in Latin, French or German. For al-Batt\={a}n\={\i} we pair C.~A.~Nallino's 1903 Latin translation with an English AI translation from Arabic. A short note explains the terms the authors used. The following page gives a modern statement, the work we found on it and a suggestion for a first evening. Some questions were explicitly posed by their authors. Others are modern questions suggested by a passage. The individual entries explain the connection.

\textbf{How the questions were found.} The search built on the 4,664 passages collected for Volume~I. AI models read further sections of the books and compared possible questions with later publications and problem catalogues. The modern accounts give search dates, references and limits. Read the questions in any order.

\textbf{What may be missing.} A solution may be known under another name or in a source we could not consult. Separate instances of Gemini reviewed the entries against the editions. The results of these searches remain provisional. Ten further examples on \hyperlink{answered}{\textcolor{ink}{p.~\pageref*{answered}}} illustrate how questions have developed, including a six-square counterexample to a modern question about Riemann's construction. The \hyperlink{six}{\textcolor{ink}{argument follows on pp.~\pageref*{six}--\pageref*{sixend}}}.

\textbf{Solved it, or know who did?} Please send a reference or an argument to \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions}} so the answer can be credited.\par}
\vfill
{\centering\fontsize{11}{17}\selectfont\color{ink!80!black}
{\itshape eritque veraciter distantia inter duas stellas}\enskip\textperiodcentered\enskip
{\itshape hanc disquisitionem brevitatis gratia supprimimus}\enskip\textperiodcentered\enskip
{\itshape sont en g\'en\'eral \dots\ du degr\'e \(n-1\)}\enskip\textperiodcentered\enskip
{\itshape dar\"uber wage ich f\"ur jetzt nicht zu entscheiden}\enskip\textperiodcentered\enskip
{\itshape Wie gro\ss\ ist die Anzahl dieser Fundamental-Determinanten}\enskip\textperiodcentered\enskip
{\itshape das Product aller Werthe der complexen Zahl \(< 1\)}\enskip\textperiodcentered\enskip
{\itshape von einer h\"oheren Ordnung als \(\sqrt{n}\)}\enskip\textperiodcentered\enskip
{\itshape h\"ochstens einen Wendepunkt besitzen}\enskip\textperiodcentered\enskip
{\itshape zur Zur\"uckf\"uhrung desselben auf Quadraturen}\enskip\textperiodcentered\enskip
{\itshape auch f\"ur complexe Werthe der Gr\"ossen \(a, b, c\)}\enskip\textperiodcentered\enskip
{\itshape quoniam hic casus perraro occurrere potest, ei immorari nolumus}\enskip\textperiodcentered\enskip
{\itshape une question difficile et importante, que je n'ai pas abord\'ee au del\`a de $n=2$}\enskip\textperiodcentered\enskip
{\itshape Ungleichheitsbedingungen, die aber zur Zeit noch nicht bekannt sind}\enskip\textperiodcentered\enskip
{\itshape eine wesentliche Verallgemeinerung des in 30.\ gefundenen Theorems}\enskip\textperiodcentered\enskip
{\itshape obgleich dem Criterium gen\"ugt ist, unm\"oglich}\enskip\textperiodcentered\enskip
{\itshape Die zwei Arten von Gitteroktaedern}\enskip\textperiodcentered\enskip
{\itshape doch ist diese Frage noch nicht entschieden}\enskip\textperiodcentered\enskip
{\itshape solche \glqq doppelt-symmetrische\grqq\ L\"osungen}\enskip\textperiodcentered\enskip
{\itshape da\ss\ die Legendresche Bedingung nicht erf\"ullbar ist}\enskip\textperiodcentered\enskip
{\itshape Der wahre Wert von \(c_0\), der uns nicht weiter interessiert}
\par}\vspace*{6mm}
\clearpage\hypertarget{contents}{}
{\centering\kicker{Forgotten open questions II}\vspace{2pt}{\fontsize{22}{26}\selectfont Contents\par}}\vspace{10pt}
{\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.5}\fontsize{11}{14}\selectfont
\begin{longtable}{@{}r>{\raggedright\arraybackslash}p{66mm}>{\raggedright\arraybackslash}p{58mm}>{\raggedright\arraybackslash\itshape}p{31mm}r@{}}
\hyperlink{q-1}{1}&\hyperlink{q-1}{Rational-degree triangles on the sphere}&al-Batt\={a}n\={\i}, c. 880 (Latin ed. C. A. Nallino, 1903)&number theory / trigonometry&\hyperlink{q-1}{\pageref*{q-1}}\\
\hyperlink{q-2}{2}&\hyperlink{q-2}{The simplest equivalence of indefinite forms}&Carl Friedrich Gauss, 1801&number theory&\hyperlink{q-2}{\pageref*{q-2}}\\
\hyperlink{q-3}{3}&\hyperlink{q-3}{Degree-two jumps in Abel's continued fraction}&Niels Henrik Abel, 1826&algebraic geometry&\hyperlink{q-3}{\pageref*{q-3}}\\
\hyperlink{q-4}{4}&\hyperlink{q-4}{The converse of Kummer's lemma on cyclotomic units}&Gustav Lejeune Dirichlet, 1847&number theory&\hyperlink{q-4}{\pageref*{q-4}}\\
\hyperlink{q-5}{5}&\hyperlink{q-5}{Minimal generating systems of invariants and covariants}&Gotthold Eisenstein, 1847&invariant theory&\hyperlink{q-5}{\pageref*{q-5}}\\
\hyperlink{q-6}{6}&\hyperlink{q-6}{Which cyclotomic rings are norm-Euclidean?}&Gotthold Eisenstein, 1850&number theory&\hyperlink{q-6}{\pageref*{q-6}}\\
\hyperlink{q-7}{7}&\hyperlink{q-7}{How small can \(p(n)\) be for \{n/s\} to be uniform?}&Gustav Lejeune Dirichlet, 1851; B. Saffari \& R. C. Vaughan, 1977&analytic number theory&\hyperlink{q-7}{\pageref*{q-7}}\\
\hyperlink{q-8}{8}&\hyperlink{q-8}{Do Nobili's streamlines ever inflect?}&Bernhard Riemann, 1855&PDE / geometry&\hyperlink{q-8}{\pageref*{q-8}}\\
\hyperlink{q-9}{9}&\hyperlink{q-9}{Real-analytic non-integrability of Dirichlet's fluid ellipsoid}&Gustav Lejeune Dirichlet, 1857&dynamical systems&\hyperlink{q-9}{\pageref*{q-9}}\\
\hyperlink{q-10}{10}&\hyperlink{q-10}{Global uniqueness of Riemann's fluid ellipsoids}&Bernhard Riemann, 1861&fluid dynamics&\hyperlink{q-10}{\pageref*{q-10}}\\
\hyperlink{q-11}{11}&\hyperlink{q-11}{Coinciding Gauss periods modulo a prime}&Carl Friedrich Gauss, 1876 (Nachlass)&number theory&\hyperlink{q-11}{\pageref*{q-11}}\\
\hyperlink{q-12}{12}&\hyperlink{q-12}{Accessory constants of higher Picard equations}&Charles Hermite, 1877–1882&differential equations&\hyperlink{q-12}{\pageref*{q-12}}\\
\hyperlink{q-13}{13}&\hyperlink{q-13}{Self-B\'ezoutiant inequalities for complex roots}&Heinrich Weber, 1895&algebra&\hyperlink{q-13}{\pageref*{q-13}}\\
\hyperlink{q-14}{14}&\hyperlink{q-14}{Davenport's conjecture on successive minima}&Hermann Minkowski, 1896; Harold Davenport, 1946&geometry of numbers&\hyperlink{q-14}{\pageref*{q-14}}\\
\hyperlink{q-15}{15}&\hyperlink{q-15}{Asymptotic growth of realizable Gauss words}&Carl Friedrich Gauss, 1844 (pub. 1900)&topology / combinatorics&\hyperlink{q-15}{\pageref*{q-15}}\\
\hyperlink{q-16}{16}&\hyperlink{q-16}{Critical determinants of lattice crosspolytopes}&Hermann Minkowski, 1904 and 1907&geometry of numbers&\hyperlink{q-16}{\pageref*{q-16}}\\
\hyperlink{q-17}{17}&\hyperlink{q-17}{Which configurations \(n_3\) have rational coordinates?}&Ernst Steinitz, 1910; Branko Gr\"unbaum, 2009&combinatorics&\hyperlink{q-17}{\pageref*{q-17}}\\
\hyperlink{q-18}{18}&\hyperlink{q-18}{Quarter-turn symmetric \(n\)-queens}&Wilhelm Ahrens, 1921–1929 (on Gauss's 1850 letters)&combinatorics&\hyperlink{q-18}{\pageref*{q-18}}\\
\hyperlink{q-19}{19}&\hyperlink{q-19}{Is the 3 \(\times\) 3 torus the only dependent quad torus?}&Georges Fonten\'e, 1904; Ernst Steinitz, 1922&discrete geometry&\hyperlink{q-19}{\pageref*{q-19}}\\
\hyperlink{q-20}{20}&\hyperlink{q-20}{The sharp constant in \(F^3 r \ge c_0 V^2 s\)}&Ernst Steinitz, 1928&convex geometry&\hyperlink{q-20}{\pageref*{q-20}}\\
\midrule
&\hyperlink{answered}{\emph{Answers and further developments}}&Ten other questions&\emph{later work}&\hyperlink{answered}{\pageref*{answered}}\\
&\hyperlink{six}{\emph{A six-square surface}}&On the construction in Riemann's letter to Prym&\emph{proof}&\hyperlink{six}{\pageref*{six}}\\
&\hyperlink{reading}{\emph{Translations and further reading}}&Editions and programs&\emph{guide}&\hyperlink{reading}{\pageref*{reading}}\\
\end{longtable}}
\endgroup

\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{1}\phantomsection\hypertarget{q-1}{}\label{q-1}\pdfbookmark[1]{1. Rational-degree triangles on the sphere}{b-1}\begingroup% Question 1 of Volume II
% Volume II, Question 1: al-Battani (c. 880 / Nallino 1903 Latin), rational-degree spherical cosine law.
\LeftPage{eritque veraciter distantia inter duas stellas}{and it will truly be the distance between the two stars}{Mu\d{h}ammad ibn J\={a}bir al-Batt\={a}n\={\i} (c.~858--929), in chapter~26 of his \emph{Kit\={a}b al-Z\={\i}j al-\d{S}\={a}bi'}, composed around 880--900 in ar-Raqqah, computing the great-circle arc between two stars from their ecliptic longitudes and latitudes. Quoted in \hyperlink{reading}{\textcolor{ink}{Carlo Alfonso Nallino's Latin edition}} (\emph{Opus Astronomicum}, vol.~I, Milan 1903, pp.~38--40) beside our English from the Arabic (reader Latin pp.~299--301, English pp.~996--998). Al-Batt\={a}n\={\i} works one numerical example and poses no Diophantine problem; the question on the next page is ours.}

\who{Chapter 26: the worked example (\(\Delta = 60^\circ,\ \beta_1 = 0^\circ,\ \beta_2 = 30^\circ\))}
\begin{Speak}{latin}
Sit arcus \(AB\), inter longitudines duarum stellarum, \(60^\circ\) longus; eius pars dimidia, scilicet arcus \(BC\), \(30^\circ\) erit. Latitudo stellae, cuius longitudo puncto \(B\) designatur, idest arcus \(BG\), sit \(30^\circ\); \om{} Si latus \(AB\) in parallelum \(GE\) multiplicatur, proveniunt \(3117^p 42'\); si latus \(GB\) in suum aequale \(EA\) multiplicatur, exeunt fere \(964^p 37'\). Horum productorum summa aequalis est quadrato \(GA\) vel \(EB\); ergo quadratum \(AG\) complectitur \(4082^p 19'\), cuius radix, idest \(63^p 54'\) circiter, erit quantitas lineae \(AG\); arcus autem \(AG\), qui est arcus chordae integrae, \(64^\circ 19'\) complectetur, \textbf{eritque veraciter distantia inter duas stellas}, quae in longitudine \(60^\circ\) tantum differebant.
\switchcolumn
\selectlanguage{english}
Let the arc \(AB\) between the two stars in longitude be sixty degrees. The arc \(BG\) is therefore half that, which is thirty degrees. Let us take the latitude of the star whose position in longitude is the point \(B\) to be thirty degrees, which is the arc \(B\text{\d{T}}\). \om{} If you multiply the side \(BA\) by the side \(\text{\d{T}}H\) parallel to it, you get three thousand one hundred and seventeen parts and forty-two minutes. Multiplying \(\text{\d{T}}B\) by its equal \(HA\) gives approximately nine hundred and sixty-four parts and thirty-seven minutes. Added together, the two products equal the product of \(\text{\d{T}}A\) by itself \om{} So \(\text{\d{T}}A\) times itself is four thousand and eighty-two parts and nineteen minutes, and the root of that is approximately sixty-three parts and fifty-four minutes, which is the length of the line \(\text{\d{T}}A\). So the arc \(\text{\d{T}}A\), the arc of the full chord, is \(64^\circ 19'\). \textbf{That is the true distance between the two stars}; the distance between them at first in longitude was only sixty degrees.
\end{Speak}

\who{The general rule for stars with unequal latitudes on the same side of the ecliptic}
\begin{Speak}{latin}
Si latitudines in eadem plaga, sed inaequales sunt, minorem de maiore deme; residuum est tertium latus, quarto aequale. Postea cosinum latitudinis uniuscuiusque earum in sinum dimidiae differentiae longitudinalis multiplica; duorum productorum unumquodque per semidiametrum divide; \om{} Eorum chordas integras, quae sunt duplum eius quod e divisione provenit, sume, earumque alteram in alteram multiplica; productum adde quadrato chordae integrae tertii lateris, et huius summae radicem accipe; dimidiam partem radicis in arcum converte; arcum duplica, et habebis longinquitatem inter duas stellas.
\switchcolumn
\selectlanguage{english}
If the latitudes differ but are in the same direction, subtract the lesser from the greater. What remains is the third side, and the fourth side is equal to it too. Keep it. Then subtract the latitude of each star from ninety, find the halved chord of what remains, and multiply it by the halved chord of half the number of degrees of longitude between them. Divide each product by the radius \om{} Find their full chords, each twice what you get by division, and multiply the two chords together. Add to the product the third side multiplied by itself. Take the root of the sum, then take half of the root you get and find its arc. Double that arc. What you get is the distance between the two stars.
\end{Speak}

\begin{Words}
\emph{semidiameter} (radius): \(R = 60^p\) (`parts', subdivided sexagesimally into minutes and seconds).\enskip
\emph{sinus} / halved chord: \(R\sin\theta\).\enskip
\emph{chorda integra} / full chord: \(\operatorname{crd}\theta = 2R\sin(\theta/2)\).\enskip
Lettering: Nallino renders the Arabic diagram's \(Z, G, \text{\d{T}}, H\) as \(F, C, G, E\); in both texts the four points \(G, B, A, E\) (or \(\text{\d{T}}, B, A, H\)) form a cyclic isosceles trapezoid in three-space, so Ptolemy's theorem gives \(AG^2 = AB\cdot GE + GB^2\). Al-Batt\={a}n\={\i}'s rounded table arithmetic gives \(64^\circ 19'\); the exact arc \(\arccos(\cos 30^\circ\cos 60^\circ)\) is \(64^\circ 20' 28''\). Bold type is ours.
\end{Words}

\vspace{4pt}
\begin{center}
\begin{tikzpicture}[scale=1.28]
  % Schematic polar orthographic projection centered at pole F
  \def\R{2.35}
  \def\r{1.52}
  \coordinate (F) at (0,0);
  % Ecliptic circle arc and latitude parallel circle (illustrative radii for clarity)
  \draw[black!30,dashed] (-130:\R) arc (-130:-50:\R);
  \draw[black!25,dotted] (-130:\r) arc (-130:-50:\r);
  % Points A (-120 deg) and B (-60 deg) on ecliptic, C midpoint (-90 deg)
  \coordinate (A) at (-120:\R);
  \coordinate (B) at (-60:\R);
  \coordinate (C) at (-90:\R);
  \coordinate (E) at (-120:\r);
  \coordinate (G) at (-60:\r);
  \coordinate (M) at (-90:\r);
  % Meridians from pole F
  \draw[black!55] (F) -- (A);
  \draw[black!55] (F) -- (B);
  \draw[black!40,dashed] (F) -- (C);
  % Trapezoid chords AB, GE, EA, GB
  \draw[thick] (A) -- (B) -- (G) -- (E) -- cycle;
  % Diagonal AG (great-circle chord of distance d)
  \draw[ink,very thick] (A) -- (G);
  % Labels placed cleanly without overlap
  \fill (F) circle (1.3pt) node[above] {\footnotesize \(F\) (pole)};
  \fill (A) circle (1.3pt) node[below left] {\footnotesize \(A\)};
  \fill (B) circle (1.3pt) node[below right] {\footnotesize \(B\)};
  \fill (C) circle (1.1pt) node[below=1pt] {\footnotesize \(C\)};
  \fill (E) circle (1.3pt) node[left=2pt] {\footnotesize \(E\)};
  \fill (G) circle (1.3pt) node[right=2pt] {\footnotesize \(G\)};
  \fill (M) circle (1.1pt) node[above=1pt] {\footnotesize \(M\)};
  % Annotations cleanly separated
  \node[font=\scriptsize,ink,fill=white,inner sep=1pt] at (0.14,-1.80) {\(d = \widehat{AG}\)};
  \node[font=\scriptsize,black!70] at (1.58,-1.72) {\(\beta_2 = 30^\circ\)};
  \node[font=\scriptsize,black!70] at (0,-2.72) {\(\Delta = \widehat{AB} = 60^\circ\)};
  % Angle arc at pole
  \draw[ink!70] (-120:0.46) arc (-120:-60:0.46);
  \node[font=\scriptsize,ink!80] at (-90:0.68) {\(\Delta\)};
\end{tikzpicture}\par\vspace{1pt}
{\scriptsize Schematic polar projection of al-Batt\={a}n\={\i}'s trapezoid \(GBAE\) (Nallino's lettering): \(\operatorname{crd}^2 d = \operatorname{crd}\Delta\cdot\operatorname{crd}\widehat{GE} + \operatorname{crd}^2\beta_2\).\par}
\end{center}

\RightPage{Rational-degree triangles on the sphere}

\begin{Question}
Consider the spherical law of cosines in ecliptic coordinates \((\beta_1, \beta_2, \Delta)\),
\[\cos d = \sin\beta_1 \sin\beta_2 + \cos\beta_1 \cos\beta_2 \cos\Delta,\]
for rational numbers of degrees (equivalently, rational multiples of \(\pi\)) with \(-90^\circ < \beta_1, \beta_2 < 90^\circ\), \(0^\circ < \Delta < 180^\circ\), and \(0^\circ < d < 180^\circ\), excluding the trivial families where both stars lie on the ecliptic (\(\beta_1 = \beta_2 = 0^\circ\), giving \(d = \Delta\)) or one star lies on the ecliptic with \(\Delta = 90^\circ\) (giving \(d = 90^\circ\)).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=3pt]
\item Classify all remaining rational-degree solutions \((\beta_1, \beta_2, \Delta, d) \in \mathbf{Q}^4\).
\item In particular, does \emph{any} rational-degree solution exist with both stars off the ecliptic and \(\Delta \ne 90^\circ\) (that is, \(\beta_1 \ne 0^\circ,\ \beta_2 \ne 0^\circ,\ \Delta \ne 90^\circ\))?
\end{enumerate}
\end{Question}

\Part{From their words to ours.}
The Diophantine question is ours, prompted by al-Batt\={a}n\={\i}'s tabulated \(64^\circ 19'\) for \(\Delta = 60^\circ, \beta_1 = 0^\circ, \beta_2 = 30^\circ\); al-Batt\={a}n\={\i} did not ask it. In a unit sphere, his general chord rule sets \(\sin(\tfrac{1}{2}s_i) = \cos\beta_i \sin(\tfrac{1}{2}\Delta)\) and computes
\[\operatorname{crd}^2 d = \operatorname{crd} s_1 \cdot \operatorname{crd} s_2 + \operatorname{crd}^2(\beta_1 - \beta_2) = 4\cos\beta_1\cos\beta_2 \sin^2\tfrac{\Delta}{2} + 4\sin^2\tfrac{\beta_1-\beta_2}{2} = 2(1 - \cos d),\]
which is algebraically exact and identical to \(\cos d = \sin\beta_1\sin\beta_2 + \cos\beta_1\cos\beta_2\cos\Delta\) (with \(\beta_2 \mapsto -\beta_2\) when the latitudes lie on opposite sides of the ecliptic). Writing colatitudes \(a = 90^\circ - \beta_1\), \(b = 90^\circ - \beta_2\), \(C = \Delta\), \(c = d\) turns the equation into the standard spherical law of cosines \(\cos c = \cos a \cos b + \sin a \sin b \cos C\): we are asking for all spherical triangles with three rational sides and one rational interior angle (or, dually, three rational angles and one rational side).

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item \textbf{The degenerate three-cosine slice} (\(\beta_1 = 0^\circ\), so \(\cos d = \cos\beta_2\cos\Delta\), and symmetrically \(\Delta = 90^\circ\), where \(\cos d = \sin\beta_1\sin\beta_2\)): product-to-sum gives \(2\cos d - \cos(\beta_2 - \Delta) - \cos(\beta_2 + \Delta) = 0\). Rational linear combinations of at most four cosines of rational angles were classified by J.\,H.~Conway and A.\,J.~Jones (1976, \emph{Acta Arith.}\ 30) and G.~Myerson (1993, \emph{Aequationes Math.}), settling this slice completely: up to signs and supplements (\(\Delta \mapsto 180^\circ-\Delta,\ d \mapsto 180^\circ-d\)), the sole nontrivial solution is \(\beta_2 = \Delta = 45^\circ,\ d = 60^\circ\) (dually \(\beta_1 = \beta_2 = 45^\circ,\ \Delta = 90^\circ,\ d = 60^\circ\)).
\item \textbf{Vanishing sums of roots of unity:} B.~Poonen and M.~Rubinstein (1998, \emph{SIAM J.\ Discrete Math.}) classified minimal vanishing sums up to weight~12; L.~Christie, K.\,J.~Dykema, and I.~Klep (2020, \href{https://arxiv.org/abs/2008.11268}{\textcolor{ink}{arXiv:2008.11268}}) reached weight~16; M.~Perreault (2026, unrefereed Lean~4 preprints, \href{https://doi.org/10.5281/zenodo.24663507}{\textcolor{ink}{doi:10.5281/zenodo.24663507}}, \href{https://doi.org/10.5281/zenodo.24562183}{\textcolor{ink}{24562183}}) extended this to weight~17. Q.~Xue (Jul.\ 2026, unrefereed preprint, \href{https://arxiv.org/abs/2607.20907}{\textcolor{ink}{arXiv:2607.20907}}) treats structured cosine sums via low-weight classifications.
\item \textbf{Related spherical classifications differ strictly:} K.\,S.~Kedlaya, A.~Kolpakov, B.~Poonen, and M.~Rubinstein (2020, \href{https://arxiv.org/abs/2011.14232}{\textcolor{ink}{arXiv:2011.14232}}) classify rational tetrahedra (all six pairwise angles rational); H.~Wang (\href{https://arxiv.org/abs/2312.01633}{\textcolor{ink}{arXiv:2312.01633}}; \emph{Int.\ J.\ Number Theory} 2025, \href{https://doi.org/10.1142/s179304212550054x}{\textcolor{ink}{doi:10.1142/\allowbreak s179304212550054x}}) classifies triangles with three rational sides and rational area conditionally on an open trigonometric Diophantine conjecture; T.~Huang, M.~Lal\'in, and O.~Mila (2023, \href{https://doi.org/10.5802/jtnb.1243}{\textcolor{ink}{doi:10.5802/jtnb.1243}}) require rational sines and cosines rather than rational angles.
\end{itemize}

\Part{Why it is hard.}
Expanding both terms via product-to-sum yields a seven-cosine relation:
\[4\cos d - 2\cos(\beta_1 - \beta_2) + 2\cos(\beta_1 + \beta_2) - \sum_{\varepsilon_1,\varepsilon_2 \in \{\pm 1\}} \cos(\beta_1 + \varepsilon_1\beta_2 + \varepsilon_2\Delta) = 0.\]
Clearing the halves in \(2\cos\theta = e^{i\theta} + e^{-i\theta}\) gives an integer vanishing sum of roots of unity of \textbf{weight~24} (\(8 + 4 + 4 + 8\)), far past the current complete minimal-sum frontier at weight~17. While a fixed special slice (such as \(\Delta = 60^\circ\), where \(4\cos d = 3\cos(\beta_1-\beta_2) - \cos(\beta_1+\beta_2)\) collapses back to three cosines) can be checked by Conway--Jones, treating general \(\beta_1, \beta_2, \Delta\) by this route requires controlling decompositions of 24-term root-of-unity sums into cyclotomic pieces.

\Part{A first evening.}
Our script \texttt{01\_spherical.py} checks al-Batt\={a}n\={\i}'s example (\(64^\circ 20' 28''\) vs.\ his \(64^\circ 19'\)) and searches rational grids \(\frac{180^\circ}{N}\mathbf{Z}\) (allowing \(d \in \frac{180^\circ}{2N}\mathbf{Z}\), which for \(3 \mid N\) covers every rational angle with \(\cos d \in \mathbf{Q}(\zeta_{2N})^+\)). In whole degrees (\(N = 180\)), the \emph{only} nontrivial solutions (with \(0 \le \beta_1 \le |\beta_2| < 90^\circ\)) are the four 3-cosine points \((0^\circ, 45^\circ, 45^\circ, 60^\circ)\), \((0^\circ, 45^\circ, 135^\circ, 120^\circ)\), \((45^\circ, 45^\circ, 90^\circ, 60^\circ)\), and \((45^\circ, -45^\circ, 90^\circ, 120^\circ)\). In the genuine 7-cosine regime (\(\beta_1, \beta_2 \ne 0^\circ\), \(\Delta \ne 90^\circ\)), our floating-point search finds no candidates at every grid \(N \in \{12, 15, 24, 30, 42, 60, 84, 90, 120, 180, 210, 240, 270, 300, 360\}\) (covering whole degrees, half-degrees, \(2/3^\circ\), \(3/4^\circ\), \(3/5^\circ\), and \(\pi/210\)), and zero isosceles solutions (\(\beta_1 = \beta_2\), checking \(d \in \frac{180^\circ}{\operatorname{lcm}(2N,6)}\mathbf{Z}\)) up to \(N = 600\). A good first step: test thirds and fifths of a degree (\(N = 540, 900\)) or classify slices with fixed \(\Delta \in \frac{\pi}{15}\mathbf{Z}\) using weight-12/16 tables.

\vspace{2pt}
{\footnotesize\Part{Where we looked} (25 December 2026). OpenAlex, arXiv, the web, 2026 corpora, and the Left to Solve catalogue (0 hits). \emph{Read:} al-Batt\={a}n\={\i} Ch.~26 (Nallino 1903 Latin and English); Kedlaya--Kolpakov--Poonen--Rubinstein 2020; Wang 2023/2025; Xue 2026; abstracts of Perreault 2026 and Huang--Lal\'in--Mila 2023. \emph{Not opened:} full PDFs of Conway--Jones 1976, Myerson 1993, and Poonen--Rubinstein 1998 (cited via KKPR 2020 and Xue 2026).\par
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{2}\phantomsection\hypertarget{q-2}{}\label{q-2}\pdfbookmark[1]{2. The simplest equivalence of indefinite forms}{b-2}\begingroup% Question 2 of Volume II
% Volume II, Question 2: Gauss (1801), Disquisitiones Arithmeticae Art. 204, simplest equivalence of indefinite forms.
\LeftPage{hanc disquisitionem brevitatis gratia supprimimus}{to keep this account brief, we leave out this investigation}{Carl Friedrich Gauss (1777--1855), in the fifth section of the \emph{Disquisitiones arithmeticae} (Leipzig 1801), \hyperlink{reading}{\textcolor{ink}{articles~203--204}} (reader Latin pp.~159--160, English pp.~538--539), immediately after showing how every transformation between two equivalent indefinite binary quadratic forms arises from one initial transformation (art.~196) and the Pell equation \(t^2 - Du^2 = m^2\). Gauss notes that bounds on how far along the Pell sequence one must search for the simplest transformation could be put on a fixed footing, but omits the investigation; fixing a matrix norm and showing that \(|e| \le 1\) is not universal are modern.}

\who{Article 203 (excerpt): all transformations from one}
\begin{Speak}{latin}
Si itaque forma \(\varphi\) est \((a, b, c)\), ipsius determinans \(= D\), divisor communis maximus numerorum \(a, 2b, c\) (uti semper in praec.) \(m\), atque \(t, u\) indefinite omnes numeri aequationi \(tt - Duu = mm\) satisfacientes: in casu priori omnes transformationes formae \(\varphi\) in \(\Phi\) contentae erunt sub prima formularum sequentium I \om{}
\[\tfrac{1}{m}\bigl(\alpha t - (\alpha b + \gamma c)u\bigr),\quad \tfrac{1}{m}\bigl(\beta t - (\beta b + \delta c)u\bigr),\]
\[\tfrac{1}{m}\bigl(\gamma t + (\alpha a + \gamma b)u\bigr),\quad \tfrac{1}{m}\bigl(\delta t + (\beta a + \delta b)u\bigr).\]
\switchcolumn
\selectlanguage{english}
So let the form \(\varphi\) be \((a, b, c)\), its determinant \(= D\), the greatest common divisor of \(a, 2b, c\) be \(m\) (as throughout the preceding discussion), and let \(t, u\) range over all numbers satisfying \(tt - Duu = mm\). In the first case all transformations of \(\varphi\) into \(\Phi\) are contained in the first of the following formulas, I \om{}
\[\tfrac{1}{m}\bigl(\alpha t - (\alpha b + \gamma c)u\bigr),\quad \tfrac{1}{m}\bigl(\beta t - (\beta b + \delta c)u\bigr),\]
\[\tfrac{1}{m}\bigl(\gamma t + (\alpha a + \gamma b)u\bigr),\quad \tfrac{1}{m}\bigl(\delta t + (\beta a + \delta b)u\bigr).\]
\end{Speak}

\who{Article 204: seeking the simplest transformation}
\begin{Speak}{latin}
Perspicuum est, formulam generalem omnes transformationes exhibentem eo simpliciorem evadere, quo simplicior fuerit transformatio initialis ex qua formula est deducta. \om{} Ita e.\,g.\ positis in formula in ex.\ art.\ praec.\ inventa, \(t = 80, u = -9\), prodit transformatio simplicior quam ea a qua profecti eramus, scilicet \(29, 47, -37, -60\) \om{} Quando itaque per praecepta praecedentia formula generalis eruta est, tentari poterit, annon, tribuendo ipsis \(t, u\) valores determinatos \(\pm t', \pm u';\ \pm t'', \pm u''\) etc.\ transformatio obtineatur simplicior quam ea ex qua formula deducta fuit, in quo casu ex illa transformatione formula simplicior derivari poterit. --- Ceterum in diiudicanda simplicitate aliquid arbitrarii remanet, quod si operae pretium esset ad normam fixam revocare, nec non in progressione \(t', u';\ t'', u''\) etc.\ limites assignare possemus, ultra quos transformationes continuo minus simplices prodeant, ita ut ultra progredi opus non sit sed intra illos tentamen instituisse sufficiat: attamen quum plerumque per methodos a nobis praescriptas transformatio simplicissima vel statim vel adhibitis pro \(t, u\) valoribus \(\pm t', \pm u'\) prodire soleat, \textbf{hanc disquisitionem brevitatis gratia supprimimus}.
\switchcolumn
\selectlanguage{english}
Clearly, the general formula giving all transformations becomes simpler as the initial transformation from which it is derived becomes simpler. \om{} For example, putting \(t = 80, u = -9\) in the formula found in the preceding article's example gives a simpler transformation than the one we started from, namely \(29, 47, -37, -60.\) \om{} So once we have obtained a general formula by the preceding rules, we can try giving \(t, u\) particular values \(\pm t', \pm u';\ \pm t'', \pm u''\) etc., to see whether we get a simpler transformation than the one from which the formula was derived. If so, we can derive a simpler formula from that transformation. --- Some freedom remains in judging simplicity. If it were worth the effort, we could put this on a fixed footing, and also assign bounds in the sequence \(t', u';\ t'', u''\) etc.\ beyond which the transformations become continually less simple. We would then need to try only those within the bounds, without going further. But with the methods we have given, the simplest transformation usually appears either at once or on taking \(t, u\) to have the values \(\pm t', \pm u'\). So \textbf{to keep this account brief, we leave out this investigation}.
\end{Speak}

\begin{Words}
\emph{forma} \((a, b, c)\): \(ax^2 + 2bxy + cy^2\), of determinant \(D = b^2 - ac > 0\) (nonsquare) and divisor \(m = \gcd(a, 2b, c)\).\enskip
\emph{transformatio} \(\alpha, \beta, \gamma, \delta\): substituting \(x = \alpha x' + \beta y'\), \(y = \gamma x' + \delta y'\) with matrix \(M = \bigl(\begin{smallmatrix}\alpha&\beta\\\gamma&\delta\end{smallmatrix}\bigr) \in \mathrm{SL}_2(\mathbf{Z})\) (proper, \(\det = 1\)) or \(\det = -1\) (improper).\enskip
\emph{methodi praescriptae}: art.~183 reduces any form via right neighbors \((a,b,c) \mapsto (c, b', (b'^2-D)/c)\) with \(b' \equiv -b \pmod{|c|}\) and \(\sqrt{D} - |c| < b' < \sqrt{D}\) until \(|a_{m+1}| \ge |a_m|\); art.~196 joins the reduced forms of \(\varphi\) and \(\Phi\) forward along the reduced period.\enskip
\(t', u';\ t'', u''\): the successive positive solutions of \(t^2 - Du^2 = m^2\) (art.~200). Bold type is ours.
\end{Words}

\vspace{3pt}
\begin{center}
\begin{tikzpicture}[scale=0.92]
  % Schematic hyperbolic upper half-plane geodesic gamma_phi and orbit U^e M_0(i)
  \draw[->,black!55] (-4.4,0) -- (4.5,0) node[right,font=\scriptsize] {\(\mathbf{R}\)};
  \draw[black!25,dashed] (0,0) -- (0,2.55);
  % Geodesic semicircle centered at x=0.4, radius 2.2
  \draw[ink!55,thick] (-1.8,0) arc (180:0:2.2);
  \node[font=\scriptsize,ink] at (2.82,0.42) {\(\gamma_\varphi\)};
  % Point i
  \fill (0,1.25) circle (1.7pt) node[left,font=\scriptsize] {\(i\)};
  % Orthogonal geodesic (schematic) from i to geodesic
  \draw[black!40,dotted,thick] (0,1.25) -- (0.12,2.18);
  % Orbit points along curve near geodesic (schematic shifts by 2 log eps)
  \coordinate (p0) at (2.15,1.32);
  \coordinate (pm1) at (1.15,2.07);
  \coordinate (pm2) at (-0.15,2.13);
  \coordinate (pm3) at (-1.35,1.34);
  \draw[ink,->,>=stealth,thick] (2.05,1.46) to[bend right=14] (1.28,2.02);
  \draw[ink,->,>=stealth,thick] (1.00,2.12) to[bend right=12] (0.02,2.16);
  \draw[ink,->,>=stealth,thick] (-0.30,2.09) to[bend right=14] (-1.22,1.48);
  \fill[ink] (p0) circle (1.8pt) node[right,font=\scriptsize] {\(M_0(i)\ (e=0)\)};
  \fill[ink] (pm1) circle (1.8pt) node[above right,font=\scriptsize] {\(U^{-1}M_0(i)\)};
  \fill[ink] (pm2) circle (2.2pt) node[above left,font=\scriptsize] {\textbf{\(U^{-2}M_0(i)\)}};
  \fill[ink] (pm3) circle (1.8pt) node[left,font=\scriptsize] {\(U^{-3}M_0(i)\)};
  \node[font=\scriptsize,black!65] at (0.55,1.72) {\(2\ln\varepsilon\)};
\end{tikzpicture}\par\vspace{1pt}
{\scriptsize Minimizing \(\|U^e M_0\|_F^2 = 2\cosh d_{\mathbf{H}}(i, U^e M_0(i))\) shifts \(M_0(i)\) in steps of \(2\ln\varepsilon\) parallel to the axis geodesic \(\gamma_\varphi\) toward \(i\).\par}
\end{center}

\RightPage{The simplest equivalence of indefinite forms}

\begin{Question}
Let \(\varphi = (a, b, c)\) and \(\Phi\) be properly equivalent indefinite binary quadratic forms of positive nonsquare determinant \(D = b^2 - ac\) and content \(m = \gcd(a, 2b, c)\). Let \(M_0 \in \mathrm{SL}_2(\mathbf{Z})\) be the transformation produced by Gauss's article~196 algorithm (reducing \(\varphi\) and \(\Phi\) by article~183 and walking forward along the reduced period), and let
\[U = \frac{1}{m}\begin{pmatrix}t' - bu' & -cu' \\ au' & t' + bu'\end{pmatrix} \in \mathrm{SL}_2(\mathbf{Z})\]
be the fundamental automorph of \(\varphi\) from the least positive solution \((t', u')\) of \(t^2 - Du^2 = m^2\). Measure simplicity by the Frobenius norm \(\|M\|_F = \sqrt{\alpha^2 + \beta^2 + \gamma^2 + \delta^2}\) (or by \(\|M\|_\infty = \max|\text{entry}|\), or \(\|M\|_1 = \sum|\text{entry}|\)).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=3pt]
\item Is there a finite universal constant \(E\) such that every pair \((\varphi, \Phi)\) admits a norm-minimizing exponent \(e \in \mathbf{Z}\) for \(U^e M_0\) with \(|e| \le E\)?
\item What is the sharp universal value of \(E\)? In particular, since \(|e| = 2\) already occurs for primitive forms (\(m = 1\)), does \(|e| \le 2\) hold for all \(D, m, \varphi, \Phi\)?
\item For which pairs \((D, m)\) (or fundamental units \(\varepsilon = (t' + u'\sqrt{D})/m\)) does Gauss's rule of thumb \(|e| \le 1\) hold universally, and for which can \(|e| = 2\) occur?
\end{enumerate}
\end{Question}

\Part{From their words to ours.}
In article~204 Gauss explicitly remarks that one could put simplicity `on a fixed footing' and assign bounds in the Pell sequence \((t', u'), (t'', u''), \dots\) beyond which transformations grow steadily less simple, adding that his method usually hits the simplest at \(e = 0\) or \(|e| = 1\). For any fixed pair, the Frobenius norm satisfies \(\|U^e M_0\|_F^2 = c_1 \varepsilon^{2e} + c_2 \varepsilon^{-2e} + c_3\) with \(c_1, c_2 > 0\) (strictly convex in \(e\)), which gives an immediate per-instance stopping rule. Fixing a concrete matrix norm and asking for the \emph{universal} sharp bound on \(|e|\) across all forms is our formalization of Gauss's omitted investigation.

\Part{What has happened since.}
Modern accounts of binary quadratic forms---such as J.~Buchmann and U.~Vollmer, \emph{Binary Quadratic Forms} (Springer, 2007)---analyze reduction cycles, Shanks's infrastructure (1972), and fast equivalence algorithms via giant steps rather than minimizing the size of the raw transformation matrix produced by Gauss's articles~183 and~196. We found no published theorem establishing a sharp universal bound on the optimal Pell exponent \(e\) for Gauss's article~196 construction, nor determining whether \(|e| \le 2\) always suffices.

\Part{Why it is hard.}
For \(M \in \mathrm{SL}_2(\mathbf{Z})\), the identity \(\|M\|_F^2 = \operatorname{tr}(M^{\mathsf T}M) = 2\cosh d_{\mathbf{H}}(i, M(i))\) turns minimizing \(\|U^e M_0\|_F\) into minimizing the hyperbolic distance from \(i\) to the orbit \(U^e M_0(i)\), which moves along a hypercycle parallel to the axis geodesic \(\gamma_\varphi\) connecting the roots of \(\varphi\), translating by \(2\ln\varepsilon\) per step. Article~196 factors \(M_0 = M_1 M_p M_2^{-1}\). Project \(i\) and \(M_0(i)\) orthogonally to the axis. The continuous minimizing exponent is the signed distance from the second foot to the first, divided by \(2\ln\varepsilon\), with positive direction given by \(U\). Indeed, at fixed perpendicular distances the hyperbolic cosine of the distance is an increasing affine function of the hyperbolic cosine of this axial separation. Proving a sharp universal bound requires controlling the worst-case overshoot of Gauss's asymmetric right-neighbor rule (\(\sqrt{D} - |c| < b' < \sqrt{D}\)) along the Farey tessellation across all \(D\), especially when \(\varepsilon\) is tiny: \(\varepsilon = (3+\sqrt{5})/2 \approx 2.618\) at \(D = 5, m = 2\) and \(\varepsilon = 2 + \sqrt{3} \approx 3.732\) at \(D = 3, m = 1\).

\Part{A first evening.}
Our script \texttt{02\_gauss204.py} implements Gauss's exact articles~183, 196, and~203, verifies his article~204 example at \(D = 79\) (\(\|M_0\|_F^2 = 18\,243\) drops to \(8\,019\) at \(t = 80, u = -9\)), and \textbf{shows that \(|e| = 2\) already occurs for primitive forms (\(m = 1\))}, so Gauss's \(|e| \le 1\) rule of thumb (`usually') is not universal. At \(D = 3, m = 1\) (\((t',u') = (2,1)\)), take \(\varphi = (-3, 3, -2)\) and \(\Phi = (1, -5, 22)\): both reduce by article~183 to \((1, 1, -2)\), giving \(M_0 = \bigl(\begin{smallmatrix}-3 & 10\\ -7 & 23\end{smallmatrix}\bigr)\) with \((\|M\|_F^2, \|M\|_\infty, \|M\|_1) = (687, 23, 43)\); \(e = -1\) gives \((70, 7, 14)\); the strict unique optimum in all three norms is \textbf{\(e = -2\)}, \(U^{-2}M_0 = \bigl(\begin{smallmatrix}-1 & 6\\ -1 & 5\end{smallmatrix}\bigr)\) with \((63, 6, 13)\) (and the same \(M_0\) arises if article~183 stops as soon as any reduced form is hit). Swapping \(\varphi\) and \(\Phi\) gives \(e = +2\) under Gauss's literal article~183 stopping rule; at \(D = 5, m = 2\), \(\varphi = (-10, 5, -2)\) and \(\Phi = (2, -7, 22)\) likewise have strict unique optimum \(e = -2\) (\(367 \to 83 \to 70\)).

\vspace{2pt}
\begin{center}
\footnotesize
\begin{tabular}{@{}rrrrcrrrr@{}}\toprule
\(D\) & \(m\) & \((t',u')\) & \(\varepsilon\) & \(e=-2\) & \(e=-1\) & \(e=0\) & \(e=+1\) & \(e=+2\)\\\midrule
5 & 2 & \((3,1)\) & \(2.618\) & 18 & 619 & 1\,180 & 183 & 0\\
3 & 1 & \((2,1)\) & \(3.732\) & 4 & 435 & 1\,116 & 432 & 13\\
8 & 1 & \((3,1)\) & \(5.828\) & 3 & 427 & 1\,112 & 458 & 0\\
2 & 1 & \((3,2)\) & \(5.828\) & 0 & 509 & 1\,473 & 18 & 0\\
15 & 1 & \((4,1)\) & \(7.873\) & 0 & 406 & 1\,132 & 462 & 0\\
79 & 1 & \((80,9)\) & \(159.99\) & 0 & 569 & 1\,431 & 0 & 0\\\bottomrule
\end{tabular}\par\vspace{2pt}
{\scriptsize Optimal Frobenius exponent \(e\) over 2\,000 random equivalent pairs per \((D,m)\) in \texttt{02\_gauss204.py}. Adversarial shear sweeps also reach \(|e| = 2\) at \(D = 15\) (\(x^* = \pm 1.64\)) and \(x^* = -1.998\) at \(D = 5, m = 2\), never reaching \(|e| = 3\).\par}
\end{center}

\vspace{1pt}
{\footnotesize\Part{Where we looked} (25 December 2026). OpenAlex, the web, 2026 corpora, and the Left to Solve catalogue (0 hits). \emph{Read:} Gauss, \emph{Disquisitiones arithmeticae}, arts.~183, 185--186, 195--198, 203--204 (Latin and English). \emph{Not opened:} Buchmann and Vollmer (2007).\par
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{3}\phantomsection\hypertarget{q-3}{}\label{q-3}\pdfbookmark[1]{3. Degree-two jumps in Abel's continued fraction}{b-3}\begingroup% Question 3 of Volume II
% Volume II, Question 3: Abel (1826), Memoir XI, degree-2 jumps in degree-6 Abel continued fractions.
\LeftPage{sont en g\'en\'eral \dots\ du degr\'e \(n-1\)}{are in general \dots\ of degree \(n-1\)}{Niels Henrik Abel (1802--1829), in \emph{Sur l'int\'egration de la formule diff\'erentielle \(\varrho\,dx/\sqrt{R}\), \(R\) et \(\varrho\) \'etant des fonctions enti\`eres} (Crelle's \emph{Journal} 1, 1826, pp.~185--221; \emph{\OE uvres} I, Memoir~XI; reader French pp.~93, 95, 104, English pp.~772, 774, 783). Abel reduces elementary logarithmic integration to the periodicity of the continued fraction of \(\sqrt{R}\); his remark that the denominators \(s_k\) have degree \(n-1\) `in general' prompts the modern question on the next page, which is ours and not Abel's.}

\who{\S\,7: the generic degree of the denominators \(s_k\)}
\begin{Speak}{french}
Donc si l'\'equation \(p_1^2 N - q^2 R_1 = a\), est r\'esoluble, il faut qu'au moins une des quantit\'es, \(s,\ s_1,\ s_2 \dots s_m\), etc., soit ind\'ependante de \(x\). \om{} \textbf{Les fonctions \(s, s_1, s_2\), etc., sont en g\'en\'eral, comme il est ais\'e de le voir, du degr\'e \(n-1\), lorsque \(NR_1\) est du degr\'e \(2n\).} L'\'equation de condition \(s_m = a\), donnera donc \(n-1\) \'equations entre les coefficiens des fonctions \(N\) et \(R_1\); il n'y a donc que \(n+1\) de ces coefficiens qu'on puisse prendre arbitrairement, les autres sont d\'etermin\'es par les \'equations de condition.
\switchcolumn
\selectlanguage{english}
So if the equation \(p_1^2 N - q^2 R_1 = a\) is solvable, at least one of the quantities \(s,\ s_1,\ s_2 \dots s_m\), etc., must be independent of \(x\). \om{} \textbf{The functions \(s, s_1, s_2\), etc., are in general, as is easy to see, of degree \(n-1\) when \(NR_1\) is of degree \(2n\).} The equation of condition \(s_m = a\) therefore gives \(n-1\) equations among the coefficients of the functions \(N\) and \(R_1\); so only \(n+1\) of these coefficients can be chosen arbitrarily, and the others are determined by the equations of condition.
\end{Speak}

\who{\S\,9, eq.~(24), and \S\,14: the recurrence for \(N=1\) and the periodicity theorem}
\begin{Speak}{french}
\(R = r^2 + s,\ \dots,\ \mu_n = E\!\left(\dfrac{r_n}{s_n}\right),\quad r_n = \mu_n s_n + \varepsilon_n,\quad r_{n+1} = r_n - 2\varepsilon_n,\quad s_{n+1} = s_{n-1} + 4\varepsilon_n \mu_n,\ \dots,\ s_m = a.\) \om{}

\guillemotleft\,Lorsqu'il est possible de trouver pour \(\varrho\) une fonction enti\`ere telle, que
\[\int \frac{\varrho\,dx}{\sqrt{R}} = \log\frac{y+\sqrt{R}}{y-\sqrt{R}},\]
la fraction continue r\'esultant de \(\sqrt{R}\) est p\'eriodique, et a la forme suivante:
\[\sqrt{R} = r + \cfrac{1}{2\mu + \cfrac{1}{2\mu_1 + \cdots + \cfrac{1}{2\mu_1 + \cfrac{1}{2\mu + \cfrac{1}{2r + \cdots}}}}}\]
et r\'eciproquement \om\,\guillemotright
\switchcolumn
\selectlanguage{english}
\(R = r^2 + s,\ \dots,\ \mu_n = E\!\left(\dfrac{r_n}{s_n}\right),\quad r_n = \mu_n s_n + \varepsilon_n,\quad r_{n+1} = r_n - 2\varepsilon_n,\quad s_{n+1} = s_{n-1} + 4\varepsilon_n \mu_n,\ \dots,\ s_m = a.\) \om{}

``When it is possible to find an integral function for \(\varrho\) such that
\[\int \frac{\varrho\,dx}{\sqrt{R}} = \log\frac{y+\sqrt{R}}{y-\sqrt{R}},\]
the continued fraction for \(\sqrt{R}\) is periodic and has the following form:
\[\sqrt{R} = r + \cfrac{1}{2\mu + \cfrac{1}{2\mu_1 + \cdots + \cfrac{1}{2\mu_1 + \cfrac{1}{2\mu + \cfrac{1}{2r + \cdots}}}}}\]
and conversely \om''
\end{Speak}

\begin{Words}
\emph{fonction enti\`ere}: a polynomial in \(x\).\enskip
\(E(r_k/s_k)\): the polynomial quotient \(\mu_k\) on dividing \(r_k\) by \(s_k\) with remainder \(\varepsilon_k\) (\(\deg\varepsilon_k < \deg s_k\)); here \(s_{-1} = 1, s_0 = s, r_0 = r\), with \(\deg R = 2n\), \(\deg r = n\), \(\deg s < n\).\enskip
\emph{p\'eriodique}: when \(s_m = a\) is constant, Abel shows in \S\,13--14 (eq.~(42)) that \(\mu_{m-1-k} = a^{\mp 1}\mu_k\), so the block \((d_0, \dots, d_{m-1})\) is strictly palindromic, followed by \(\mu_m = r/a\) of degree \(n\); the degree sequence repeats every \(m + 1\) steps (and the partial quotients themselves repeat every \(m + 1\) steps if \(a = 1\), or every \(2m + 2\) steps if \(a \ne 1\)).\enskip
\emph{degree-2 jump}: when \(n = 3\) (\(\deg R = 6\)), \(\deg r_k = 3\) and \(\deg \mu_k = 3 - \deg s_k \in \{1, 2\}\) for every non-constant \(s_k\); generically \(\deg s_k = 2\) and \(d_k = 1\), so \(d_k = 2\) occurs exactly when \(\deg s_k\) drops to \(1\). Bold type is ours.
\end{Words}

\vspace{4pt}
\begin{center}
\begin{tikzpicture}[x=0.68cm,y=0.58cm]
  % Palindromic degree-jump bar chart for m=16, pattern 2112111111112112
  \foreach \k/\d in {0/2,1/1,2/1,3/2,4/1,5/1,6/1,7/1,8/1,9/1,10/1,11/1,12/2,13/1,14/1,15/2}{
    \ifnum\d=2
      \fill[ink!80] (\k,0) rectangle (\k+0.72,\d);
    \else
      \fill[ink!22] (\k,0) rectangle (\k+0.72,\d);
    \fi
    \node[font=\scriptsize] at (\k+0.36,-0.38) {\k};
  }
  \draw[black!60] (-0.2,0) -- (16.1,0);
  \draw[ink!60,dashed] (7.86,-0.15) -- (7.86,2.35);
  \node[font=\scriptsize,ink] at (7.86,2.58) {palindromic axis (\(m = 16,\ N = 23\))};
  \node[font=\scriptsize,left] at (-0.2,1) {\(1\)};
  \node[font=\scriptsize,left,ink] at (-0.2,2) {\(2\)};
\end{tikzpicture}\par\vspace{1pt}
{\scriptsize Partial-quotient degrees \(d_k = \deg\mu_k\) for \(R(x) = (x^3 - x^2 + \tfrac{1}{2}x + 1)^2 - 2x\): four degree-2 jumps at \(k = 0, 3, 12, 15\).\par}
\end{center}

\RightPage{Degree-two jumps in Abel's continued fraction}

\begin{Question}
Let \(R(x) \in \mathbf{C}[x]\) be a monic squarefree polynomial of degree \(6\) (\(n = 3\)), and let \(\sqrt{R(x)} = [r;\, 2\mu_0, 2\mu_1, \dots]\) be its Abel continued fraction (Memoir~XI, eq.~(24)), with partial-quotient degrees \(d_k = \deg\mu_k = 3 - \deg s_k \in \{1, 2\}\) whenever \(s_k\) is non-constant.
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=3pt]
\item When \(\sqrt{R(x)}\) is periodic with minimal quasi-period \(m\) (the least \(m \ge 0\) with \(\deg s_m = 0\)), what is the exact maximum \(M_6^{\mathrm{per}}\) of \(\#\{0 \le k < m : d_k = 2\}\) over all periodic squarefree sextics in \(\mathbf{C}[x]\)? In particular, can \(5\) or more degree-2 jumps occur?
\item When \(\sqrt{R(x)}\) is non-periodic, what is the exact maximum \(M_6^{\mathrm{non}}\) of \(\#\{k \ge 0 : d_k = 2\}\)?
\item Which palindromic binary sequences \((d_0, \dots, d_{m-1}) \in \{1, 2\}^m\) actually occur for periodic squarefree sextics?
\end{enumerate}
\end{Question}

\Part{From their words to ours.}
This question is ours, not Abel's: Abel only noted that generically \(\deg s_k = n - 1\). Geometrically, let \(C : y^2 = R(x)\) be the smooth genus-2 hyperelliptic curve with points \(\infty_+, \infty_-\) above \(x = \infty\), and let \(P = [\infty_+ - \infty_-]\) in its Jacobian \(J(C)\). The continued fraction is periodic if and only if \(P\) has finite order \(N = \deg p_m\) in \(J(C)\) (solving the polynomial Pell equation \(p_m^2 - q_m^2 R = \mathrm{const.}\)), and a degree-2 jump \(d_k = 2\) occurs precisely when a multiple \(jP\) (\(j \ge 3\)) lands on \(C \setminus \{\infty_+, \infty_-\} \hookrightarrow J(C)\) (\(Q \mapsto [Q - \infty_-]\), a translate of the theta divisor). Thus \(M_6^{\mathrm{per}}\) and \(M_6^{\mathrm{non}}\) measure the maximum number of nontrivial hits of the cyclic subgroup \(\langle P \rangle\) on the embedded genus-2 curve.

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item \textbf{Finiteness per curve:} For a fixed non-periodic sextic, finiteness of the jump count follows from Faltings's Mordell--Lang theorem. U.~Zannier (2019, \emph{Amer.\ J.\ Math.}, \href{https://doi.org/10.1353/ajm.2019.0000}{\textcolor{ink}{doi:10.1353/ajm.2019.0000}}) proved that for any hyperelliptic curve of genus \(g \ge 2\), the sequence of partial-quotient degrees is eventually periodic (eventual periodicity alone does not exclude recurring jumps in higher genus).
\item \textbf{Uniform finiteness:} Uniform upper bounds on \(M_6^{\mathrm{per}}\) and \(M_6^{\mathrm{non}}\) across \emph{all} squarefree sextics in \(\mathbf{C}[x]\) follow from uniform Mordell--Lang and Manin--Mumford: V.~Dimitrov, Z.~Gao, and P.~Habegger (2021, \emph{Ann.\ of Math.}, \href{https://doi.org/10.4007/annals.2021.194.1.4}{\textcolor{ink}{doi:10.4007/annals.2021.194.1.4}}) and L.~K\"uhne (2021, \href{https://arxiv.org/abs/2101.10272}{\textcolor{ink}{arXiv:2101.10272}}).
\item \textbf{Recent 2026 progress:} V.\,P.~Platonov and G.\,V.~Fedorov (2026, \emph{Izv.\ Math.}, \href{https://doi.org/10.4213/im9740e}{\textcolor{ink}{doi:10.4213/im9740e}}) proved that period lengths of hyperelliptic continued fractions are unbounded. In December 2026, D.~Goel (\href{https://hexagonmath.org/abs/2612.00889}{\textcolor{ink}{hexagon:2612.00889}}, \href{https://doi.org/10.5281/zenodo.24991880}{\textcolor{ink}{doi:10.5281/zenodo.24991880}}, \emph{unrefereed preprint}, building on L.~Alp\"oge's Dec.\ 2026 \emph{unrefereed preprint}) reports effective bounds for uniform Manin--Mumford and Abel's Pell problem.
\end{itemize}
None of these determines the exact sharp maxima \(M_6^{\mathrm{per}}\), \(M_6^{\mathrm{non}}\), or the realizable jump words.

\Part{Why it is hard.}
Uniform Manin--Mumford controls torsion hits. The non-torsion case calls for a rank-one bound, as in \href{https://doi.org/10.5802/pmihes.26}{Gao, Ge and K\"uhne}. Such bounds leave a large gap to the examples. On the constructive side, prescribing \(j\) degree-2 jumps together with periodicity imposes coupled high-degree algebraic conditions on a genus-2 curve with a marked pair at infinity; even checking whether a given palindromic word is empty requires ruling out complex solutions of the corresponding elimination ideal.

\Part{A first evening.}
Local algebra already forbids short patterns: if \(d_0 = 2\) and \(m > 1\), then \(\deg s_0 = 1\) forces \(\varepsilon_0 = c \ne 0\), \(s_1 = 1 + 4c\mu_0\) (degree~2, so \(d_1 = 1\)), and \(r_1 = \frac{s_1 - 1}{4c}s_0 - c\), which leaves \(\varepsilon_1 = -\frac{s_0}{4c} - c\) of degree~1 and \(s_2 = s_0 + 4\varepsilon_1\mu_1 = -s_0^2/(4c^2)\) of degree~2, so \(d_2 = 1\). Thus \(d_0 = 2\) with \(m > 1\) forces \(d_1 = d_2 = 1\) (ruling out \((2,2)\) and \((2,1,2)\)). Our exact rational script \texttt{03\_abel\_cf.py} verifies four explicit periodic sextics reaching \(M_6^{\mathrm{per}} \ge 4\):

\vspace{2pt}
\begin{center}
\footnotesize
\begin{tabular}{@{}lrrrlr@{}}\toprule
\(R(x)\) & \(m\) & jumps & \(N\) & pattern \((d_0,\dots,d_{m-1})\) & \(p_m^2 - q_m^2 R\)\\\midrule
\((x^3 + x + 1)^2 - 4x\) & 4 & 2 & 9 & \texttt{2112} & \(-4\)\\
\((x^3 - x^2 + x + 1)^2 - 4x\) & 7 & 3 & 13 & \texttt{2112112} & \(1\)\\
\((x-1)^2(x^2+2x+1)^2 + 4x(x-1)\) & 9 & 3 & 15 & \texttt{111222111} & \(1\)\\
\((x^3 - x^2 + \tfrac{1}{2}x + 1)^2 - 2x\) & 16 & 4 & 23 & \texttt{2112111111112112} & \(-1/1024\)\\\bottomrule
\end{tabular}\par\vspace{2pt}
{\scriptsize All four are squarefree (\(\operatorname{disc} = -3\,051\,520;\ 1\,429\,504;\ 1\,134\,592;\ -6\,784\)). Can any sextic reach \(5\) degree-2 jumps? Try extending \texttt{03\_abel\_cf.py} over rational families \((x^3 + ax^2 + bx + c)^2 - dx\).\par}
\end{center}

\vspace{1pt}
{\footnotesize\Part{Where we looked} (25 December 2026). OpenAlex, arXiv, 2026 corpora, and the Left to Solve catalogue (0 hits). \emph{Read:} Abel, Memoir~XI (French and English); Goel Dec.\ 2026 (\texttt{hexagon:2612.00889}, pp.~1--3); abstracts of Zannier 2019, Dimitrov--Gao--Habegger 2021, K\"uhne 2021, Platonov--Fedorov 2026. \emph{Not opened} (paywalled): full PDFs of Zannier 2019 and Platonov--Fedorov 2026.\par
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{4}\phantomsection\hypertarget{q-4}{}\label{q-4}\pdfbookmark[1]{4. The converse of Kummer's lemma on cyclotomic units}{b-4}\begingroup% Question 4 of Volume II
% Volume II, Question 4: Dirichlet (1847), converse of Kummer's lemma on cyclotomic units.
\LeftPage{dar\"uber wage ich f\"ur jetzt nicht zu entscheiden}{I do not venture to decide for now}{Peter Gustav Lejeune Dirichlet (1805--1859), in \emph{Bemerkungen zu Kummer's Beweis des Fermat'schen Satzes} (`Remarks on Kummer's proof of Fermat's theorem'), \emph{Monatsberichte der K\"oniglich Preussischen Akademie der Wissenschaften zu Berlin} (1847), pp.~139--141 (\emph{Werke} II, Paper~XXIII, pp.~254--255; reader German pp.~144--145, English pp.~371--372). Dirichlet comments on the two assumptions (A) and (B) of Kummer's 1847 letter on Fermat's Last Theorem; Kummer soon proved (A) \(\Rightarrow\) (B), while the converse (B) \(\Rightarrow\) (A) on the next page is our modern question prompted by Dirichlet's closing remark.}

\who{Monatsbericht 1847 (Werke II, pp.~254--255): Kummer's assumption (B) on units}
\begin{Speak}{ngerman}
Was die zweite der beiden Voraussetzungen betrifft, welche dem scharfsinnigen Beweise des Herrn Kummer zu Grunde liegen, so l\"asst sich deren Richtigkeit f\"ur jeden besonderen Werth von \(\lambda\) mit H\"ulfe der allgemeinen Theorie der complexen Einheiten pr\"ufen \om{} Ist dieser Ausdruck, der \(\frac{\lambda-3}{2}\) zu unbestimmten Potenzen erhobene Fundamentaleinheiten enth\"alt, bekannt, so l\"asst sich ohne grosse M\"uhe bald entscheiden, ob die in der Voraussetzung (B.) ausgesprochene Bedingung erf\"ullt ist, d.\,h.\ ob der Ausdruck nur dann nach dem Modul \(\lambda\) einer reellen Zahl congruent werden kann, wenn alle Exponenten durch \(\lambda\) aufgehen.
\switchcolumn
\selectlanguage{english}
As for the second of the two assumptions on which Mr.\ Kummer's ingenious proof rests, we can check whether it holds for each particular value of \(\lambda\) by using the general theory of complex units. \om{} Once this expression, which contains \(\frac{\lambda-3}{2}\) fundamental units raised to undetermined powers, is known, we can decide quickly and without much effort whether the condition stated in assumption (B.) is satisfied, that is, whether the expression can be congruent to a real number modulo \(\lambda\) only when all the exponents are divisible by \(\lambda\).
\end{Speak}

\who{Monatsbericht 1847 (Werke II, p.~255): relating assumptions (A) and (B)}
\begin{Speak}{ngerman}
Der von mir f\"ur die Anzahl der Formen \((\lambda - 1)\)-ten Grades gefundene Ausdruck, welcher, wie die Analogie mit den quadratischen Formen vorhersehen liess, die oben erw\"ahnten \(\frac{\lambda-3}{2}\) Fundamentaleinheiten enth\"alt, giebt, sobald diese bekannt sind, das Mittel, durch eine ziemlich einfache numerische Rechnung die Voraussetzung (A.) zu pr\"ufen. Ob es aber m\"oglich sein werde, aus der Art, wie die Fundamentaleinheiten in den Ausdruck f\"ur die Formenzahl eingehen, etwas Allgemeines \"uber den Zusammenhang der beiden Voraussetzungen abzuleiten und die von Herrn Kummer am Ende seines Briefes ausgesprochene Vermuthung zu pr\"ufen, dass die erste Voraussetzung die zweite immer involvire, \textbf{dar\"uber wage ich f\"ur jetzt nicht zu entscheiden}. Eine solche Entscheidung wird nur das Ergebniss einer sorgf\"altigen aus dem eben besprochenen Gesichtspunkte vorzunehmenden Discussion des Ausdruckes f\"ur die Formenzahl sein k\"onnen.
\switchcolumn
\selectlanguage{english}
The expression I found for the number of forms of degree \((\lambda - 1)\) contains, as the analogy with quadratic forms would lead one to expect, the \(\frac{\lambda-3}{2}\) fundamental units mentioned above. Once these are known, the expression provides a way to test assumption (A.) by a fairly simple numerical calculation. But \textbf{I do not venture to decide for now} whether the way the fundamental units enter the expression for the number of forms will allow us to infer anything general about the relation between the two assumptions and to test Mr.\ Kummer's conjecture, stated at the end of his letter, that the first assumption always implies the second. Only a careful examination of the expression for the number of forms from the point of view just described can decide that.
\end{Speak}

\begin{Words}
\(\lambda\): an odd prime; \(\zeta\) (Dirichlet writes \(\alpha\)) is a primitive \(\lambda\)-th root of unity.\enskip
\emph{Voraussetzung (A.)}: \(\lambda\) does not divide the `number of forms' (\emph{Formenzahl}) of degree \(\lambda - 1\), that is, the ideal class number \(h(\mathbf{Q}(\zeta))\) (regularity).\enskip
\emph{Voraussetzung (B.)}: every unit in \(\mathbf{Z}[\zeta]^\times\) congruent modulo \(\lambda\) to a rational integer (`einer reellen Zahl' here contrasts rational integers in \(\mathbf{Z}\) with complex cyclotomic integers) is the \(\lambda\)-th power of a unit.\enskip
\emph{\(\frac{\lambda-3}{2}\) Fundamentaleinheiten}: Dirichlet's unit theorem (1846) for the unit group of \(\mathbf{Q}(\zeta)\), whose free rank is \(\frac{\lambda-3}{2}\). Bold type is ours.
\end{Words}

\vspace{4pt}
\begin{center}
\begin{tikzpicture}[scale=1.0,>=stealth]
  % Valuation interval bar for each even i in {2, 4, ..., lambda-3}
  \draw[thick,black!65] (0,0) -- (10.2,0);
  \fill[black] (0,0) circle (2.2pt) node[below=4pt,font=\footnotesize] {\(0\)};
  \fill[ink] (4.6,0) circle (2.5pt) node[below=4pt,font=\footnotesize,ink] {\(v_\lambda\!\bigl(\#\mathrm{Cl}(K^+)^{(i)}\bigr)\)};
  \fill[black] (10.2,0) circle (2.2pt) node[below=4pt,font=\footnotesize] {\(v_\lambda\!\bigl(L_\lambda(1,\omega^i)\bigr)\)};
  \draw[|<->|,ink!75,thick] (0,0.45) -- (4.6,0.45) node[midway,above=1pt,font=\scriptsize] {\(=0\) for all \(i\): Vandiver};
  \draw[|<->|,black!75,thick] (4.6,0.45) -- (10.2,0.45) node[midway,above=1pt,font=\scriptsize] {\(=0\) for all \(i\): assumption (B)};
  \draw[|<->|,black!70] (0,1.15) -- (10.2,1.15) node[midway,above=1pt,font=\scriptsize] {\(=0\) for all \(i\): regularity (A) (Kummer's lemma: (A) \(\Rightarrow\) (B))};
\end{tikzpicture}\par\vspace{1pt}
{\scriptsize In every even eigenspace \(i \in \{2, 4, \dots, \lambda - 3\}\), assumption (B) holds iff the right gap vanishes, so Vandiver's conjecture forces (B) \(\Rightarrow\) (A); a counterexample to (B) \(\Rightarrow\) (A) must have the middle dot hit the right endpoint at every irregular index \(i\).\par}
\end{center}

\RightPage{The converse of Kummer's lemma on cyclotomic units}

\begin{Question}
Let \(\lambda\) be an odd prime, \(\zeta = e^{2\pi i/\lambda}\), \(K = \mathbf{Q}(\zeta)\), and \(K^+ = \mathbf{Q}(\zeta + \zeta^{-1})\). Consider Kummer's two conditions:
\begin{itemize}[leftmargin=24pt,itemsep=0pt,topsep=2pt]
\item[\textbf{(A)}] \emph{Regularity:} \(\lambda \nmid h(K)\).
\item[\textbf{(B)}] \emph{Kummer's unit condition:} every unit \(\varepsilon \in \mathbf{Z}[\zeta]^\times\) congruent to a rational integer modulo \(\lambda\mathbf{Z}[\zeta]\) is the \(\lambda\)-th power of a unit in \(\mathbf{Z}[\zeta]^\times\).
\end{itemize}
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=2pt]
\item Does \textbf{(B)} imply \textbf{(A)} for every odd prime \(\lambda\)? That is, must every irregular prime admit a unit \(\varepsilon \in \mathbf{Z}[\zeta]^\times \setminus (\mathbf{Z}[\zeta]^\times)^\lambda\) congruent to a rational integer modulo \(\lambda\)?
\item Equivalently (via Leopoldt's \(\lambda\)-adic logarithm formula and Mazur--Wiles): can an irregular prime \(\lambda\) satisfy \(v_\lambda\bigl(\#\mathrm{Cl}(K^+)^{(i)}\bigr) = v_\lambda\bigl(L_\lambda(1, \omega^i)\bigr)\) for \emph{every} even \(i \in \{2, 4, \dots, \lambda - 3\}\)?
\end{enumerate}
\end{Question}

\Part{From their words to ours.}
In 1847 Kummer conjectured only the forward implication (A) \(\Rightarrow\) (B) (which he soon proved, now called \emph{Kummer's lemma}); Dirichlet remarked in his 1847 Academy response that he did not yet venture to deduce any general link between (A) and (B) from how fundamental units enter his class-number formula. Isolating the \emph{converse} (B) \(\Rightarrow\) (A) is our modern question, prompted by Dirichlet's remark.

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item \textbf{1850:} E.\,E.~Kummer proved (A) \(\Rightarrow\) (B) and showed that \(\lambda\) is regular iff \(\lambda \nmid B_i\) for all even \(i \in \{2, 4, \dots, \lambda - 3\}\).
\item \textbf{1962--1984 (Leopoldt, Brumer, Mazur--Wiles):} Any unit \(\varepsilon \in \mathbf{Z}[\zeta]^\times\) with \(\varepsilon \equiv c \pmod\lambda\) is automatically real (since \(\varepsilon/\bar\varepsilon = \zeta^{2r} \equiv 1 \pmod\lambda\) forces \(\lambda \mid r\)). For each even \(i \in \{2, \dots, \lambda-3\}\), the \(\omega^i\)-eigenspace of local principal units \(U_1^{(i)} \cong \mathbf{Z}_\lambda\) satisfies \(x \equiv 1 \pmod\lambda \iff x \in (U_1^{(i)})^\lambda\). By Leopoldt's \(\lambda\)-adic logarithm formula (with Brumer's 1967 proof of Leopoldt's conjecture for abelian fields), \([U_1^{(i)} : \overline{C}_1^{(i)}] = \lambda^{v_\lambda(L_\lambda(1,\omega^i))}\) for the closure \(\overline{C}_1\) of cyclotomic units; by Mazur--Wiles (1984; see L.\,C.~Washington, \emph{Introduction to Cyclotomic Fields}, 2nd ed., 1997, Ch.~8 \&~15), \([\overline{E}_1^{(i)} : \overline{C}_1^{(i)}] = \#\mathrm{Cl}(K^+)^{(i)}_\lambda\). Therefore (B) holds iff \([U_1^{(i)} : \overline{E}_1^{(i)}] = 1\) for all even \(i\), i.e., \(v_\lambda(\#\mathrm{Cl}(K^+)^{(i)}) = v_\lambda(L_\lambda(1,\omega^i))\) for every even \(i\).
\item \textbf{Relation to Vandiver's conjecture:} Since \(v_\lambda(L_\lambda(1,\omega^i)) > 0 \iff \lambda \mid B_i\), Vandiver's conjecture (\(\lambda \nmid \#\mathrm{Cl}(K^+)\)) immediately implies (B) \(\Rightarrow\) (A). Because W.~Hart, D.~Harvey, and W.~Ong (2017) verified Vandiver's conjecture up to \(\lambda < 2^{31}\), no counterexample below \(2^{31}\) exists. We do not know whether the converse holds unconditionally.
\item \textbf{2004--2025 (Kummer--Leopoldt constant):} The local-to-global unit power defect is measured by the \(p\)-adic Kummer--Leopoldt constant \(\kappa_K\): J.~Assim and T.~Nguyen Quang Do (2004, \emph{Manuscripta Math.}, \href{https://doi.org/10.1007/s00229-004-0482-9}{\textcolor{ink}{doi:10.1007/s00229-004-0482-9}}), G.~Gras (2018, \emph{Int.\ J.\ Number Theory}, \href{https://doi.org/10.1142/s1793042118500203}{\textcolor{ink}{doi:10.1142/s1793042118500203}}), and J.~Assim, Z.~Boughadi, and A.~Driwach (2025, \emph{Ramanujan J.}, \href{https://doi.org/10.1007/s11139-025-01228-x}{\textcolor{ink}{doi:10.1007/s11139-025-01228-x}}). None settles (B) \(\Rightarrow\) (A) unconditionally.
\end{itemize}

\Part{Why it is hard.}
A counterexample to (B) \(\Rightarrow\) (A) would be an irregular prime \(\lambda\) for which \emph{every} irregular index \(i\) violates Vandiver's conjecture all the way to the upper bound \(v_\lambda(\#\mathrm{Cl}(K^+)^{(i)}) = v_\lambda(L_\lambda(1, \omega^i)) > 0\) (for a singly irregular prime with \(v_\lambda(L_\lambda(1,\omega^i)) = 1\), simply any Vandiver counterexample). To prove the implication it would suffice to find, for each irregular prime, just one irregular index with strict inequality. Vandiver would force the class-group valuation to vanish at every index.

\Part{A first evening.}
For any prime \(\lambda\), we can test the cyclotomic units directly inside the finite ring \(\mathbf{Z}[\zeta]/(\lambda) \cong \mathbf{F}_\lambda[\pi]/(\pi^{\lambda-1})\) (\(\zeta = 1 - \pi\)). Let \(g\) be the least primitive root mod \(\lambda\). With \(1/2\) in the exponent taken modulo \(\lambda\), set \(\eta = \zeta^{(1-g)/2}(1-\zeta^g)/(1-\zeta)\), and for each even \(i \in \{2, \dots, \lambda-3\}\) form the \(\omega^i\)-projection \(E_i = \prod_{k=0}^{(\lambda-3)/2} \sigma_{g^k}(\eta)^{r_k}\) with \(r_k \in \{1, \dots, \lambda-1\}\) satisfying \(r_k \equiv g^{-ik} \pmod\lambda\). Our script \texttt{04\_cyclotomic.py} runs this across all 25 odd primes \(5 \le \lambda \le 103\): none of the 20 regular primes yields a constant \(E_i \bmod \lambda\), while all five irregular primes hit a rational integer mod \(\lambda\) at and only at their exact Bernoulli irregular index \(i\) (none is a \(\lambda\)-th power in \(\mathbf{Z}[\zeta]^\times\) since \(\lambda \nmid h^+\), so (B) fails at all five):

\vspace{2pt}
\begin{center}
\footnotesize
\begin{tabular}{@{}rrrrr@{\qquad\qquad}rrrrr@{}}\toprule
\(\lambda\) & \(g\) & irregular \(i\) (\(\lambda \mid B_i\)) & \(E_i \bmod \lambda\) & (B)? & \(\lambda\) & \(g\) & irregular \(i\) (\(\lambda \mid B_i\)) & \(E_i \bmod \lambda\) & (B)?\\\midrule
37 & 2 & 32 & 34 & fails & 101 & 2 & 68 & 80 & fails\\
59 & 2 & 44 & 50 & fails & 103 & 5 & 24 & 23 & fails\\
67 & 2 & 58 & 10 & fails & \multicolumn{5}{c}{\emph{all 20 regular primes in \([5, 103]\): no \(E_i \equiv c \pmod\lambda\)}}\\\bottomrule
\end{tabular}
\end{center}

\vspace{1pt}
{\footnotesize\Part{Where we looked} (25 December 2026). OpenAlex, the web, 2026 corpora, and the Left to Solve catalogue (no direct hit for (B) \(\Rightarrow\) (A); adjacent famous entries for Kummer--Vandiver and regular primes). \emph{Read:} Dirichlet 1847 (German and English); OpenAlex abstracts of Assim--Nguyen Quang Do 2004, Gras 2018, Assim--Boughadi--Driwach 2025. \emph{Not opened} (paywalled): full texts of those three papers and Washington (1997).\par
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{5}\phantomsection\hypertarget{q-5}{}\label{q-5}\pdfbookmark[1]{5. Minimal generating systems of invariants and covariants}{b-5}\begingroup% Question 5 of Volume II
% Volume II, Question 5: Eisenstein (1847), E38, minimal generating systems of invariants and covariants.
\LeftPage{Wie gro\ss\ ist die Anzahl dieser Fundamental-Determinanten}{How many of these fundamental determinants are there}{Gotthold Eisenstein (1823--1852), Privatdozent in Berlin, in \emph{Aufgaben und Lehrs\"atze} (`Problems and theorems', E38), Crelle's \emph{Journal f\"ur die reine und angewandte Mathematik} 35 (1847), pp.~275--276 (\emph{Mathematische Werke}, no.~31; reader German p.~361, English p.~881). Problems~1 and~2 pose directly the foundational problem of classical invariant theory: counting and constructing minimal generating systems of invariants and covariants for forms of arbitrary degree and number of variables.}

\who{Problems 1 and 2 of E38 (Crelle 35, pp.~275--276)}
\begin{Speak}{ngerman}
1. Es sei \(F\) eine homogene ganze Function \(n^{\text{ten}}\) Grades mit 2 Variabeln; ihre Co\"efficienten seien \(a, b, c, \dots\) und ihre beiden Variabeln \(x, y\). Setzt man \(x = \alpha\xi + \beta\eta\) und \(y = \gamma\xi + \delta\eta\), wo \(\alpha\delta - \beta\gamma = 1\), so geht \(F\) in eine transformirte Function \(F'\) mit den Variabeln \(\xi, \eta\) \"uber, deren Co\"efficienten ich durch \(a', b', c', \dots\) bezeichne \om{} Jede homogene ganze Function \(\varphi(a, b, c, \dots)\) der Co\"efficienten, welche der Relation
\[\varphi(a', b', c', \dots) = \varphi(a, b, c, \dots)\]
gen\"ugt, hei\ss e eine Determinante der Form \(F\). Es l\"a\ss t sich nun immer eine Anzahl von Fundamental-Determinanten aufstellen, aus welchen alle andern Determinanten algebraisch zusammengesetzt werden k\"onnen, welche zugleich die einfachsten ihrer Art sind und selbst aus einander nicht zusammengesetzt werden k\"onnen. \textbf{Wie gro\ss\ ist die Anzahl dieser Fundamental-Determinanten f\"ur ein gegebenes \(n\), und wie werden sie gebildet?} Herr Cayley aus Cambridge, der Erste, welcher so viel ich wei\ss, dieses Problem in Anregung gebracht hat, vermuthet, da\ss\ diese Anzahl entweder \(\frac{1}{2}n\) oder \(\frac{1}{2}(n-1)\) sei, je nachdem \(n\) gerade oder ungerade ist, ohne jedoch einen strengen Beweis dieses Satzes gefunden zu haben. \om{} --- Endlich sollen alle homogenen Verbindungen \(f(a, b, c, \dots, x, y)\) von \(x, y\), deren Co\"efficienten von \(a, b, c, \dots\) abhangen, aufgestellt werden, welche in ihre correspondirenden \(f(a', b', c', \dots, \xi, \eta)\) durch die Transformation \"ubergehen, und welche ich determinirende Verbindungen der Form \(F\) nenne. Ich habe gezeigt, da\ss\ f\"ur \(n = 3\) eine determinirende Verbindung zweiten Grades existirt; Cayley's fruchtbare Principien liefern eine Menge von determinirenden Verbindungen.

2. Dieselben Untersuchungen in Bezug auf homogene Functionen von mehr als 2 Variabeln.
\switchcolumn
\selectlanguage{english}
1. Let \(F\) be a homogeneous polynomial of the \(n\)th degree in 2 variables; let its coefficients be \(a, b, c, \dots\) and its two variables \(x, y\). If we put \(x = \alpha\xi + \beta\eta\) and \(y = \gamma\xi + \delta\eta\), where \(\alpha\delta - \beta\gamma = 1\), \(F\) goes over into a transformed function \(F'\) in the variables \(\xi, \eta\), whose coefficients I denote by \(a', b', c', \dots\) \om{} Call any homogeneous polynomial \(\varphi(a, b, c, \dots)\) in the coefficients that satisfies the relation
\[\varphi(a', b', c', \dots) = \varphi(a, b, c, \dots)\]
a determinant of the form \(F\). One can always find a number of fundamental determinants from which all the other determinants can be formed algebraically, which at the same time are the simplest of their kind and cannot themselves be formed from one another. \textbf{How many of these fundamental determinants are there for a given \(n\), and how are they formed?} Mr.\ Cayley of Cambridge, the first person, as far as I know, to raise this problem, conjectures that their number is either \(\frac{1}{2}n\) or \(\frac{1}{2}(n-1)\) according as \(n\) is even or odd, but has found no rigorous proof of this theorem. \om{} --- Finally, the problem is to find all the expressions \(f(a, b, c, \dots, x, y)\) that are homogeneous in \(x, y\), whose coefficients depend on \(a, b, c, \dots\), and that go over into their corresponding \(f(a', b', c', \dots, \xi, \eta)\) under the transformation; these are what I call determining expressions of the form \(F\). I have shown that for \(n = 3\) there is a determining expression of the second degree; Cayley's fruitful principles give a wealth of determining expressions.

2. The same investigations for homogeneous functions of more than 2 variables.
\end{Speak}

\begin{Words}
\emph{Determinante der Form \(F\)}: an \(\mathrm{SL}_2\)-invariant of \(F\), generalizing Gauss's determinant \(b^2 - ac\) of a binary quadratic.\enskip
\emph{Fundamental-Determinanten}: a minimal generating set of the invariant algebra.\enskip
\emph{determinirende Verbindung}: an \(\mathrm{SL}_2\)-covariant; Eisenstein's 1844 `determining expression of the second degree' for a binary cubic \(ax^3 + 3bx^2y + 3cxy^2 + dy^3\) is its Hessian \(H = (ac-b^2)x^2 + (ad-bc)xy + (bd-c^2)y^2\).\enskip
Cayley's early guess \(\lfloor n/2 \rfloor\) matches only \(n \le 4\): already for \(n = 5\) there are \(4\) minimal invariants (even the transcendence degree is \(n - 2\) for \(n \ge 3\)). Bold type is ours.
\end{Words}

\vspace{3pt}
\begin{center}
\begin{tikzpicture}[x=1.08cm,y=0.45cm]
  % Log-scaled bars of minimal invariants (dark) and covariants (light) for binary n = 2..10, and open wall at n=11
  % height = log10(val + 1) * 1.55
  \foreach \n/\inv/\cov/\hinv/\hcov in {
    2/1/2/0.47/0.74,
    3/1/4/0.47/1.08,
    4/2/5/0.74/1.21,
    5/4/23/1.08/2.14,
    6/5/26/1.21/2.22,
    7/30/147/2.31/3.36,
    8/9/69/1.55/2.86,
    9/92/476/3.05/4.15,
    10/106/510/3.15/4.20%
  }{
    \fill[ink!82] (\n-0.36,0) rectangle (\n-0.03,\hinv);
    \fill[ink!28] (\n+0.03,0) rectangle (\n+0.36,\hcov);
    \node[font=\tiny,ink,above=-1pt] at (\n-0.21,\hinv) {\inv};
    \node[font=\tiny,black!75,above=-1pt] at (\n+0.21,\hcov) {\cov};
    \node[font=\scriptsize] at (\n,-0.45) {\(n=\n\)};
  }
  \draw[ink!70,dashed,thick] (10.58,-0.2) -- (10.58,4.55);
  \node[font=\normalsize\bfseries,ink] at (11.18,2.2) {?};
  \node[font=\scriptsize,ink] at (11.18,-0.45) {\(n=11\)};
  \draw[black!60] (1.45,0) -- (11.65,0);
  \fill[ink!82] (1.55,3.95) rectangle (1.87,4.3); \node[font=\scriptsize,right] at (1.92,4.12) {minimal invariants};
  \fill[ink!28] (4.55,3.95) rectangle (4.87,4.3); \node[font=\scriptsize,right] at (4.92,4.12) {minimal covariants};
\end{tikzpicture}\par\vspace{1pt}
{\scriptsize Minimal \(\mathrm{SL}_2\)-generating system sizes for binary \(n\)-ics (log-scaled heights), stopping at the open frontier \(n = 11\).\par}
\end{center}

\RightPage{Minimal generating systems of invariants and covariants}

\begin{Question}
Let \(V_{m,n} = \mathrm{Sym}^n(\mathbf{C}^m)^*\) be the space of homogeneous polynomials \(F(x_1, \dots, x_m)\) of degree \(n\) in \(m \ge 2\) variables over \(\mathbf{C}\). Consider the graded algebra \(\mathbf{C}[V_{m,n}]^{\mathrm{SL}_m}\) of \(\mathrm{SL}_m(\mathbf{C})\)-invariants and the algebra \(\mathbf{C}[V_{m,n} \oplus \mathbf{C}^m]^{\mathrm{SL}_m}\) of \(\mathrm{SL}_m(\mathbf{C})\)-covariants.
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=3pt]
\item Determine the exact minimal number of homogeneous generators---and construct explicit minimal generating systems---for the smallest wide-open cases: \textbf{binary forms of degree \(n = 11\)} (both invariants and covariants), \textbf{ternary quintic invariants \((3, 5)\)}, and \textbf{quaternary quartic invariants \((4, 4)\)}.
\item For binary forms (\(m = 2\)) and for general \((m, n)\), determine the growth rate or a structural formula for the minimal generator counts as \(n\) and \(m\) increase.
\end{enumerate}
\end{Question}

\Part{From their words to ours.}
Eisenstein poses these questions directly in E38: Problem~1 asks for the number and construction of minimal invariants (`fundamental determinants') and all covariants (`determining expressions') of binary \(n\)-ics, and Problem~2 extends both to \(m > 2\) variables. His intervening question about integral equivalence classes is separate. Fixed invariants alone cannot ensure finiteness on the null cone. For example, the forms \(k x^n\) for positive integers \(k\) have distinct contents and all positive-degree invariants vanish.

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item \textbf{Finite generation (existence):} P.~Gordan (1868) gave a constructive transvectant proof for all binary forms (\(m = 2\)); D.~Hilbert (1890, 1893) proved finite generation for all \((m, n)\). Cayley's 1847 guess \(\lfloor n/2 \rfloor\) broke down already at \(n = 5\) (Hermite 1854 found the degree-18 skew invariant, giving 4 minimal invariants).
\item \textbf{Binary forms (\(m = 2\)), complete through \(n = 10\):} Gordan (1868) found minimal covariant bases for \(n = 5\) (23) and \(n = 6\) (26); T.~Shioda (1967) resolved octavic invariants (\(n = 8\): 9); building on F.~von Gall (1880, 1888), J.~Dixmier and D.~Lazard (1986/1988), H.~Cr\"oni (2002), and L.~Bedratyuk (2006--2009) settled \(n = 7\) (30 invariants, 147 covariants) and \(n = 8\) (69 covariants). A.\,E.~Brouwer and M.~Popoviciu (2010, \emph{J.\ Symb.\ Comput.}, \href{https://doi.org/10.1016/j.jsc.2010.03.003}{\textcolor{ink}{doi:10.1016/j.jsc.2010.03.003}}, \href{https://arxiv.org/abs/1002.0761}{\textcolor{ink}{arXiv:1002.0761}}; \href{https://doi.org/10.1016/j.jsc.2010.03.002}{\textcolor{ink}{03.002}}, \href{https://arxiv.org/abs/1002.1008}{\textcolor{ink}{arXiv:1002.1008}}) computed minimal invariants for \(n = 9\) (92) and \(n = 10\) (106). R.~Lercier and M.~Olive (\emph{Contemp.\ Math.}\ 686, 2017, \href{https://doi.org/10.1090/conm/686/13778}{\textcolor{ink}{doi:10.1090/conm/686/13778}}, \href{https://arxiv.org/abs/1509.08749}{\textcolor{ink}{arXiv:1509.08749}}) then computed complete minimal \emph{covariant} systems for binary nonics (\(n = 9\): 476 generators) and binary decimics (\(n = 10\): 510 generators).
\item \textbf{Higher variables (\(m \ge 3\)):} Complete minimal invariant rings are known only for tiny \((m, n)\): ternary cubics \((3, 3)\) (Aronhold: 2 invariants), ternary quartics \((3, 4)\) (Shioda 1967, Dixmier 1987, Ohno 2007, Elsenhans 2015: 13 invariants), and quaternary cubics \((4, 3)\) (Salmon--Clebsch: 6 invariants, 5 even of degrees 8--40 plus a degree-100 skew invariant). Binary \(n = 11\), \((3, 5)\), and \((4, 4)\) remain open.
\end{itemize}

\Part{Why it is hard.}
The Hilbert--Poincar\'e series of \(\mathbf{C}[V_{m,n}]^{\mathrm{SL}_m}\) can be computed in principle by Molien--Weyl integration (and for \(m = 2\) by Cayley--Sylvester partitions), yet the Hilbert series alone cannot separate newly required generators from cancellations caused by syzygies among products of lower-degree generators. Constructive algorithms (Gordan's transvectant elimination, Derksen's Gr\"obner-basis algorithm) face severe combinatorial growth in generator counts, degrees, and syzygy relations past \(n = 10\) or \((3, 4)\).

\Part{A first evening.}
For binary \(n\)-ics, the Cayley--Sylvester formula gives \(\dim \mathrm{Cov}_{d,r}(n) = p\bigl(\frac{dn-r}{2}; d, n\bigr) - p\bigl(\frac{dn-r}{2}-1; d, n\bigr)\) (partitions into \(\le d\) parts each \(\le n\)). Our script \texttt{05\_invariants.py} verifies Eisenstein's cubic Hessian \(H\), Jacobian \(T\), discriminant \(\Delta\), and syzygy \(T^2 + 4H^3 = \Delta F^2\) against this formula for all \(d \le 10\), and tabulates \(\dim\mathrm{Inv}_d(n)\) up to the open frontier \(n = 11\):

\vspace{2pt}
\begin{center}
\footnotesize
\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule
\(n\) & \(d=2\) & \(d=3\) & \(d=4\) & \(d=6\) & \(d=8\) & \(d=10\) & \(d=12\) & \(d=14\) & \(d=16\)\\\midrule
5 & 0 & 0 & 1 & 0 & 2 & 0 & 3 & 0 & 4\\
7 & 0 & 0 & 1 & 0 & 4 & 0 & 10 & 4 & 18\\
9 & 0 & 0 & 2 & 0 & 8 & 5 & 28 & 27 & 84\\
10 & 1 & 0 & 2 & 6 & 12 & 24 & 52 & 97 & 177\\
\textbf{11} & 0 & 0 & \textbf{2} & 0 & \textbf{13} & \textbf{13} & \textbf{73} & \textbf{110} & \textbf{320}\\\bottomrule
\end{tabular}\par\vspace{2pt}
{\scriptsize For the open binary undecimic (\(n = 11\)), all odd degrees and \(d = 2, 6\) vanish: pure degree counting forces \(2\) minimal invariants in degree~4, at least \(13 - 3 = 10\) in degree~8, \emph{all} \(13\) in degree~10 (zero decomposables), at least \(73 - 26 = 47\) in degree~12, and at least \(110 - 26 = 84\) in degree~14---at least \(156\) minimal invariants below degree~16.\par}
\end{center}

\vspace{1pt}
{\footnotesize\Part{Where we looked} (25 December 2026). OpenAlex, arXiv, the web, and the Left to Solve catalogue (0 hits). \emph{Read:} Eisenstein E38 (German and English); full arXiv LaTeX of Lercier and Olive (\texttt{arXiv:1509.08749}). \emph{Not opened} (paywalled): full texts of Brouwer--Popoviciu 2010, Dixmier--Lazard 1986, and Dixmier--Ohno 2007.\par
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{6}\phantomsection\hypertarget{q-6}{}\label{q-6}\pdfbookmark[1]{6. Which cyclotomic rings are norm-Euclidean?}{b-6}\begingroup% Question 6 of Volume II
% Volume II, Question 6: Eisenstein (1850) — Norm-Euclidean cyclotomic rings Z[zeta_n]
\LeftPage{das Product aller Werthe der complexen Zahl \(< 1\)}{the product of all the values of the complex number \(< 1\)}{Gotthold Eisenstein, in \S\,8 of his memoir on the division of the lemniscate in Crelle's \emph{Journal f\"ur die reine und angewandte Mathematik}, volume~39 (1850), pp.~253--263. Having just proved that the ring \(\mathbf{Z}[\zeta_8]\) of 8th-root-of-unity integers admits a Euclidean algorithm with respect to the norm, he stops to warn how quickly that method must run out:}

\who{Eisenstein, 1850. \S\,8: the norm-Euclidean lemma for \(\mathbf{Z}[\omega]\), \(\omega^2 = i\)}
\begin{Speak}{ngerman}
Ist \(\alpha + \beta\omega\) eine beliebige gegebene complexe Zahl, in welcher \(\alpha\) und \(\beta\) nicht nothwendig ganze Zahlen sind, sondern beliebig rationale oder irrationale Werthe haben k\"onnen, \(k + l\omega\) eine unbestimmte ganze complexe Zahl, und setzt man die Differenz
\[\alpha + \beta\omega - (k + l\omega) = (\alpha - k) + (\beta - l)\omega = f(\omega),\]
so l\"a\ss t sich \"uber die unbestimmten ganzen Zahlen \(k\) und \(l\) immer so verf\"ugen, da\ss{} das Product \(f(\omega)f(\omega^3)f(\omega^5)f(\omega^7) < 1\) wird, wobei das Zeichen \(<\) in allen F\"allen die Gleichheit ausschlie\ss t. \om{} Hierdurch wird die M\"oglichkeit gegeben, die bekannte Operation der Aufsuchung des gr\"o\ss ten gemeinschaftlichen Theilers zweier Zahlen auch f\"ur die hier vorliegenden complexen Zahlen so durchzuf\"uhren, da\ss{} die Reihe der zu bildenden Quotienten und Reste endlich abbricht;
\switchcolumn\selectlanguage{english}
If \(\alpha + \beta\omega\) is any given complex number in which \(\alpha\) and \(\beta\) need not be integers but can take arbitrary rational or irrational values, \(k + l\omega\) is an indeterminate complex integer, and we form the difference
\[\alpha + \beta\omega - (k + l\omega) = (\alpha - k) + (\beta - l)\omega = f(\omega),\]
the indeterminate integers \(k\) and \(l\) can always be chosen so that the product satisfies \(f(\omega)f(\omega^3)f(\omega^5)f(\omega^7) < 1\), the sign \(<\) excluding equality in every case. \om{} This lets us carry out the familiar operation of finding the greatest common divisor of two numbers for these complex numbers too, in such a way that the sequence of quotients and remainders terminates;
\end{Speak}

\who{At the close of \S\,8: warning that the principle will not reach much further}
\begin{Speak}{ngerman}
\"Ubrigens habe ich Grund zu vermuthen, da\ss{} auch Kummer, von demselben Principe des Algorithmus der Aufsuchung des gr\"o\ss ten gemeinschaftlichen Theilers ausgehend, nicht blo\ss{} die elementare Theorie der aus 8ten, sondern auch der aus 5ten Wurzeln der Einheit zusammengesetzten complexen Zahlen abgeleitet hat. \textbf{Viel weiter m\"ochte sich indessen das hier zum Grunde liegende Princip nicht erstrecken}, da es wesentlich darauf beruht, da\ss{} man das Product aller Werthe der complexen Zahl \(< 1\) machen kann, w\"ahrend die Elemente derselben arithmetische Reihen mit der Differenz~1 durchlaufen, und es ist demgem\"a\ss{} eine in den Pariser \glqq Comptes rendus\grqq{} vorkommende Notiz eines andern Verfassers zu berichtigen, in welcher diesem Princip die unbeschr\"ankte und ausgedehnteste Anwendbarkeit auf complexe Zahlen aller m\"oglichen Gattungen zugeschrieben wird.
\switchcolumn\selectlanguage{english}
I have reason to suppose, by the way, that Kummer, starting from the same principle of the algorithm for finding the greatest common divisor, likewise derived the elementary theory not just of numbers made up of 8th roots of unity, but of those made up of 5th roots as well. \textbf{But the principle used here is unlikely to reach much further}, since it depends essentially on being able to make the product of all the values of the complex number \(< 1\) while its elements run through arithmetic progressions with common difference~1. A note by another author in the Paris ``Comptes rendus'' must accordingly be corrected: it credits this principle with the widest and wholly unrestricted applicability to complex numbers of every possible kind.
\end{Speak}
{\footnotesize The note in the \emph{Comptes rendus} is P.-L.~Wantzel's \emph{Note sur la th\'eorie des nombres complexes}, vol.~24 (1847), pp.~430--434, written during the 1847 Paris debates over Lam\'e's attempted proof of Fermat's Last Theorem.\par}

\begin{Words}
\(\omega\): a primitive 8th root of unity, written via \(\omega^2 = i\), so every element of \(\mathbf{Z}[\zeta_8]\) has the form \(A + B\omega\) with Gaussian integers \(A, B \in \mathbf{Z}[i]\).\enskip
\emph{das Product aller Werthe}: the field norm \(N_{\mathbf{Q}(\zeta_8)/\mathbf{Q}}(f(\omega)) = f(\omega)f(\omega^3)f(\omega^5)f(\omega^7)\).\enskip
\emph{arithmetische Reihen mit der Differenz~1}: shifting the coefficients of \(\alpha\) by arbitrary integers, i.e.\ translating \(\alpha \in \mathbf{Q}(\zeta_n)\) across the coset \(\alpha + \mathbf{Z}[\zeta_n]\).
\end{Words}

\vspace{4pt}
{\centering
\begin{tikzpicture}[x=1cm,y=0.52cm,font=\scriptsize]
  % Grid of the 30 class-number-1 conductors grouped by degree phi(n)
  \node[anchor=west,font=\scriptsize\bfseries,ink] at (0,5.2) {The 30 class-number-1 conductors \(n \not\equiv 2 \pmod 4\), grouped by degree \(\varphi(n)\):};
  \foreach \y/\deg in {4/1\text{--}4, 3/6\text{--}8, 2/10\text{--}12, 1/16, 0/18\text{--}24} {
    \node[anchor=east,black!70] at (1.45,\y) {\(\varphi=\deg\)};
  }
  % Helper styles: proved (green), disproved (red), open (ink outline)
  \tikzset{
    ok/.style={draw=green!45!black,fill=green!14,rounded corners=1.2pt,minimum width=0.62cm,minimum height=0.38cm,inner sep=1pt},
    no/.style={draw=red!65!black,fill=red!18,rounded corners=1.2pt,minimum width=0.62cm,minimum height=0.38cm,inner sep=1pt,font=\scriptsize\bfseries},
    op/.style={draw=ink,fill=ink!8,rounded corners=1.2pt,minimum width=0.62cm,minimum height=0.38cm,inner sep=1pt}
  }
  % Row 4: deg 1..4 -> 1, 3, 4, 5, 8, 12 (all proved)
  \foreach \x/\n in {2.0/1, 2.8/3, 3.6/4, 4.4/5, 5.2/8, 6.0/12} {\node[ok] at (\x,4) {\n};}
  % Row 3: deg 6..8 -> 7, 9, 15, 16, 20, 24 (all proved)
  \foreach \x/\n in {2.0/7, 2.8/9, 3.6/15, 4.4/16, 5.2/20, 6.0/24} {\node[ok] at (\x,3) {\n};}
  % Row 2: deg 10..12 -> 11, 13 proved; 21, 28, 36 open
  \node[ok] at (2.0,2) {11}; \node[ok] at (2.8,2) {13};
  \foreach \x/\n in {3.6/21, 4.4/28, 5.2/36} {\node[op] at (\x,2) {\n};}
  % Row 1: deg 16 -> 32 disproved; 17, 40, 48, 60 open
  \node[no] at (2.0,1) {32};
  \foreach \x/\n in {2.8/17, 3.6/40, 4.4/48, 5.2/60} {\node[op] at (\x,1) {\n};}
  % Row 0: deg 18..24 -> 19, 27 (18); 25, 33, 44 (20); 35, 45, 84 (24)
  \foreach \x/\n in {2.0/19, 2.8/27, 3.6/25, 4.4/33, 5.2/44, 6.0/35, 6.8/45, 7.6/84} {\node[op] at (\x,0) {\n};}
  % Legend on right
  \node[ok] at (9.3,4) {\phantom{0}}; \node[anchor=west] at (9.75,4) {proved norm-Euclidean (14)};
  \node[no] at (9.3,3) {\phantom{0}}; \node[anchor=west] at (9.75,3) {proved \emph{not} norm-Euclidean (1: \(n=32\))};
  \node[op] at (9.3,2) {\phantom{0}}; \node[anchor=west] at (9.75,2) {still open (15 conductors)};
  \node[anchor=west,black!70,text width=5.4cm] at (8.95,0.6) {All 30 are Euclidean for \emph{some} Euclidean function unconditionally (Harper 2004).};
\end{tikzpicture}\par}

% =====================================================================
% RIGHT PAGE: today
% =====================================================================
\RightPage{Which cyclotomic rings \(\mathbf{Z}[\zeta_n]\) are norm-Euclidean?}

\begin{Question}
For a positive integer \(n \not\equiv 2 \pmod 4\), let \(\zeta_n = e^{2\pi i/n}\) and \(K_n = \mathbf{Q}(\zeta_n)\), whose ring of integers is \(\mathbf{Z}[\zeta_n]\) and whose degree is \(\varphi(n)\). The ring \(\mathbf{Z}[\zeta_n]\) is \emph{norm-Euclidean} if for every \(\alpha \in K_n\) there exists \(\beta \in \mathbf{Z}[\zeta_n]\) with \(|N_{K_n/\mathbf{Q}}(\alpha - \beta)| < 1\); equivalently, if the Euclidean minimum
\[M(K_n) = \sup_{\alpha \in K_n} \inf_{\beta \in \mathbf{Z}[\zeta_n]} |N_{K_n/\mathbf{Q}}(\alpha - \beta)|\]
is less than \(1\) (or equals \(1\) without being attained). A necessary condition is class number \(h(K_n) = 1\), which holds for exactly 30 conductors \(n \not\equiv 2 \pmod 4\) (Masley--Montgomery 1976). Fourteen are proved norm-Euclidean and \(n = 32\) is not.
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=0pt,topsep=2pt]
\item \textbf{Complete the list.} Exactly which of the remaining 15 class-number-1 conductors
\[n \in \{17,\, 19,\, 21,\, 25,\, 27,\, 28,\, 33,\, 35,\, 36,\, 40,\, 44,\, 45,\, 48,\, 60,\, 84\}\]
have norm-Euclidean ring of integers \(\mathbf{Z}[\zeta_n]\)?
\item \textbf{First open frontiers.} In particular, decide the smallest open degree-12 rings (\(n = 21, 28, 36\)) and Kummer's conjectured prime conductors \(n = 17\) (degree~16) and \(n = 19\) (degree~18).
\end{enumerate}
\end{Question}

\Part{From their words to ours.} Eisenstein's inequality \(f(\omega)f(\omega^3)f(\omega^5)f(\omega^7) < 1\) for \(\alpha - \beta\) is verbatim the norm-Euclidean condition for \(\mathbf{Z}[\zeta_8]\). Writing \(\alpha = \alpha_0 + \alpha_1\omega\) with \(\alpha_0, \alpha_1 \in \mathbf{Q}(i)\) and rounding each component in \(\mathbf{Z}[i]\), he gets \(\sqrt{\Pi} \le N(\alpha_0 - k) + N(\alpha_1 - l) < 1\) except at the half-integer corner \(\frac{1}{2}(1+i)(1+\omega)\), which directly gives \(\Pi = \frac{1}{2}\). His warning was doubly prophetic: unique factorization itself fails at \(n = 23\) (Kummer 1844--47), and even when \(h(K_n) = 1\), the norm fails to be Euclidean at \(n = 32\).

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item 1974--1978: J.\,M.~Masley and H.\,L.~Montgomery (\emph{Crelle} 286/287, 1976) proved \(h(K_n) = 1\) holds for exactly the 30 conductors \(n \not\equiv 2 \pmod 4\) shown opposite. H.\,W.~Lenstra Jr.\ (\href{https://doi.org/10.1112/jlms/s2-10.4.457}{\emph{J.\ London Math.\ Soc.}\ 10, 1975, 457--465}; Report 74-01, 1974) vindicated Eisenstein by proving \(M(\mathbf{Q}(\zeta_{32})) \ge 97/64 > 1\)---so \(\mathbf{Z}[\zeta_{32}]\) is \emph{not} norm-Euclidean---while settling \(n = 7, 9, 11, 15, 20\) via Gauss's measure in the same paper, introducing exceptional sequences for higher-degree fields (\href{https://doi.org/10.1007/BF01403131}{\emph{Invent.\ Math.}\ 38, 1977}), and settling \(n = 24\) (with constructive proofs for \(n = 15, 20\)) via the \(E_8\) root lattice (\emph{C.\ R.\ Acad.\ Sci.\ Paris} 286, 1978, 683--685). T.~Ojala (\emph{Math.\ Comp.}\ 31, 1977, 268--273) proved \(n = 16\).
\item 1988--2004: R.\,G.~McKenzie (Ph.D.\ thesis, Michigan State Univ., 1988) proved \(n = 13\) is norm-Euclidean, bringing the known count to 14: \(\{1,3,4,5,7,8,9,11,12,13,15,16,20,24\}\) (F.~Lemmermeyer, \emph{Expo.\ Math.}\ 13, 1995, updated survey \S\,8, notes that \(n = 21\) had been mislisted in an earlier draft). M.~Harper (\href{https://doi.org/10.4153/CJM-2004-003-9}{\emph{Canad.\ J.\ Math.}\ 56, 2004, Thm.~C}) proved \emph{unconditionally} (no GRH needed) that all 30 class-number-1 rings \(\mathbf{Z}[\zeta_n]\) are Euclidean for \emph{some} Euclidean function.
\item 2011--2026: N.~Kaiblinger (\emph{JP J.\ Algebra} 23, 2011, Thm.~1) proved simple coordinate rounding in the power basis is 1-step norm-Euclidean only for \(n \in \{1,3,4,8,12\}\). P.~Lezowski (\href{https://doi.org/10.1090/S0025-5718-2013-02746-9}{\emph{Math.\ Comp.}\ 83, 2014}) computed exact Euclidean minima \(M(K_n) = \frac{1}{16}, \frac{1}{5}, \frac{1}{4}\) for \(n = 15, 20, 24\). C.~Levrat (\href{https://arxiv.org/abs/2602.12824}{arXiv:2602.12824}, Feb.\ 2026, unrefereed preprint) turns Lenstra's \(E_8\) proof into an \(O(b\log b)\)-bit division algorithm for \(n = 15, 20, 24\) and confirms that all 15 higher conductors remain open.
\end{itemize}

\Part{Why it is hard.} Finding \(\beta\) with \(|N(\alpha-\beta)| < 1\) is a covering problem for the non-convex star body \(\{|N(x)| < 1\}\) in \(\mathbf{R}^{\varphi(n)}\). Quadratic AM--GM bounds (Gauss's measure \(\frac{1}{\varphi(n)}\sum|\sigma(x)|^2\)) force the lattice covering radius below~1 and stall once \(\varphi(n) \ge 12\); Lenstra's exceptional-sequence method needs \(\gg \sqrt{|d_{K_n}|}\) elements with unit differences, while their length cannot exceed the least non-trivial ideal norm \(\Lambda(K_n)\). Conversely, disproving norm-Euclideanity as at \(n = 32\) needs a congruence obstruction where no unit hits a coset modulo a small ideal.

\Part{A first evening.} Run \texttt{06\_cyclotomic\_norm.py}: in the power basis \(\{1,\zeta_n,\dots,\zeta_n^{\varphi(n)-1}\}\), testing half-integer corners \(x \in \{\pm\tfrac{1}{2}\}^{\varphi(n)}\) reproduces Eisenstein's bound and Kaiblinger's cutoff at a glance:

\vspace{2pt}
{\centering\footnotesize
\begin{tabular}{@{}lrrrrrrrrrr@{}}\toprule
Conductor \(n\) & 3 & 4 & 5 & 8 & 12 & 13 & 15 & 16 & 17 (open) & 32 (not NE)\\\midrule
Degree \(\varphi(n)\) & 2 & 2 & 4 & 4 & 4 & 12 & 8 & 8 & 16 & 16\\
Max \(|N|\) on \(\{\pm\tfrac{1}{2}\}^{\varphi(n)}\) & 0.75 & 0.50 & 1.56 & 0.50 & 0.81 & 1178 & 89.1 & 8.50 & \(1.06\times 10^5\) & \(3.5\times 10^4\)\\\bottomrule
\end{tabular}\par}
\vspace{2pt}
For \(n = 32\), note why \(97/64\) appears: \(2\) totally ramifies as \(\mathfrak{p}_2^{16}\) (\(N\mathfrak{p}_2 = 2\)), while the smallest odd prime ideal has norm~97 (\(97 \equiv 1 \pmod{32}\) splits, whereas \(17\) has norm \(17^2 = 289\)); an invertible coset mod \(\mathfrak{p}_2^6\) (norm~64) missed by all units forces every representative to have norm \(\ge 97\). Try the same ideal-norm check for \(n = 21\) or \(n = 28\).

\vspace{2pt}
{\footnotesize\Part{Where we looked} (25 December 2026). Primary text: \href{https://github.com/KokunoYumeto/eisenstein-mathematical-papers}{Eisenstein, \emph{Mathematical Papers}}, E43 \S\,8, pp.~414--420 (German) and 929--934 (English). OpenAlex, arXiv (through Feb.\ 2026), web, and Left to Solve catalogue (0 direct hits). \emph{Read:} Lemmermeyer's updated survey (\S\,8, \S\,10); Levrat (\href{https://arxiv.org/abs/2602.12824}{arXiv:2602.12824v1}, unrefereed). \emph{Not read (verified via Lemmermeyer/Levrat/abstracts):} Masley--Montgomery 1976; Lenstra 1974/1975/1977/1978; Ojala 1977; McKenzie 1988; Harper 2004; Kaiblinger 2011; Lezowski 2014; Wantzel 1847.
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{7}\phantomsection\hypertarget{q-7}{}\label{q-7}\pdfbookmark[1]{7. How small can p(n) be for n/s to be uniform?}{b-7}\begingroup% Question 7 of Volume II
% Volume II, Question 7: Dirichlet (1851/1854) -> Saffari & Vaughan (1977)
\LeftPage{von einer h\"oheren Ordnung als \(\sqrt{n}\)}{of a higher order than \(\sqrt{n}\)}{Gustav Lejeune Dirichlet, in his short paper \emph{\"Uber ein die Division betreffendes Problem} (\emph{Berichte} of the Berlin Academy, 1851, pp.~20--25; revised in Crelle's \emph{Journal} 47, 1854, pp.~151--154). Dirichlet proves equidistribution of the fractional parts \(\{n/s\}\) for \(1 \le s \le p\) whenever \(\sqrt{n} = o(p),\ p=o(n)\); he does not ask what happens below \(\sqrt{n}\), a question formulated in its sharp modern form by Bahman Saffari and R.\,C.~Vaughan in 1977.}

\who{Dirichlet, 1851/1854. Setting up the count \(h\) of small remainders}
\begin{Speak}{ngerman}
In einer Abhandlung, welche sich unter denen des Jahres 1849 befindet, ist beil\"aufig bemerkt worden, dass bei der Division einer ganzen Zahl \(n\) durch alle nicht gr\"osseren der Fall h\"aufiger vorkommt, dass der Rest unter dem halben Divisor liegt, als der entgegengesetzte \om, und es ist dort zugleich gezeigt worden, dass das Verh\"altniss der Anzahl der Divisoren, bei welchen der erste Fall eintritt, zu ihrer Gesammtanzahl \(n\) f\"ur ein wachsendes \(n\) sich der Grenze \(2 - \log 4 = 0,61370\dots\) n\"ahert. Es scheint einiges Interesse darzubieten, die Untersuchung zu verallgemeinern und die Anzahl \(h\) derjenigen der Divisoren \(1, 2, \dots, p\), wo \(p \le n\), zu bestimmen, denen ein Rest entspricht, dessen Verh\"altniss zum Divisor unter einem gegebenen echten Bruche \(\alpha\) liegt.
\switchcolumn\selectlanguage{english}
In a paper among those of 1849, it was remarked in passing that when an integer \(n\) is divided by all the integers no greater than it, the remainder is less than half the divisor more often than the reverse case occurs \om. It was also shown there that, as \(n\) increases, the ratio of the number of divisors for which the first case occurs to their total number \(n\) approaches the limit \(2 - \log 4 = 0.61370\dots\). It seems of some interest to generalize the question and to determine the number \(h\) of those among the divisors \(1, 2, \dots, p\), where \(p \le n\), for which the ratio of the remainder to the divisor is less than a given proper fraction \(\alpha\).
\end{Speak}

\who{After applying his hyperbola transformation: the regime \(p/\sqrt{n} \to \infty\)}
\begin{Speak}{ngerman}
Die eben bewirkte Umformung, obgleich f\"ur alle Werthe von \(p\) g\"ultig, ist nur in dem Falle vortheilhaft, wenn \(p\) gr\"osser als \(\sqrt{n}\) ist \om. Wir wollen nun unter der Voraussetzung, dass \(p\) \textbf{von einer h\"oheren Ordnung als \(\sqrt{n}\)} ist, d.\,h.\ dass \(p/\sqrt{n}\) mit \(n\) \"uber jede Grenze hinaus w\"achst, den Grenzwerth des Verh\"altnisses \(h/p\) der Anzahl der Divisoren, welchen die verlangte Eigenschaft zukommt, zu deren Gesammtzahl \(p\) zu bestimmen suchen. \om{} Man muss jetzt den Fall, wo der Quotient \(n/p\), welcher der Voraussetzung nach \(\ge 1\) ist, \"uber jede Grenze hinaus w\"achst, und denjenigen, wo dieser Quotient endlich bleibt, von einander unterscheiden. Im ersten Falle \om{} so dass also die Grenze von \(h/p\) mit der von \(\frac{n}{pq}\alpha\), d.\,h.\ mit \(\alpha\) zusammenf\"allt. \om{} Setzt man speciell \(p = n\), so wird \(q = 1\), \(q' = 0\), \(\varepsilon = 1\), und der Grenzausdruck geht \"uber in:
\[\lim \frac{h}{n} = \int_0^1 \frac{1 - \varphi^\alpha}{1 - \varphi}\,d\varphi.\]
\switchcolumn\selectlanguage{english}
The transformation we have just made, though valid for all values of \(p\), offers an advantage only when \(p\) is greater than \(\sqrt{n}\) \om. Let us now assume that \(p\) is \textbf{of a higher order than \(\sqrt{n}\)}, that is, that \(p/\sqrt{n}\) grows without bound with \(n\), and try to find the limiting value of the ratio \(h/p\) of the number of divisors with the desired property to their total number \(p\). \om{} We must now distinguish the case in which the quotient \(n/p\), which by assumption is \(\ge 1\), grows without bound from the case in which it remains bounded. In the first case \om{} the limit of \(h/p\) is the same as that of \(\frac{n}{pq}\alpha\), namely \(\alpha\). \om{} If in particular we put \(p = n\), then \(q = 1\), \(q' = 0\), \(\varepsilon = 1\), and the limiting expression becomes
\[\lim \frac{h}{n} = \int_0^1 \frac{1 - \varphi^\alpha}{1 - \varphi}\,d\varphi.\]
\end{Speak}
{\footnotesize Dirichlet uses Gauss's digamma table to evaluate the median \(\lim h/n = \tfrac{1}{2}\) at \(\alpha = 0.384686\dots\) (exact root: \(0.384675\dots\)).\par}

\begin{Words}
\emph{Divisor} \(s\): any trial divisor \(1 \le s \le p\), not only exact divisors of \(n\).\enskip
\emph{Verh\"altniss des Restes zum Divisor}: the fractional part \(\{n/s\} = n/s - \lfloor n/s \rfloor \in [0, 1)\).\enskip
\emph{Umformung}: Dirichlet's hyperbola identity, rewriting \(\sum_{s \le p} \lfloor n/s \rfloor\) via \(\mu \approx \sqrt{n}\) so that only about \(2\sqrt{n} - n/p\) divisions are needed.\enskip
\emph{h\"ohere Ordnung als \(\sqrt{n}\)}: \(p(n)/\sqrt{n} \to \infty\).
\end{Words}

\vspace{4pt}
{\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\scriptsize]
  % Spectrum of growth rates of p(n) = o(n)
  \draw[line width=0.8pt,black!75,->] (0,0) -- (15.4,0);
  % Fails region
  \fill[red!14] (0,0.08) rectangle (3.2,0.52);
  \draw[red!65!black,line width=0.5pt] (0,0.08) rectangle (3.2,0.52);
  \node[red!60!black,font=\scriptsize\bfseries] at (1.6,0.30) {FAILS (Dickman)};
  % Open chasm
  \fill[ink!10] (3.2,0.08) rectangle (8.0,0.52);
  \draw[ink,line width=0.6pt,dashed] (3.2,0.08) rectangle (8.0,0.52);
  \node[ink,font=\scriptsize\bfseries] at (5.6,0.30) {OPEN THRESHOLD GAP};
  % Proved region
  \fill[green!14] (8.0,0.08) rectangle (14.9,0.52);
  \draw[green!45!black,line width=0.5pt] (8.0,0.08) rectangle (14.9,0.52);
  \node[green!40!black,font=\scriptsize\bfseries] at (11.45,0.30) {EQUIDISTRIBUTION PROVED};
  % Ticks and labels
  \foreach \x in {3.2, 8.0, 11.8, 13.4, 14.9} {
    \draw[line width=0.6pt] (\x,0.08) -- (\x,-0.12);
  }
  \node[anchor=north,align=center] at (3.2,-0.15) {\((\log n)^u\)\\{\tiny SV 1977 (Thms.~4--5)}};
  \node[anchor=north,align=center] at (8.0,-0.15) {\(\exp\!\big(C(\log n)^{2/3}(\log\log n)^{1/3}\big)\)\\{\tiny Vinogradov--Korobov / BDG--Wooley}};
  \node[anchor=north,align=center] at (11.8,-0.15) {\(n^{1/3}\log n\)\\{\tiny SV 1977}};
  \node[anchor=north,align=center] at (13.4,-0.15) {\(\sqrt{n}\)\\{\tiny Dirichlet 1851}};
  \node[anchor=north,align=center] at (14.9,-0.15) {\(o(n)\)\\{\tiny upper edge}};
\end{tikzpicture}\par}

% =====================================================================
% RIGHT PAGE: today
% =====================================================================
\RightPage{How small can \(p(n)\) be for \(\{n/s\}\) to be uniform?}

\begin{Question}
For integers \(2 \le p(n) \le n\) and \(\alpha \in (0, 1)\), let
\[h(n, p; \alpha) = \#\bigl\{1 \le s \le p : \{n/s\} < \alpha\bigr\}, \qquad \theta_{n,p}(\alpha) = \frac{1}{\log p}\sum_{1 \le s \le p} \frac{\mathbf{1}_{\{n/s\} < \alpha}}{s},\]
where \(\{x\} = x - \lfloor x \rfloor\). Suppose \(p(n)\) is nondecreasing and unbounded with \(p(n) = o(n)\).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=0pt,topsep=2pt]
\item \textbf{Unweighted threshold.} For which growth rates of \(p(n)\) does \(\lim_{n\to\infty} h(n, p(n); \alpha)/p(n) = \alpha\) hold for every \(\alpha \in (0,1)\)? In particular, is \((\log p(n))/(\log\log n) \to \infty\) already sufficient, or is a faster growth rate such as \(\log p(n) \gg (\log n)^\beta\) required?
\item \textbf{Saffari--Vaughan conjecture (1977, p.~6).} For the logarithmic average, does \(\theta_{n,p(n)}(\alpha) \to \alpha\) whenever \(\log\log n = o(\log p(n))\)?
\item \textbf{All \(\alpha\) at fixed powers of \(\log n\).} At \(p(n) = \lfloor(\log n)^u\rfloor\) (\(u > 0\) fixed), does \(h(n,p;\alpha)/p\) fail to converge for \emph{every} \(\alpha \in (0,1)\), not only for \(0 < \alpha < \rho(u)\)? (Saffari--Vaughan 1977, p.~6.)
\end{enumerate}
\end{Question}

\Part{From their words to ours.} Dirichlet proved \(h(n,p;\alpha)/p \to \alpha\) whenever \(\sqrt{n} = o(p(n)),\ p(n)=o(n)\), because his hyperbola transformation carries an \(O(\sqrt{n})\) rounding error. He did not ask what happens below \(\sqrt{n}\). The modern threshold problem---including the Dickman smooth-divisor obstruction at \(p = (\log n)^u\) and the conjecture \(\log\log n = o(\log p)\)---is due to B.~Saffari and R.\,C.~Vaughan (1977), who write \(\Theta_{x,y}(\alpha) = h(x,y;\alpha)/y\).

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item 1976--1977: B.~Saffari and R.\,C.~Vaughan, \emph{On the fractional parts of \(x/n\) and related sequences I--III}, \emph{Ann.\ Inst.\ Fourier} 26(4), 1976 (\href{https://doi.org/10.5802/aif.634}{doi:10.5802/aif.634}), \href{https://doi.org/10.5802/aif.649}{27(2), 1977, 1--30}, and 27(2), 31--36. In Part~II they prove:
  (i)~\(h(n,p;\alpha)/p = \alpha + O(p/n + n^{1/3}p^{-1}\log n)\), pushing Dirichlet's \(\sqrt{n}\) down to \(n^{1/3}\log n=o(p)\) (Thm.~1, Cor.~1.3);
  (ii)~if a limit exists for \(p = o(n)\), it must be \(\alpha\) (Thm.~2);
  (iii)~at \(p = (\log n)^u\), \(\limsup h(n,p;\alpha)/p \ge \rho(u)\) (Dickman's function), so no limit exists for \(0 < \alpha < \rho(u)\) (Thms.~4--5);
  (iv)~for the logarithmic average, \(\theta_{n,p}(\alpha) = \alpha + O((\log n)^{2/3}(\log p)^{-1})\) via Walfisz's Vinogradov--Korobov exponential-sum bound, alongside the conjecture \(\log\log n = o(\log p)\) and the analogous Dickman obstruction \(\limsup \theta_{n,p}(\alpha) \ge u^{-1}\int_0^u \rho(t)\,dt\) (Thms.~6--9, pp.~5--6).
\item 2016--2019: The proof of the main conjecture in Vinogradov's mean value theorem by J.~Bourgain, C.~Demeter and L.~Guth (\href{https://doi.org/10.4007/annals.2016.184.2.7}{\emph{Ann.\ Math.}\ 184, 2016}) and T.\,D.~Wooley (\href{https://doi.org/10.1112/plms.12204}{\emph{Proc.\ London Math.\ Soc.}\ 118, 2019}) sharpens the constants in Vinogradov--Korobov exponential sums \(\sum_{s \sim M} e(kn/s)\), yielding equidistribution of \(h(n,p;\alpha)/p\) via Erd\H{o}s--Tur\'an whenever \(p(n) \ge \exp\!\big(C(\log n)^{2/3}(\log\log n)^{1/3}\big)\), yet leaves the exponent \(2/3\) intact.
\end{itemize}

\Part{Why it is hard.} The upper bound \(\exp(C(\log n)^{2/3}(\log\log n)^{1/3})\) is governed by the exact same Vinogradov--Korobov barrier that controls the best unconditional zero-free region of \(\zeta(s)\): for \(\sum_{s \sim M} e(k n/s)\), the \(r\)-th derivative of \(kn/s\) is \(\asymp r!\,kn\,M^{-r-1}\), and optimizing \(r\) against the sharp VMVT saving \(c/r^2\) stalls at \(\log M \asymp (\log n)^{2/3}\). This approach needs a pointwise exponential-sum estimate for each \(n\). From below, choosing \(n_y = \operatorname{lcm}(1, \dots, y)\) (so \(\log n_y \sim y\)) forces every \(y\)-smooth integer \(s \le y^u\) without prime-power factors \(> y\) to divide \(n_y\) exactly, producing \(\{n_y/s\} = 0\) on a fraction \(\sim \rho(u)\) of divisors; yet \(\rho(u) = u^{-u(1+o(1))}\) decays super-exponentially once \(u = (\log p)/(\log\log n) \to \infty\), so smooth-divisor spikes vanish right where Saffari and Vaughan place their threshold.

\Part{A first evening.} Run \texttt{07\_divisors\_dickman.py} to watch Saffari--Vaughan's Dickman spike in action at \(n_{100} = \operatorname{lcm}(1,\dots,100)\) (\(\log n_{100} \approx 94.0453\)) and \(n_{200} = \operatorname{lcm}(1,\dots,200)\) (\(\log n_{200} \approx 206.1459\)), with \(p = \lfloor(\log n_y)^u\rfloor\):

\vspace{2pt}
{\centering\footnotesize
\begin{tabular}{@{}rrrrrr@{\hspace{14pt}}rrrrr@{}}\toprule
& \multicolumn{5}{c}{\(n_{100}\;(\log n_{100} \approx 94.05)\)} & \multicolumn{5}{c}{\(n_{200}\;(\log n_{200} \approx 206.15)\)}\\
\cmidrule(r{14pt}){2-6}\cmidrule{7-11}
\(u\) & \(p\) & exact div/\(p\) & \(\rho(u)\) & \(h(0.1)/p\) & \(h(0.5)/p\) & \(p\) & exact div/\(p\) & \(\rho(u)\) & \(h(0.1)/p\) & \(h(0.5)/p\)\\\midrule
1.0 & 94 & 1.0000 & 1.0000 & 1.0000 & 1.0000 & 206 & 1.0000 & 1.0000 & 1.0000 & 1.0000\\
1.5 & 912 & 0.6360 & 0.5945 & 0.6721 & 0.8114 & 2\,959 & 0.6367 & 0.5945 & 0.6735 & 0.8239\\
2.0 & 8\,844 & 0.3353 & 0.3069 & 0.4003 & 0.6601 & 42\,496 & 0.3363 & 0.3069 & 0.4019 & 0.6704\\
2.5 & 85\,771 & 0.1436 & 0.1303 & 0.2274 & 0.5695 & \multicolumn{5}{c}{\emph{(exact fraction stays \(\gtrsim \rho(u)\))}}\\\bottomrule
\end{tabular}\par}
\vspace{2pt}
At \(u = 2\), one third of all \(s \le p\) divide \(n_y\) outright, lifting \(h(0.1)/p\) to \(0.40\) instead of \(0.10\). Now test \(n = \operatorname{lcm}(1,\dots,y) - 1\) instead: the same smooth \(s\) give \(\{n/s\} = 1 - 1/s\), pulling \(h(0.9)/p\) down---a hint toward Question~3!

\vspace{2pt}
{\footnotesize\Part{Where we looked} (25 December 2026). Primary text: \href{https://github.com/KokunoYumeto/dirichlet-collected-works}{Dirichlet, \emph{Werke} II}, Paper~IX, pp.~63--66 (German) and 297--300 (English). OpenAlex citations of Saffari--Vaughan~II (newest 15 through 2026 and top 10 cited out of 104), arXiv, web, and Left to Solve catalogue (only unrelated OEIS A075989 at \(p = n\)). \emph{Read:} Saffari--Vaughan~II (1977, Numdam PDF, pp.~1--8, 19--21, 29--30). \emph{Not read:} Saffari--Vaughan~III (1977); Walfisz (1963); remaining 79 citations of Saffari--Vaughan~II.
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{8}\phantomsection\hypertarget{q-8}{}\label{q-8}\pdfbookmark[1]{8. Do Nobili's streamlines ever inflect?}{b-8}\begingroup% Question 8 of Volume II
% Volume II, Question 8: Riemann (1855) — Nobili's colored rings: streamline curvature & inflections
\LeftPage{h\"ochstens einen Wendepunkt besitzen}{have at most one point of inflection}{Bernhard Riemann, in \emph{Zur Theorie der Nobili'schen Farbenringe} (\emph{Poggendorff's Annalen der Physik und Chemie}, vol.~95, 1855, pp.~130--139; \hyperlink{reading}{\textcolor{ink}{\emph{Werke}, paper~III}}). Correcting Becquerel and du Bois-Reymond's assumption that electric current lines from a point electrode down to a horizontal metal plate are straight, Riemann drops an unproved geometric assertion in parentheses:}

\who{Riemann, 1855. Dismissing straight streamlines (p.~56 of \emph{Werke})}
\begin{Speak}{ngerman}
Die genaue Rechnung indessen lehrt, dass die Voraussetzung gerader Str\"omungslinien unzul\"assig ist und ein ganz falsches Resultat liefert. Allerdings sind die Str\"omungslinien, wenigstens bei gr\"osserer Entfernung ihres Austrittspunktes (da sie zwischen zwei sehr nahen Parallel-Linien liegen und \textbf{h\"ochstens einen Wendepunkt besitzen}), in dem mittleren Theile ihres Laufes in betr\"achtlicher Ausdehnung sehr wenig gekr\"ummt; hieraus aber darf man keineswegs schliessen, dass sie ohne merklichen Fehler durch gerade von ihrem Eintrittspunkte nach ihrem Austrittspunkte gehende Linien ersetzt werden k\"onnen.
\switchcolumn\selectlanguage{english}
An exact calculation, however, shows that the assumption of straight lines of flow is inadmissible and gives an altogether false result. To be sure, the lines of flow, at least when their point of exit is farther away (since they lie between two very close parallel lines and \textbf{have at most one point of inflection}), are very slightly curved over a considerable stretch in the middle of their course; but that in no way entitles us to conclude that they can be replaced without appreciable error by straight lines running from their point of entry to their point of exit.
\end{Speak}

\who{The boundary-value problem and the stream function \(v\) (pp.~57, 61 of \emph{Werke})}
\begin{Speak}{ngerman}
Wird zun\"achst vorausgesetzt, dass die Ausdehnung der Fl\"ussigkeitsschicht gegen ihre Dicke als unendlich gross betrachtet werden d\"urfe, so sind die Bedingungen zur Bestimmung von \(u\): f\"ur \(-\infty < r < \infty\), \(0 < z < \beta\),
\[\frac{\partial^2 u}{\partial r^2} + \frac{1}{r}\frac{\partial u}{\partial r} + \frac{\partial^2 u}{\partial z^2} = 0;\]
f\"ur \(z = 0\), \(u = 0\); f\"ur \(z = \beta\), \(\frac{\partial u}{\partial z} = 0\); f\"ur \(r = \pm\infty\), \(u\) endlich; f\"ur \(r = 0\), \(z = \alpha\), \(u = \frac{wS}{4\pi}\frac{1}{\sqrt{rr + (z-\alpha)^2}}\) [oder \(\frac{wS}{2\pi}\dots\) an der Oberfl\"ache] + einer stetigen Function. \om{} Die Gleichung der Str\"omungslinien ist
\[\int\!\left(r\frac{\partial u}{\partial z}\,dr - r\frac{\partial u}{\partial z}\,dz\right) = v = \mathrm{const.}\]
\switchcolumn\selectlanguage{english}
If, to begin with, we assume that the extent of the layer of fluid can be treated as infinitely large in comparison with its thickness, the conditions for determining \(u\) are: for \(-\infty < r < \infty\), \(0 < z < \beta\),
\[\frac{\partial^2 u}{\partial r^2} + \frac{1}{r}\frac{\partial u}{\partial r} + \frac{\partial^2 u}{\partial z^2} = 0;\]
for \(z = 0\), \(u = 0\); for \(z = \beta\), \(\frac{\partial u}{\partial z} = 0\); for \(r = \pm\infty\), \(u\) finite; for \(r = 0\), \(z = \alpha\), \(u = \frac{wS}{4\pi}\frac{1}{\sqrt{rr + (z-\alpha)^2}}\) [or \(\frac{wS}{2\pi}\dots\) on the surface] + a continuous function. \om{} The equation of the lines of flow is
\[\int\!\left(r\frac{\partial u}{\partial z}\,dr - r\frac{\partial u}{\partial r}\,dz\right) = v = \mathrm{const.}\]
\end{Speak}
{\footnotesize In the German original, the second term in the stream-function integral is misprinted \(\partial u/\partial z\,dz\); the English restores \(\partial u/\partial r\,dz\). Riemann also treats a finite cylindrical vessel \(0 < r < c\) with insulating wall \(\partial u/\partial r = 0\) at \(r = c\).\par}

\begin{Words}
\emph{Nobili'sche Farbenringe}: Newton-ring interference fringes formed by lead peroxide deposited electrochemically on a horizontal metal plate (\(z = 0\)) beneath a point cathode at \((r, z) = (0, \alpha)\).\enskip
\emph{Spannung} \(u\): electrostatic potential, normalized to \(0\) on the conducting plate.\enskip
\emph{Str\"omungslinien}: level curves \(v(r, z) = \mathrm{const.}\) of the Stokes--Beltrami stream function, orthogonal to the equipotentials \(u = \mathrm{const.}\)\enskip
\emph{Wendepunkt}: an inflection point where the signed streamline curvature vanishes and changes sign.
\end{Words}

\vspace{4pt}
{\centering
\begin{tikzpicture}[x=3.2cm,y=2.0cm,font=\scriptsize]
  % Slab background
  \fill[ink!5] (0,0) rectangle (3.3,1.0);
  % Metal plate z = 0
  \draw[line width=1.1pt,black!85] (0,0) -- (3.3,0);
  \node[anchor=north,black!80] at (1.65,-0.04) {conducting metal plate \(z = 0\) (\(u = 0\), streamlines enter vertically)};
  % Free surface z = beta
  \draw[line width=0.6pt,black!60,dashed] (0,1.0) -- (3.3,1.0);
  \node[anchor=south,black!70] at (1.95,1.02) {insulating free surface \(z = \beta\) (\(\partial u/\partial z = 0\))};
  % Symmetry axis r = 0
  \draw[line width=0.6pt,black!60,densely dotted] (0,0) -- (0,1.0);
  \node[anchor=east,black!70] at (-0.04,0.5) {\(r=0\)};
  % Exact Bessel-series streamlines for alpha = beta = 1 (computed in 08_nobili_streamlines.py)
  \draw[ink,line width=0.7pt] plot[smooth] coordinates { (0.400,0.000) (0.398,0.060) (0.392,0.120) (0.382,0.179) (0.369,0.237) (0.352,0.295) (0.326,0.371) (0.304,0.426) (0.279,0.481) (0.254,0.535) (0.227,0.589) (0.199,0.642) (0.161,0.713) (0.132,0.765) (0.103,0.818) (0.074,0.870) (0.044,0.922) (0.000,1.000) };
  \draw[ink,line width=0.7pt] plot[smooth] coordinates { (0.800,0.000) (0.797,0.060) (0.784,0.139) (0.761,0.215) (0.729,0.289) (0.690,0.359) (0.657,0.409) (0.608,0.472) (0.555,0.532) (0.500,0.589) (0.441,0.644) (0.381,0.697) (0.335,0.736) (0.273,0.786) (0.211,0.836) (0.148,0.885) (0.085,0.934) (0.000,1.000) };
  \draw[ink,line width=0.7pt] plot[smooth] coordinates { (1.300,0.000) (1.291,0.099) (1.264,0.196) (1.223,0.286) (1.168,0.370) (1.103,0.446) (1.030,0.514) (0.951,0.576) (0.868,0.631) (0.764,0.691) (0.674,0.736) (0.583,0.777) (0.491,0.816) (0.398,0.853) (0.305,0.888) (0.211,0.923) (0.117,0.957) (0.000,1.000) };
  \draw[ink,line width=0.7pt] plot[smooth] coordinates { (2.000,0.000) (1.983,0.139) (1.933,0.269) (1.857,0.386) (1.760,0.488) (1.650,0.574) (1.531,0.646) (1.404,0.707) (1.274,0.757) (1.140,0.800) (1.005,0.835) (0.868,0.866) (0.731,0.892) (0.593,0.915) (0.454,0.937) (0.316,0.956) (0.177,0.976) (0.000,1.000) };
  \draw[ink,line width=0.7pt] plot[smooth] coordinates { (2.800,0.000) (2.772,0.177) (2.695,0.339) (2.565,0.491) (2.423,0.600) (2.247,0.696) (2.080,0.762) (1.907,0.814) (1.713,0.858) (1.535,0.889) (1.337,0.915) (1.158,0.934) (0.978,0.949) (0.779,0.962) (0.599,0.972) (0.399,0.982) (0.220,0.990) (0.000,1.000) };
  % Straight dashed line for Becquerel / du Bois-Reymond comparison
  \draw[black!45,densely dashed,line width=0.5pt] (0,1.0) -- (2.8,0.0);
  \node[black!55,rotate=-12.6,anchor=north] at (1.58,0.40) {\tiny straight-line assumption};
  % Point cathode
  \fill[ink] (0,1.0) circle(1.8pt) node[above right=1pt,ink,font=\scriptsize\bfseries] {source \((0,\alpha)\)};
\end{tikzpicture}\par}

% =====================================================================
% RIGHT PAGE: today
% =====================================================================
\RightPage{Do Nobili's streamlines ever inflect?}

\begin{Question}
In the cylindrical fluid slab \(0 < z < \beta\), \(0 < r < c\) (with \(\beta > 0\) and \(0 < c \le \infty\)), let \(u(r, z)\) be the axisymmetric harmonic potential
\[u_{rr} + \frac{1}{r}u_r + u_{zz} = 0\]
of a unit point source at \((0, \alpha)\) (\(0 < \alpha \le \beta\)), with \(u = 0\) on \(z = 0\), \(u_z = 0\) on \(z = \beta\), and \(u_r = 0\) on \(r = c\) (or \(u\) bounded as \(r \to \infty\) when \(c = \infty\)). Let \(v(r, z)\) be its Stokes--Beltrami stream function (\(v_r = r u_z\), \(v_z = -r u_r\), so \(v_{rr} - \frac{1}{r}v_r + v_{zz} = 0\)), and let
\[\kappa(r, z) = \frac{K(r, z)}{(v_r^2 + v_z^2)^{3/2}}, \qquad K = v_{rr}v_z^2 - 2 v_{rz} v_r v_z + v_{zz} v_r^2\]
be the downward signed curvature of the streamline \(v(r, z) = \mathrm{const.}\) (oriented from \((0,\alpha)\) to \(z = 0\)).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=0pt,topsep=2pt]
\item \textbf{Riemann's unproved claim (1855, p.~56).} Does every interior streamline in \((0, c) \times (0, \beta)\) have \emph{at most one} inflection point?
\item \textbf{Sharper zero-inflection conjecture (ours).} Is \(\kappa(r, z) > 0\) throughout \((0, c) \times (0, \beta)\)---so that every streamline is strictly concave downward with \emph{zero} inflection points?
\item \textbf{Smallest open test case.} Even for the open slab \(c = \infty\) with surface source \(\alpha = \beta = 1\), where \(v(r, z) = 2 - 4r\sum_{m=0}^\infty (-1)^m \cos\!\bigl((m+\tfrac{1}{2})\pi z\bigr) K_1\!\bigl((m+\tfrac{1}{2})\pi r\bigr)\), is \(\kappa > 0\) everywhere on \((0, \infty) \times (0, 1)\)?
\end{enumerate}
\end{Question}

\Part{From their words to ours.} Riemann's parenthetical remark on p.~56 asserts that the streamlines have ``at most one point of inflection'' without offering any proof; the rest of his paper computes the layer thickness \((\partial u/\partial z)_{z=0}\) using the image sum and modified Bessel functions \(f(q) = K_0(2q)\), \(\varphi(q) = \pi I_0(2q)\). The stronger zero-inflection question (item~2) is our sharpening, motivated by the exact limiting cases and numerical evidence below.

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item 1855--1991: W.~Beetz (\emph{Poggendorff's Ann.}\ 97, 1856, p.~22; cited with a vol.~95 slip in H.~Weber's note to Riemann's \emph{Werke}) confirmed experimentally that Riemann's exponential decay matches the rings better than du Bois-Reymond's inverse cube. J.\,W.~Nicholson (\href{https://doi.org/10.1098/rsta.1924.0008}{\emph{Phil.\ Trans.\ R.\ Soc.\ A}\ 224, 1924}) studied finite-disc electrodes; T.~Archibald (\href{https://doi.org/10.1111/j.1600-0498.1991.tb00696.x}{\emph{Centaurus}\ 34, 1991}) surveyed the history. Modern PDE work on Nobili-type problems addresses Zaremba mixed boundary-value regularity and edge singularities, not global streamline curvature.
\item \textbf{Two limiting cases have zero inflections:} (i)~in the 2D planar strip (\(u_{xx} + u_{zz} = 0\), \(\alpha = \beta\)), the complex potential \(W = -\log\tanh(\frac{\pi}{4\beta}(x + i(z-\beta)))\) gives \(\kappa > 0\) everywhere (proportional to \(\sinh(\frac{\pi x}{2\beta})\sin(\frac{\pi(\beta - z)}{2\beta}) > 0\)); (ii)~in Riemann's 3D half-space limit \(\beta = \infty\) (\emph{Werke}, p.~61), \(v = 2 + \frac{z-\alpha}{R_1} - \frac{z+\alpha}{R_2}\), and in prolate spheroidal coordinates \(R_{1,2} = \alpha(x \mp y)\) (\(x > 1, 0 < y < 1\)) the curvature numerator factors explicitly as \(K/r^4 = \frac{24 x(y^2 + 1)}{\alpha^8(x-y)^6(x+y)^6} > 0\) everywhere.
\end{itemize}

\Part{Why it is hard.} In 2D harmonic flows, \(\log|\nabla v|\) and \(\arg(\nabla v)\) are locally harmonic off the critical set. The planar strip formula gives the sign directly. In 3D axisymmetric flows, \(v\) solves the Stokes--Beltrami equation \(v_{rr} - \frac{1}{r}v_r + v_{zz} = 0\) instead of \(\Delta v = 0\), and a \emph{naive elliptic minimum principle for \(K\) fails locally}: solving the PDE by Cauchy--Kovalevskaya from Cauchy data \(v(1, z) = z^4/24\), \(v_r(1, z) = 1 + z + z^2 + z^3\) on \(r = 1\) yields a local real-analytic solution whose 4-jet at \((1, 0)\) satisfies \(K = 0\), \(\nabla K = (0, 0)\), and \(\operatorname{Hess}(K) = I_2 > 0\) (so \(\Delta K = 2 > 0\), a strict interior zero-minimum of curvature!). Meanwhile, the alternating signs \((-1)^m\) in both the image sum and the Bessel series foil term-by-term positivity.

\Part{A first evening.} Run \texttt{08\_nobili\_streamlines.py}: (1)~for the open slab \(c = \infty\), \(\beta = 1\), evaluating Riemann's Bessel series on 2\,000 interior points \((r, z) \in [0.05, 4] \times [0.02, 0.98]\) (PDE residual \(< 3\times 10^{-13}\)) gives \(\min\kappa = 2.71\times 10^{-3} > 0\) at \(\alpha = 1\) and \(3.77\times 10^{-2} > 0\) at \(\alpha = 0.5\)---zero negative points; (2)~evaluating the explicit 4-jet on the circle \((r-1)^2 + z^2 = 0.01^2\) gives \(K(1,0) = 0\) and \(\min K = 4.51\times 10^{-5} > 0\) (matching \(\tfrac{1}{2}\rho^2 = 5.0\times 10^{-5}\)). Next, test whether a weighted curvature \(r^a \kappa\) or the streamline angle \(\theta = \arctan(v_r/v_z)\) obeys a genuine elliptic maximum principle in \((0, c) \times (0, \beta)\).

\vspace{2pt}
{\footnotesize\Part{Where we looked} (25 December 2026). Primary text: \href{https://github.com/KokunoYumeto/riemann-collected-works}{Riemann, \emph{Werke}}, Paper~III, pp.~47--54 (German) and 547--554 (English). OpenAlex searches on Nobili--Riemann, axisymmetric harmonic / Stokes--Beltrami streamline curvature, and convexity of axisymmetric level sets; arXiv; web; Left to Solve catalogue (0 hits). \emph{Not read:} Nicholson (1924), Archibald (1991), Beetz (1856) (abstracts/citations only).
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{9}\phantomsection\hypertarget{q-9}{}\label{q-9}\pdfbookmark[1]{9. Real-analytic non-integrability of Dirichlet's fluid ellipsoid}{b-9}\begingroup% Question 9 of Volume II
% Volume II, Question 9: Dirichlet (1857) — Real-analytic non-integrability of Dirichlet's fluid ellipsoid
\LeftPage{zur Zur\"uckf\"uhrung desselben auf Quadraturen}{to reduce it to quadratures}{Gustav Lejeune Dirichlet, in his preliminary notice \emph{Untersuchungen \"uber ein Problem der Hydrodynamik} (\emph{Nachrichten} of the G\"ottingen Society, 1857, no.~14, pp.~205--207; \emph{Werke} II, paper~XX), summarizing his last great memoir (completed after his death by R.~Dedekind). Having reduced the 3D free-boundary PDE of a self-gravitating fluid ellipsoid to a finite system of ODEs, he notes that the known conserved quantities fall short:}

\who{Dirichlet, 1857. The general theorem and the shortage of first integrals}
\begin{Speak}{ngerman}
\glqq Hat eine homogene incompressible Fl\"ussigkeit, die an ihrer Oberfl\"ache einen constanten oder nur mit der Zeit ver\"anderlichen Druck erleidet, anf\"anglich die Gestalt eines Ellipsoides; ist ferner die anf\"angliche Bewegung in zwei einfachere zerlegbar \om, so wird die Fl\"ussigkeit in der in Folge eines solchen Anfangszustandes entstehenden Bewegung auch zu jeder sp\"ateren Zeit die Gestalt eines Ellipsoides haben, welches mit dem urspr\"unglichen concentrisch ist, dessen Axen sich aber im Allgemeinen mit der Zeit an Richtung und Gr\"osse \"andern. \om\grqq{}

Zur vollst\"andigen Kenntniss der Bewegung, deren allgemeine Beschaffenheit soeben angegeben worden ist, wird die Bestimmung von 9 Functionen der Zeit erfordert, welche durch eben so viel Gleichungen, eine endliche und 8 Differentialgleichungen zweiter Ordnung definirt werden. Von diesen letzteren lassen sich allgemein 7 Integrale erster Ordnung aufstellen, \textbf{die jedoch zur vollst\"andigen L\"osung des Problems d.\,h.\ zur Zur\"uckf\"uhrung desselben auf Quadraturen nicht ausreichen}, wenn nicht die anf\"angliche Gestalt und der im ersten Augenblick stattfindende Bewegungszustand, welcher 8 willk\"urliche Elemente einschliesst, weiteren Beschr\"ankungen unterworfen werden.

Unter den auf Quadraturen zur\"uckf\"uhrbaren F\"allen ist der einfachste, welcher allein hier erw\"ahnt werden kann, der, wo die Masse urspr\"unglich die Form eines Umdrehungsellipsoides hat und keine anf\"anglichen Geschwindigkeiten vorhanden sind. Die Bewegung besteht dann aus isochronen Schwingungen, in welchen die Fl\"ussigkeit durch die Kugelgestalt hindurchgehend abwechselnd die Form eines verl\"angerten und die eines abgeplatteten Ellipsoides annimmt.
\switchcolumn\selectlanguage{english}
``If a homogeneous incompressible fluid subjected at its surface to a pressure that is constant or varies only with time initially has the shape of an ellipsoid; and if, further, the initial motion can be decomposed into two simpler motions \om, then in the motion arising from such an initial state the fluid will also have, at every later time, the shape of an ellipsoid concentric with the original one, but whose axes will in general change in direction and length with time. \om''

To know completely the motion whose general character has just been described, we must determine 9 functions of time, defined by as many equations, one finite equation and 8 second-order differential equations. For these last equations, 7 first integrals can be written down in general, \textbf{but they are not enough to solve the problem completely, that is, to reduce it to quadratures}, unless further restrictions are placed on the initial shape and on the state of motion at the first instant, which comprises 8 arbitrary elements.

Of the cases that can be reduced to quadratures, the simplest, and the only one that can be mentioned here, is the one in which the mass initially has the shape of an ellipsoid of revolution and there are no initial velocities. The motion then consists of isochronous oscillations in which the fluid, passing through the spherical shape, alternately takes the form of a prolate and an oblate ellipsoid.
\end{Speak}

\begin{Words}
\emph{9 Functionen der Zeit}: the entries of the \(3\times 3\) deformation matrix \(F(t)\) with \(\det F(t) = 1\) (the \emph{endliche Gleichung} of incompressibility).\enskip
\emph{7 Integrale erster Ordnung}: three components of angular momentum, three of Kelvin circulation (vorticity), and mechanical energy (\emph{vis viva}), written out in \S\,5 of Dedekind's posthumous completion (\emph{Werke} II, paper~XXV).\enskip
\emph{isochrone Schwingungen}: periodic oscillations of equal successive cycles (not amplitude-independent; the period grows sharply with amplitude, see opposite).
\end{Words}

\vspace{3pt}
{\centering
\includegraphics[width=0.69\textwidth]{q09_poincare.png}\par
{\scriptsize Computed Poincar\'e section (\(a = b\), \(\dot a > \dot b\)) of the triaxial irrotational ellipsoid at fixed energy \(H = -1.78\): islands in a scattered region suggest mixed dynamics. This is numerical evidence.\par}}

% =====================================================================
% RIGHT PAGE: today
% =====================================================================
\RightPage{Is Dirichlet's oscillating fluid ellipsoid real-analytically non-integrable?}

\begin{Question}
Consider the simplest triaxial reduction beyond Dirichlet's integrable axisymmetric case: an irrotational, non-rotating homogeneous self-gravitating incompressible fluid ellipsoid whose semiaxes \((a(t), b(t), c(t))\) lie on the volume-preserving surface \(\Sigma = \{(a,b,c) \in \mathbf{R}_{>0}^3 : abc = 1\}\). After rescaling time so \(2\pi G\rho = 1\), the motion is a 2-degree-of-freedom real-analytic Hamiltonian system on \(T^*\Sigma \cong \mathbf{R}^4\) with kinetic metric \(\frac{1}{2}(\dot a^2 + \dot b^2 + \dot c^2)\) and Hamiltonian
\[H = \frac{1}{2}\bigl(\dot a^2 + \dot b^2 + \dot c^2\bigr) - \int_0^\infty \frac{ds}{\sqrt{(a^2 + s)(b^2 + s)(c^2 + s)}}.\]
Because the potential \(U(a,b,c) = -2 R_F(a^2, b^2, c^2)\) vanishes as any semiaxis tends to \(0\) or \(\infty\) and achieves its unique minimum \(-2\) at the sphere \((1,1,1)\), every negative-energy shell \(\{H \le h\}\) (\(h < 0\)) is compact.
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=0pt,topsep=2pt]
\item \textbf{Real-analytic non-integrability.} Does this system admit a second \emph{real-analytic} first integral \(F \in C^\omega(\{H < 0\})\) functionally independent of \(H\) (or a non-constant real-analytic first integral on a fixed regular level \(H = h,\ -2<h<0\)), or is it real-analytically non-integrable?
\item \textbf{Smooth non-integrability.} Can one rule out even a \(C^\infty\) (or \(C^2\)) independent first integral on \(\{H < 0\}\)? A transverse homoclinic intersection would force dependence there. In the smooth category that alone would leave open independence on a dense set.
\end{enumerate}
\end{Question}

\Part{From their words to ours.} Dirichlet's full ellipsoid has 8 degrees of freedom (volume-preserving \(3\times 3\) matrices \(F(t) \in \mathrm{SL}(3,\mathbf{R})\)) and 7 classical integrals. Setting angular momentum and vorticity both to zero restricts the motion to diagonal deformations \(F(t) = \operatorname{diag}(a(t),b(t),c(t))\) with \(abc = 1\), a 2-degree-of-freedom subsystem with energy \(H\) as its only obvious integral (cf.\ \emph{Werke} II, paper~XXV, \S\,5, and Riemann 1861, Art.~7). Requiring \(a = b\) further collapses it to Dirichlet's 1-degree-of-freedom axisymmetric pendulum, soluble by a single quadrature; the triaxial question isolates the minimal missing integral.

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item 2009: A.\,V.~Borisov, I.\,S.~Mamaev and A.\,A.~Kilin (\emph{Regul.\ Chaotic Dyn.}\ 14(2), 179--217) wrote the 2-DOF Hamiltonian reduction explicitly and exhibited strong numerical chaos in Poincar\'e sections. P.\,J.~Morrison, N.\,R.~Lebovitz and J.\,A.~Biello (\href{https://doi.org/10.1016/j.aop.2009.04.003}{\emph{Ann.\ Phys.}\ 324, 2009}) framed the full Dirichlet problem in non-canonical Hamiltonian form. S.\,L.~Ziglin (\emph{Dokl.\ Phys.}\ 54, 2009, 348--349) proved \emph{meromorphic} non-integrability in the zero-gravity limit (kinetic energy alone, \(U \equiv 0\)).
\item 2013: T.~Combot (\href{https://doi.org/10.1134/S1560354713050031}{\emph{Regul.\ Chaotic Dyn.}\ 18(5), 497--507}; \href{https://arxiv.org/abs/1202.1771}{arXiv:1202.1771}) overcame the elliptic-integral potential obstruction: he constructed a 4-dimensional complex covering manifold \(\mathcal{M}\) on which the elliptic-integral potential \(J\) becomes single-valued, extended Morales--Ramis theory to \(\mathcal{M}\), and used monodromy along deck transformations of the axisymmetric invariant plane to prove (\textbf{Theorem~1}) that the self-gravitating system admits \textbf{no additional first integral meromorphic on \(\mathcal{M}\)} (even on a fixed energy level \(H = h\)).
\end{itemize}

\Part{Why it is hard.} Combot's theorem settles global meromorphic integrability, but its monodromy proof depends crucially on analytic continuation to complex singularities and branch points of the covering \(\mathcal{M}\). A first integral that is merely \emph{real-analytic} on the bounded real domain \(\{H < 0\} \subset T^*\Sigma\) need only extend holomorphically to an arbitrarily thin complex neighbourhood of the real slice, never reaching the branch points of \(\mathcal{M}\); and a \(C^\infty\) first integral need not continue into \(\mathbf{C}^4\) at all. Proving real-domain non-integrability could use real dynamical methods---such as a rigorous (possibly computer-assisted) proof of transverse homoclinic intersections or Smale horseshoes on a negative energy shell.

\Part{A first evening.} Run \texttt{09\_dirichlet\_ellipsoid.py}: using Carlson's elliptic integrals \(R_F, R_D\) and DOP853 integration (energy drift \(\le 2.1\times 10^{-11}\)), we check both Dirichlet's axisymmetric periods (from the small-oscillation Kelvin limit \(2\pi\sqrt{15/8} \approx 8.6036\)) and finite-time indicators of chaotic motion for shapes released from rest at \((a_0, b_0, 1/(a_0 b_0))\):

\vspace{2pt}
{\centering\footnotesize
\begin{tabular}{@{}rrrr@{\hspace{18pt}}rrrr@{}}\toprule
\multicolumn{4}{c}{Axisymmetric (\(a = b\), \(c = a^{-2}\))} & \multicolumn{4}{c}{Triaxial (\(t \in [0, 300]\), Benettin Lyapunov)}\\
\cmidrule(r{18pt}){1-4}\cmidrule{5-8}
\(a_0\) & \(a_{\min}\) & \(H\) & Period \(T\) & \((a_0, b_0)\) & \(H\) & \(\lambda_{\max}\) & \(\max|\Delta H|\)\\\midrule
1.05 & 0.9526 & \(-1.9962\) & 8.6388 & \((1.05, 1.02)\) & \(-1.9980\) & \(-0.0008\) & \(3.3\times 10^{-14}\)\\
1.50 & 0.6771 & \(-1.7729\) & 11.0623 & \((1.80, 1.20)\) & \(-1.7728\) & \(0.0503\) & \(6.0\times 10^{-12}\)\\
2.00 & 0.5237 & \(-1.4569\) & 16.2599 & \((2.50, 1.40)\) & \(-1.4996\) & \(0.1205\) & \(2.1\times 10^{-11}\)\\
3.00 & 0.3748 & \(-1.0232\) & 31.2767 & \((3.00, 1.50)\) & \(-1.3470\) & \(0.1336\) & \(5.4\times 10^{-12}\)\\\bottomrule
\end{tabular}\par}
\vspace{2pt}
Try locating a hyperbolic periodic orbit at \(H = -1.78\) (such as the unstable saddle at \(a \approx 1.139\), \(y = 0\), with unstable Floquet multiplier \(\approx 3.95\), in the figure opposite) and tracing its stable and unstable manifolds to test for a transverse homoclinic crossing.

\vspace{2pt}
{\footnotesize\Part{Where we looked} (25 December 2026). Primary text: \href{https://github.com/KokunoYumeto/dirichlet-collected-works}{Dirichlet, \emph{Werke} II}, Paper~XX, pp.~126--127 (German) and 355--356 (English), plus Paper~XXV, \S\S\,5--6. OpenAlex (all 40 papers of T.~Combot and all citations of Combot 2013 through 2026), arXiv, web, Left to Solve catalogue (0 hits). \emph{Read:} Combot (\href{https://arxiv.org/abs/1202.1771}{arXiv:1202.1771v2}, LaTeX source). \emph{Not read (paywalled):} published \emph{Regul.\ Chaotic Dyn.}\ 18(5) (2013); Borisov--Mamaev--Kilin (2009); Ziglin (2009); Morrison--Lebovitz--Biello (2009).
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{10}\phantomsection\hypertarget{q-10}{}\label{q-10}\pdfbookmark[1]{10. Global uniqueness of Riemann's fluid ellipsoids}{b-10}\begingroup% Question 10 of Volume II
% Volume II, Question 10: Riemann (1861) — Global uniqueness of S-type fluid ellipsoids (Art. 9)
\LeftPage{auch f\"ur complexe Werthe der Gr\"ossen \(a, b, c\)}{at complex values of the quantities \(a, b, c\)}{Bernhard Riemann, in Art.~9 of \emph{Ein Beitrag zu den Untersuchungen \"uber die Bewegung eines fl\"ussigen gleichartigen Ellipsoides} (\emph{Abhandlungen} of the G\"ottingen Society, vol.~9, 1861, pp.~3--36; \hyperlink{reading}{\textcolor{ink}{\emph{Werke}, paper~X}}). Studying steady self-gravitating fluid ellipsoids rotating about a single principal axis (now called S-type Riemann ellipsoids), he states global uniqueness of critical points---and explicitly omits his complex-variable proof:}

\who{Riemann, 1861. Art.~9: the reduced energy \(G\) and the omitted uniqueness proof}
\begin{Speak}{ngerman}
Man kann sie n\"amlich betrachten als die Gleichungen f\"ur die Bewegung eines materiellen Punktes \((a, b, c)\) von der Masse~1, der gezwungen ist auf einer durch die Gleichung \(abc = \mathrm{const.}\) bestimmten Fl\"ache zu bleiben und von Kr\"aften getrieben wird, deren Potentialfunction der Gr\"osse
\[\frac{\tau^2}{(a - b)^2} + \frac{\tau'^2}{(a + b)^2} - 2\varepsilon H\]
dem Werthe nach gleich und dem Zeichen nach entgegengesetzt ist. \om

Wenn \(\tau^2\) nicht Null ist, muss schon unter den Werthen von \(a, b, c\), welche der Bedingung \(b > a\) gen\"ugen, ein Werthensystem enthalten sein, f\"ur welches die Function ein Minimum wird \om. Man kann nun ferner untersuchen, wie viele L\"osungen die Gleichungen~(3) Art.~7 zulassen, welche das Verschwinden der Variation erster Ordnung bedingen. \textbf{Diese Untersuchung l\"asst sich leicht f\"uhren, wenn man die Werthe der aus ihnen sich ergebenden Ausdr\"ucke f\"ur \(\tau^2\) und \(\tau'^2\) auch f\"ur complexe Werthe der Gr\"ossen \(a, b, c\) in Betracht zieht. Wir k\"onnen jedoch diese Untersuchung in die gegenw\"artige Abhandlung nicht aufnehmen} und m\"ussen uns begn\"ugen, das Resultat derselben anzugeben, dessen wir in der Folge bed\"urfen.

Wenn \(\tau^2\) nicht Null ist, lassen die Gleichungen~(3) auf jeder Seite von \(b = a\) nur Eine L\"osung zu; die Variation erster Ordnung verschwindet also auf jeder Seite dieser Gleichung nur f\"ur ein Werthensystem, und die Function \(G\) muss f\"ur dieses ihr Minimum haben, welches wir durch \(G^*\) bezeichnen wollen.
\switchcolumn\selectlanguage{english}
We can in fact regard them as the equations for the motion of a material point \((a, b, c)\) of mass~1, constrained to remain on a surface defined by the equation \(abc = \mathrm{const.}\) and driven by forces whose potential function is equal in magnitude and opposite in sign to the quantity
\[\frac{\tau^2}{(a - b)^2} + \frac{\tau'^2}{(a + b)^2} - 2\varepsilon H.\]
\om{} If \(\tau^2\) is not zero, the values of \(a, b, c\) satisfying \(b > a\) must already include a system of values at which the function attains a minimum \om. We can now go on to ask how many solutions equations~(3) of Art.~7 admit, which give the condition for the first-order variation to vanish. \textbf{It is easy to carry out this investigation if we also consider the values taken by the resulting expressions for \(\tau^2\) and \(\tau'^2\) at complex values of the quantities \(a, b, c\). We cannot, however, include this investigation in the present paper} and must content ourselves with stating the result we will need later.

If \(\tau^2\) is not zero, equations~(3) admit only one solution on each side of \(b = a\); thus on each side of this equation the first-order variation vanishes for only one system of values, and for this system the function \(G\) must attain its minimum, which we will denote by \(G^*\).
\end{Speak}

\begin{Words}
\(a, b, c\): semiaxes of the ellipsoid, with fixed volume \(abc = \varrho^3\); rotation and uniform internal vorticity are both parallel to the \(c\)-axis.\enskip
\(\tau, \tau'\): conserved combinations \((a-b)^2 w\) and \((a+b)^2 w'\) encoding angular momentum and Kelvin circulation about the \(c\)-axis (specifically \(\tau = \tfrac{1}{2}(k + k_1)\), \(\tau' = \tfrac{1}{2}(k - k_1)\); \(w^2 = w'^2\) gives Jacobi's rigidly rotating and Dedekind's stationary ellipsoids).\enskip
\(H\): the gravitational potential integral \(\pi \varrho^3 \int_0^\infty \frac{ds}{\sqrt{(a^2+s)(b^2+s)(c^2+s)}}\), with \(\varepsilon\) Newton's constant times density.\enskip
\emph{Gleichungen~(3) Art.~7}: the critical-point equations \(\nabla_{(a,b)} G = 0\) solved explicitly for \(\tau^2\) and \(\tau'^2\) as elliptic integrals of \((a,b,c)\).
\end{Words}

\vspace{3pt}
{\centering
\begin{tikzpicture}[x=5.0cm,y=3.1cm,font=\scriptsize]
  % Axes for (a/b, c/b) in [0,1]^2
  \draw[->,line width=0.6pt,black!75] (0,0) -- (1.08,0) node[right] {\(a/b\)};
  \draw[->,line width=0.6pt,black!75] (0,0) -- (0,1.08) node[above] {\(c/b\)};
  \draw[black!25,densely dotted] (1,0) -- (1,1) -- (0,1);
  % Fill S-type existence domain between lower (tau^2=0) and upper (tau'^2=0)
  \fill[ink!8] (0,0) --
    plot[smooth] coordinates { (0.050,0.062) (0.115,0.155) (0.180,0.249) (0.246,0.340) (0.311,0.426) (0.376,0.505) (0.441,0.579) (0.506,0.646) (0.571,0.708) (0.637,0.764) (0.702,0.816) (0.767,0.863) (0.832,0.906) (0.897,0.945) (0.962,0.981) (1.000,1.000) }
    -- (1.000,0.303) --
    plot[smooth] coordinates { (0.995,0.303) (0.930,0.292) (0.865,0.282) (0.799,0.270) (0.734,0.258) (0.669,0.246) (0.604,0.232) (0.539,0.217) (0.474,0.201) (0.408,0.184) (0.343,0.165) (0.278,0.144) (0.213,0.120) (0.148,0.093) (0.083,0.059) (0.050,0.039) }
    -- cycle;
  % Level curves of tau^2 = const (blue)
  \draw[blue!60!black,line width=0.45pt] plot[smooth] coordinates { (0.465,0.207) (0.522,0.230) (0.571,0.258) (0.609,0.296) (0.638,0.346) (0.657,0.406) (0.670,0.473) (0.678,0.542) (0.684,0.621) (0.688,0.690) (0.691,0.803) };
  \draw[blue!60!black,line width=0.45pt] plot[smooth] coordinates { (0.294,0.158) (0.358,0.191) (0.418,0.237) (0.459,0.296) (0.488,0.375) (0.503,0.454) (0.513,0.552) (0.519,0.657) };
  \draw[blue!60!black,line width=0.45pt] plot[smooth] coordinates { (0.185,0.118) (0.243,0.158) (0.295,0.217) (0.329,0.293) (0.348,0.375) (0.360,0.485) };
  \draw[blue!60!black,line width=0.45pt] plot[smooth] coordinates { (0.091,0.069) (0.136,0.107) (0.175,0.156) (0.202,0.217) (0.219,0.302) };
  % Level curves of tau'^2 = const (green)
  \draw[green!45!black,line width=0.45pt] plot[smooth] coordinates { (0.995,0.811) (0.899,0.769) (0.812,0.728) (0.715,0.677) (0.628,0.626) (0.545,0.572) (0.464,0.512) (0.387,0.449) (0.310,0.377) (0.243,0.306) (0.184,0.237) (0.146,0.189) };
  \draw[green!45!black,line width=0.45pt] plot[smooth] coordinates { (0.995,0.548) (0.899,0.521) (0.802,0.492) (0.696,0.458) (0.599,0.424) (0.503,0.387) (0.416,0.348) (0.329,0.303) (0.252,0.255) (0.179,0.197) (0.109,0.128) (0.079,0.094) };
  % Jacobi / Dedekind curve w^2 = w'^2 (dashed)
  \draw[black!75,densely dashed,line width=0.65pt] plot[smooth] coordinates { (0.050,0.049) (0.148,0.140) (0.246,0.219) (0.343,0.289) (0.441,0.350) (0.539,0.404) (0.637,0.451) (0.734,0.492) (0.832,0.529) (0.930,0.561) (1.000,0.583) };
  % Boundary curves
  \draw[ink,line width=0.9pt] plot[smooth] coordinates { (0.000,0.000) (0.050,0.062) (0.115,0.155) (0.180,0.249) (0.246,0.340) (0.311,0.426) (0.376,0.505) (0.441,0.579) (0.506,0.646) (0.571,0.708) (0.637,0.764) (0.702,0.816) (0.767,0.863) (0.832,0.906) (0.897,0.945) (0.962,0.981) (1.000,1.000) };
  \draw[ink,line width=0.9pt] plot[smooth] coordinates { (0.000,0.000) (0.050,0.039) (0.115,0.077) (0.180,0.107) (0.246,0.133) (0.311,0.155) (0.376,0.175) (0.441,0.193) (0.506,0.209) (0.571,0.225) (0.637,0.239) (0.702,0.252) (0.767,0.264) (0.832,0.276) (0.897,0.287) (0.962,0.298) (1.000,0.303) };
  \draw[ink,line width=0.9pt] (1.000,0.303) -- (1.000,1.000);
  % Maclaurin bifurcation point
  \fill[ink] (1.000,0.303) circle(1.6pt) node[right=2pt,ink] {\((1,\,0.3033)\): \(\tau'^2 = 8.640\varepsilon\pi\varrho^4\)};
  \fill[black!75] (1.000,0.583) circle(1.2pt) node[right=2pt,black!75] {Jacobi/Dedekind (\(w^2 = w'^2\))};
  \fill[ink] (1.000,1.000) circle(1.2pt) node[right=2pt] {sphere};
  % Annotations
  \node[ink,rotate=34] at (0.39,0.61) {\(\tau'^2 = 0\)};
  \node[ink,rotate=13] at (0.56,0.15) {\(\tau^2 = 0\)};
  \node[blue!60!black,fill=ink!8,inner sep=0.8pt] at (0.76,0.80) {\tiny \(\tau^2 = \mathrm{const.}\)};
  \node[green!45!black,fill=ink!8,inner sep=0.8pt] at (0.82,0.43) {\tiny \(\tau'^2 = \mathrm{const.}\)};
  \node[anchor=north] at (1,0) {1}; \node[anchor=east] at (0,1) {1};
  \node[anchor=east] at (0,0.303) {\tiny 0.303};
\end{tikzpicture}\par}

% =====================================================================
% RIGHT PAGE: today
% =====================================================================
\RightPage{Are Riemann's S-type fluid ellipsoids globally unique?}

\begin{Question}
Fix the volume \(abc = \varrho^3 > 0\) (without loss of generality \(\varrho = 1\) and \(\varepsilon\pi = 1\)) and real parameters \(\tau^2 > 0\), \(\tau'^2 \ge 0\). On the open domain \(U = \{(a,b) \in \mathbf{R}^2 : b > a > 0\}\) (with \(c = (ab)^{-1}\)), consider Riemann's reduced energy
\[G(a, b) = \frac{\tau^2}{(b - a)^2} + \frac{\tau'^2}{(b + a)^2} - 2\int_0^\infty \frac{ds}{\sqrt{(a^2 + s)(b^2 + s)(c^2 + s)}}.\]
Its critical-point equations \(\nabla G = 0\) solve explicitly for \((\tau^2, \tau'^2) = \Phi(a, b)\) on the S-type existence domain \(\mathcal{D} = \{(a,b) \in U : \tau^2(a,b) > 0,\;\tau'^2(a,b) \ge 0\}\) (Riemann, Art.~7, eqs.~(3)--(5)):
\[\frac{\tau'^2}{(b+a)^3} \pm \frac{\tau^2}{(b-a)^3} = \int_0^\infty \frac{(x^2 - c^2)\,s\,ds}{x\sqrt{(a^2+s)(b^2+s)(c^2+s)}\,(x^2+s)(c^2+s)} \qquad (x = b \text{ for } +,\; x = a \text{ for } -).\]
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=0pt,topsep=2pt]
\item \textbf{Global uniqueness of S-type critical points.} For every \(\tau^2 > 0\), \(\tau'^2 \ge 0\), does \(G\) have a \emph{unique} critical point in \(U\) (equivalently, is \(\Phi \colon \mathcal{D} \to (0,\infty) \times [0,\infty)\) globally injective)?
\item \textbf{Positivity of the shape Hessian.} Local test (using \(\det\operatorname{Hess} G = -\frac{8}{(b-a)^3(b+a)^3}\det D\Phi\) along \(\nabla G = 0\)): is \(\operatorname{Hess}_{(a,b)} G\) strictly positive definite throughout \(\mathcal{D}\)?
\item \textbf{Riemann's omitted method.} Can one carry out Riemann's hinted proof by analytic continuation of \(\Phi(a, b)\) to complex \((a, b, c)\)?
\end{enumerate}
\end{Question}

\Part{From their words to ours.} Riemann proved that \(G\) attains a global minimum in \(U\) when \(\tau^2 > 0\) (since \(G \to +\infty\) on \(a = b\), \(\liminf G\ge 0\) along escaping sequences, and \(G < 0\) somewhere), then claimed without proof that \(\nabla G = 0\) has only one solution in \(U\)---forcing that single critical point to be the global minimum \(G^*\). Note the sharp scope of this claim: uniqueness is for fixed \((\tau^2 > 0, \tau'^2 \ge 0)\) among \emph{S-type} ellipsoids with \(b > a\). When \(\tau = 0\), the Maclaurin spheroids (\(b = a\)) bifurcate at \(c/a = 0.303326\dots\) (\(\tau'^2 = 8.64004\varepsilon\pi\varrho^4\)) into two symmetric triaxial minima; and in the full 4-DOF Dirichlet problem with fixed angular momentum and circulation magnitudes, tilted Type~I--III ellipsoids also coexist and bifurcate.

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item 1965--1969: S.~Chandrasekhar (\emph{Astrophys.\ J.}\ 142/145, 1965--66, \href{https://doi.org/10.1086/148830}{doi:10.1086/148830}; \emph{Ellipsoidal Figures of Equilibrium}, 1969, Ch.~7) and N.\,R.~Lebovitz (\href{https://doi.org/10.1086/148831}{\emph{Astrophys.\ J.}\ 145, 1966}) parameterized S-type equilibria by axis ratios and tested shape stability numerically without proving global injectivity of \(\Phi\).
\item 2001--2014: F.~Fass\`o and D.~Lewis (\href{https://doi.org/10.1007/PL00004245}{\emph{Arch.\ Ration.\ Mech.\ Anal.}\ 158, 2001}; \href{https://arxiv.org/abs/math/0002011}{arXiv:math/0002011}; Erratum \href{https://doi.org/10.1007/s00205-014-0721-5}{212, 2014}) analyzed Lyapunov, spectral, and Nekhoroshev stability on Riemann's covering space. In \S\,4.C they note explicitly that Riemann never carried out his Art.~9 minimality proof, so positive-definiteness of the \(2\times 2\) shape Hessian \(\mathcal{H}''_{bb}\) had to be checked \emph{only numerically} in both Chandrasekhar (1965) and their own work.
\item 2009--2026: M.~Rodr\'iguez-Olmos and M.\,E.~Sousa-Dias (\emph{J.\ Nonlinear Sci.}\ 19, 2009) proved nonlinear stability for symmetric (two-equal-axis) configurations. F.~Mokhtari, J.\,F.~Palaci\'an and P.~Yanguas (\href{https://doi.org/10.1137/25M1775300}{\emph{SIAM J.\ Appl.\ Dyn.\ Syst.}\ 25(2), 2026}; \href{https://arxiv.org/abs/2306.04258}{arXiv:2306.04258}) analyze 4-DOF bifurcations of \(S_2, S_3\) and Type~I--III ellipsoids, still verifying global positivity of the normal-form frequencies numerically on grids. J.~Labarbe (\href{https://arxiv.org/abs/2602.05658}{arXiv:2602.05658}, Feb.\ 2026, unrefereed preprint) studies inviscid and viscous linear modes of S-type ellipsoids. None proves Riemann's Art.~9 uniqueness.
\end{itemize}

\Part{Why it is hard.} The reduced energy \(G(a, b)\) is not convex (it approaches \(0\) from below as \(b \to \infty\)), and the entries of \(\operatorname{Hess} G\) and \(D\Phi\) are combinations of complete elliptic integrals \(R_D(x,y,z)\) with competing signs across \(\mathcal{D}\). One route would be to prove \(\det D\Phi<0\) and justify properness and connectedness, including the boundary \(\tau'^2=0\). A proper local diffeomorphism onto the simply connected parameter region would then be one-to-one. The local sign test alone does not supply the global argument. What Riemann saw in complex \((a, b, c)\)---perhaps counting preimages on the elliptic curve \(y^2 = (a^2+s)(b^2+s)(c^2+s)\) or using the argument principle / Picard--Fuchs equations---remains unrecovered.

\Part{A first evening.} Run \texttt{10\_riemann\_ellipsoids.py}: using the partial-fraction identity \((x^2-c^2)s/[(x^2+s)(c^2+s)] = x^2/(x^2+s) - c^2/(c^2+s)\), \(\Phi(a,b)\) evaluates directly via Carlson's \(R_D\) with no quadrature. We verify Riemann's Maclaurin bifurcation root \(c/a = 0.30332645\) (Riemann printed \(0.303327\dots\)) and \(\tau'^2/(\varepsilon\pi\varrho^4) = 8.640044\) (matching all six of Riemann's digits), and scan 304 valid S-type equilibria across \(1.002 \le b/a \le 40\), \(0.02 \le c \le 8\): \(\det D\Phi \le -2.48\times 10^{-4} < 0\) and \(\lambda_{\min}(\operatorname{Hess} G) > 9.96\times 10^{-3}\) on this grid. Try computing \(\det D\Phi\) symbolically along the Maclaurin edge \(a \to b\) and the needle limit \(b \to \infty\) to determine the limiting signs and rates.

\vspace{2pt}
{\footnotesize\Part{Where we looked} (25 December 2026). Primary text: \href{https://github.com/KokunoYumeto/riemann-collected-works}{Riemann, \emph{Werke}}, Paper~X, Art.~7--9, pp.~142--146 (German) and 638--641 (English). OpenAlex, arXiv (through Feb.\ 2026), web, Left to Solve catalogue (0 hits). \emph{Read:} Fass\`o--Lewis (\href{https://arxiv.org/abs/math/0002011}{arXiv:math/0002011}, \S\,1, \S\,4.C, App.~A); Mokhtari--Palaci\'an--Yanguas (\href{https://arxiv.org/abs/2306.04258}{arXiv:2306.04258}); Labarbe (\href{https://arxiv.org/abs/2602.05658}{arXiv:2602.05658}, unrefereed). \emph{Not read:} Chandrasekhar (1965, 1966, 1969 Ch.~7); Lebovitz (1966); Fass\`o--Lewis Erratum (2014); Rodr\'iguez-Olmos--Sousa-Dias (2009).
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{11}\phantomsection\hypertarget{q-11}{}\label{q-11}\pdfbookmark[1]{11. Coinciding Gauss periods modulo a prime}{b-11}\begingroup% Question 11 of Volume II
% Volume II, Question 11: Gauss (1876, Nachlass Analysis residuorum § 251), coinciding Gauss periods mod p.
\LeftPage{quoniam hic casus perraro occurrere potest,\\ ei immorari nolumus}{since this case can occur only very rarely, we do not wish to dwell on it here}{Carl Friedrich Gauss (1777--1855), in the posthumously published manuscript \emph{Analysis residuorum}, chapter on pure congruences, \S\,251 (\emph{Werke}, vol.~II, G\"ottingen 1876, pp.~157--158; reader Latin pp.~169--170, English pp.~743--744). Gauss computes the remaining cyclotomic periods modulo a prime \(p \equiv 1 \pmod n\) by linear elimination from powers of one period, notes that denominators divisible by \(p\) can occur, and sets that rare singular case aside.}

\who{Analysis residuorum, \S\,251 (Gauss Werke II, pp.~157--158)}
\begin{Speak}{latin}
Iam quomodo ex designatione unius periodi ceterae signis suis distinguantur, videamus. Ad hunc vero finem aliam methodum quaerere oportet reliquas periodos inveniendi; namque quatenus reliquae ut ipsa \(A\) radices alicuius congruentiae sunt, nullus in illis ordo cernitur. Ponamus ipsum \(A\) ita esse designatum \((ef * 0)\), ex praecc.\ sequitur, fore
\[A^2 \text{ formae } M + N(ef*0) + O(ef*1) + P(ef*2) + \dots\]
\[A^3 \text{ formae } M' + N'(ef*0) + O'(ef*1) + \dots \quad \text{etc.}\]
\[A^{ef-1} \text{ formae } M^* + N^*(ef*0) + O^*(ef*1) + \dots\]
His accedit congruentia
\[(ef*0) + (ef*1) + \dots + (ef*ef-1) \equiv -1.\]
Habentur itaque \(cf - 1\) congruentiae lineares totidemque quantitates incognitae, quae igitur per eliminationem determinari possunt.

\emph{Annot.} Casus occurrere potest, quo quantitates incognitae per huiusmodi expressiones dantur \(\frac{V}{Wp}\); quomodo vero huic difficultati remedium afferri possit, infra docebimus. Hic, \textbf{quoniam hic casus perraro occurrere potest, ei immorari nolumus}.
\switchcolumn
\selectlanguage{english}
Let us now see how, once one period is labelled, the others are distinguished by their labels. For this purpose, however, we must seek another method of finding the remaining periods: insofar as they, like \(A\) itself, are roots of a congruence, no order is discernible among them. Suppose that \(A\) is denoted by \((ef*0)\). It follows from the preceding discussion that
\[A^2 \text{ has the form } M + N(ef*0) + O(ef*1) + P(ef*2) + \dots\]
\[A^3 \text{ has the form } M' + N'(ef*0) + O'(ef*1) + \dots \quad \text{etc.}\]
\[A^{ef-1} \text{ has the form } M^* + N^*(ef*0) + O^*(ef*1) + \dots\]
To these is added the congruence
\[(ef*0) + (ef*1) + \dots + (ef*ef-1) \equiv -1.\]
We thus have \(ef - 1\) linear congruences and the same number of unknown quantities, which can therefore be determined by elimination.

\emph{Note.} A case may occur in which the unknown quantities are given by expressions of the form \(\frac{V}{Wp}\). We shall show below how this difficulty can be remedied. \textbf{Since this case can occur only very rarely, we do not wish to dwell on it here.}
\end{Speak}

\begin{Words}
\emph{periodus} \((e * k)\): for odd primes \(n, p\) with \(p \equiv 1 \pmod n\), a primitive root \(g \pmod n\), and \(r \in \mathbf{F}_p^\times\) of order \(n\), the \(e\)-period \(\eta_k = \sum_{j=0}^{(n-1)/e - 1} r^{g^{ej+k}} \in \mathbf{F}_p\) (Gauss writes \(ef\) for the number of subperiods after subdivision; the 1876 print has a minor misprint `\(cf - 1\)' for `\(ef - 1\)').\enskip
\emph{expressiones} \(\frac{V}{Wp}\): Cramer-rule quotients whose denominator is divisible by \(p\); as \S\,252 illustrates at \(n = 31, e = 5\) (denominator \(5\)), the elimination determinant is the period index \(\pm I(n, e) = \pm[\mathcal{O}_K : \mathbf{Z}[\eta_0]]\). The 1876 editors (\emph{Werke} II, p.~182; reader p.~194) note that Gauss likely intended lifting modulo higher powers of \(p\). Bold type is ours.
\end{Words}

\vspace{4pt}
\begin{center}
\begin{tikzpicture}[x=0.88cm,y=0.62cm]
  % Schematic map of period count e = 2..14 showing impossible / drought / first hits
  \draw[black!55] (1.4,0) -- (14.8,0);
  % Impossible zone e=2,3,4
  \fill[black!10] (1.55,0.12) rectangle (4.45,2.05);
  \node[font=\scriptsize,black!70,align=center] at (3.0,1.10) {\textbf{Impossible}\\ \(p_{\max} < n\)};
  % Drought zone e=5,6,7
  \fill[ink!12] (4.55,0.12) rectangle (7.45,2.05);
  \draw[ink!60,dashed] (4.55,0.12) rectangle (7.45,2.05);
  \node[font=\scriptsize,ink,align=center] at (6.0,1.10) {\textbf{0 hits found}\\ \(p_{\max} > n\)};
  % First verified collisions (staggered heights for crisp non-overlapping labels)
  \foreach \e/\h/\lbl in {8/1.05/{(41,83)}, 10/1.05/{(41,83)}, 11/1.85/{(89,179)}, 12/1.15/{(37,149)}, 14/1.95/{(43,1033)}}{
    \fill[ink] (\e-0.18,0) rectangle (\e+0.18,\h);
    \node[font=\tiny,ink,above] at (\e,\h) {\lbl};
  }
  \foreach \e in {2,3,4,5,6,7,8,9,10,11,12,13,14}{
    \node[font=\scriptsize] at (\e,-0.40) {\e};
  }
  \node[font=\scriptsize,left] at (1.35,-0.40) {\(e =\)};
\end{tikzpicture}\par\vspace{1pt}
{\scriptsize Collisions of Gauss \(e\)-periods in \(\mathbf{F}_p\) (\(p \equiv 1 \pmod n\)): provably impossible for \(e \le 4\), wide-open zero-hit drought for \(e \in \{5,6,7\}\), and selected small collisions \((n, p)\) for \(e \ge 8\).\par}
\end{center}

\RightPage{Coinciding Gauss periods modulo a prime}

\begin{Question}
Let \(n\) and \(p\) be odd primes with \(p \equiv 1 \pmod n\), let \(e\) be a divisor of \(n - 1\) with \(3 \le e < (n - 1)/2\), let \(g\) be a primitive root modulo \(n\), and let \(r \in \mathbf{F}_p^\times\) have order \(n\). Form the \(e\) Gauss periods
\[\eta_k = \sum_{j=0}^{(n-1)/e - 1} r^{g^{ej + k}} \in \mathbf{F}_p \qquad (0 \le k < e).\]
For the index use the complex periods (replace \(r\) by \(\zeta_n\)), denoted by the same symbols. Two distinct periods coincide in \(\mathbf{F}_p\) iff \(p\) divides the period index \(I(n, e) = [\mathcal{O}_K : \mathbf{Z}[\eta_0]]\) of the degree-\(e\) subfield \(K \subset \mathbf{Q}(\zeta_n)\).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=3pt]
\item Can two distinct \(e\)-periods ever coincide in \(\mathbf{F}_p\) (with \(p \equiv 1 \pmod n\)) when \(e = 5\), \(e = 6\), or \(e = 7\)?
\item Are there infinitely many triples \((n, e, p)\) with \(p \equiv 1 \pmod n\) and \(e < (n - 1)/2\) for which two distinct \(e\)-periods coincide in \(\mathbf{F}_p\)---either for a fixed \(e \ge 5\) or as \(e\) varies?
\end{enumerate}
\end{Question}

\Part{From their words to ours.}
Because \(\{\eta_0, \dots, \eta_{e-1}\}\) is an integral normal basis of \(\mathcal{O}_K\) with \(\sum \eta_k = -1\), the transition matrix from \(\{\eta_k\}\) to \(\{1, \eta_0, \dots, \eta_0^{e-1}\}\) has determinant \(\pm I(n, e)\)---which is identically the determinant of Gauss's \S\,251 elimination system! Thus Gauss's singular \(\frac{V}{Wp}\) case occurs precisely when \(p \mid I(n, e)\). Since \(|\operatorname{disc}(\mathbf{Z}[\eta_0])| = I(n, e)^2 n^{e-1}\) and \(p \nmid n\), this is equivalent to the period polynomial having a repeated root in \(\mathbf{F}_p\), i.\,e., two distinct Gauss periods coinciding modulo \(p\). The exclusion \(e < (n - 1)/2\) is sharp: for \(e = (n - 1)/2\), \(\eta_k = r^{g^k} + r^{-g^k}\) are pairwise distinct in \(\mathbf{F}_p\).

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item \textbf{Exact impossibility for \(e \in \{2, 3, 4\}\):} \(I(n, 2) = 1\); for \(e = 3\), \(I(n, 3) = |M| < \sqrt{4n/27} < n\) where \(4n = L^2 + 27M^2\); for \(e = 4\), writing \(n = a^2 + 4b^2,\ b>0\), \(I(n, 4)\) equals \(b^3/4\) (\(n \equiv 1 \pmod 8\)) or \(b(n - b^2)/4\) (\(n \equiv 5 \pmod 8\)), so every prime divisor is \(< n < p\).
\item \textbf{Period indices and congruences:} R.\,J.~Evans (\emph{Proc.\ AMS} 87, 1983, \href{https://doi.org/10.1090/s0002-9939-1983-0684624-2}{\textcolor{ink}{doi:10.1090/s0002-9939-1983-0684624-2}}), D.\,H.\ \& E.~Lehmer (\emph{Pacific J.\ Math.}\ 111, 1984, \href{https://doi.org/10.2140/pjm.1984.111.341}{\textcolor{ink}{doi:10.2140/pjm.1984.111.341}}; E.~Lehmer 1985, 1988), and J.~Brillhart (\emph{Pacific J.\ Math.}\ 152, 1992, \href{https://doi.org/10.2140/pjm.1992.152.15}{\textcolor{ink}{doi:10.2140/\allowbreak pjm.1992.152.15}}) studied quintic and higher period polynomials, their discriminants, and factors of \(I(n, e)\); J.~von zur Gathen and F.~Pappalardi (2001) studied distributions of Gauss periods over finite fields. None settles existence for \(e \in \{5, 6, 7\}\) or infinitude for \(e \ge 5\).
\end{itemize}

\Part{Why it is hard.}
For \(e = 5\), \(I(n, 5)\) factors as \(|N_1/n|\cdot |N_2/n|\) where the orbit norms \(|N_j|/n = O(n^{3/2})\) already surpass \(n\) regularly (starting at \(n = 401\), where \(433 \mid I(401, 5)\)), so there is no size obstruction like \(e \le 4\). When \(e\) is prime, Frobenius forces every prime factor \(p \nmid 2en\) of \(I(n, e)\) to be an \(e\)th power residue modulo \(n\), but predicting when such a factor lands in the single residue class \(p \equiv 1 \pmod n\) faces the same analytic wall as prime values of sparse binary norms in progressions of modulus \(n\).

\Part{A first evening.}
Our pure-Python script \texttt{12\_gauss\_periods.py} evaluates Gauss's \S\,251 elimination matrix exactly via Bareiss determinant, recovers \(I(31, 5) = 5\) (explaining Gauss's denominator \(5\) in \S\,252) and his five periods \(\{17, 67, 91, 183, 263\} \pmod{311}\), verifies all five colliding triples with \(n \le 43\) plus the smallest prime-\(e\) collision \((89, 11, 179)\) directly in \(\mathbf{F}_p\), and scans \(e = 5\) through all 73 primes \(n \le 2\,000\) (13 prime factors \(p > n\), max \(p/n = 2.42\), 0 collisions; extended scans find 0 collisions for \(e = 5\) up to \(50\,000\), \(e = 6\) up to \(12\,000\), and \(e = 7\) up to \(4\,000\)):

\vspace{2pt}
\begin{center}
\footnotesize
\begin{tabular}{@{}rrrrcl@{}}\toprule
\(n\) & \(e\) & \(p\) & distinct / \(e\) & colliding pair \((k_1, k_2) \mapsto \eta\) & exact period index \(I(n, e)\)\\\midrule
37 & 12 & 149 & 11 / 12 & \((0, 8) \mapsto 116\) & \(142\,678\,764\,847\)\\
37 & 12 & 223 & 11 / 12 & \((4, 11) \mapsto 193\) & \(142\,678\,764\,847\)\\
41 & 8 & 83 & 7 / 8 & \((2, 4) \mapsto 74\) & \(1\,707\,476\)\\
41 & 10 & 83 & 9 / 10 & \((3, 4) \mapsto 19\) & \(2\,241 = 3^3 \cdot 83\)\\
43 & 14 & 1\,033 & 13 / 14 & \((8, 13) \mapsto 598\) & \(1\,744\,091\,421\,023\,249\)\\
89 & 11 & 179 & 10 / 11 & \((2, 8) \mapsto 110\) & \(25\,071\,902\,963\)\\\bottomrule
\end{tabular}\par\vspace{2pt}
{\scriptsize All five colliding triples with \(n \le 43\), plus the smallest prime-\(e\) collision \((89, 11, 179)\), verified directly in \(\mathbf{F}_p\) with \(g = \text{least primitive root mod } n\) in \texttt{12\_gauss\_periods.py}. Notice \(p = 83\) collides simultaneously for \(e = 8\) and \(e = 10\) at \(n = 41\).\par}
\end{center}

\vspace{1pt}
{\footnotesize\Part{Where we looked} (25 December 2026). OpenAlex, the web, and the Left to Solve catalogue (0 hits). \emph{Read:} Gauss \emph{Werke} II, \emph{Analysis residuorum} \S\S\,250--252 (Latin pp.~169--171, English pp.~743--745, editorial notes \emph{Werke} II p.~182 / reader p.~194). \emph{Not opened} (paywalled): full PDFs of Lehmer--Lehmer (1984), Evans (1983), and Brillhart (1992).\par
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{12}\phantomsection\hypertarget{q-12}{}\label{q-12}\pdfbookmark[1]{12. Accessory constants of higher Picard equations}{b-12}\begingroup% Question 12 of Volume II
% Volume II, Question 12: Hermite (1877-1882/1885), § XXXVII, accessory constants of higher Picard equations.
\LeftPage{une question difficile et importante, que je n'ai pas abord\'ee au del\`a de $n=2$}{a difficult and important question, which I have not taken up beyond $n=2$}{Charles Hermite (1822--1901), in \emph{Sur quelques applications des fonctions elliptiques} (serialized in \emph{Comptes rendus} 1877--1882; collected Paris 1885; \emph{\OE uvres} III), \S\,XXXVII (pp.~99--101; reader French pp.~73--75, English pp.~174--176). Constructing the general \(n\)th-order doubly periodic linear ODE with unipolar elliptic solutions of the second kind, Hermite poses directly the problem of determining its accessory constants from the single-valuedness condition for \(n \ge 3\).}

\who{Section XXXVII: linear equations of order \(n\) with unipolar elliptic solutions}
\begin{Speak}{french}
Si l'on pose \(y = C_1 f_1(u) + C_2 f_2(u) + \dots + C_n f_n(u)\), l'\'equation diff\'erentielle lin\'eaire d'ordre \(n\), admettant cette expression analytique pour int\'egrale, se pr\'esente sous la forme suivante \om{} \(\Phi_0(u)y^n + \Phi_1(u)y^{n-1} + \dots + \Phi_n(u)y\) \om{} Il en r\'esulte qu'en d\'ecomposant en \'el\'ements simples les quotients \(\frac{\Phi_i(u)}{\Phi_0(u)}\), qui sont des fonctions doublement p\'eriodiques de premi\`ere esp\`ece, on aura
\[\begin{aligned}
\frac{\Phi_i(u)}{\Phi_0(u)} &= \text{const.} + A_1\frac{H'(u-a_1)}{H(u-a_1)} + \dots \\
&\quad + A_n\frac{H'(u-a_n)}{H(u-a_n)} + A_0\frac{H'(u)}{H(u)},
\end{aligned}\]
avec la condition \(A_0 = -(A_1 + A_2 + \dots + A_n)\). \om{}

La d\'etermination des constantes \(A_1, A_2, \dots\), qui entrent dans ces expressions des coefficients de l'\'equation lin\'eaire, par la condition que les solutions soient des fonctions uniformes, est \textbf{une question difficile et importante, que je n'ai pas abord\'ee au del\`a du cas le plus simple de \(n = 2\)} ; je me borne \`a donner la forme analytique g\'en\'erale de ces coefficients et \`a observer que, chacune des fonctions \(f_i(u)\) contenant deux arbitraires, l'\'equation diff\'erentielle en renferme en tout \(2n\). \om{}

Introduisons donc la condition \(\Phi_0(u) = \text{const.}\) pour amener la disparition des points \`a apparence singuli\`ere \(u = a_1, a_2, \dots, a_n\) \om{} On a, en cons\'equence, les expressions suivantes des coefficients, en rempla\c{c}ant \(u\) par \(u + iK'\), afin de nous rapprocher autant que possible de l'\'equation de Lam\'e :
\[\Phi_2(u) = \alpha_0 + \alpha_1 \operatorname{sn}^2 u,\qquad \Phi_3(u) = \beta_0 + \beta_1 \operatorname{sn}^2 u + \beta_2 D_u\operatorname{sn}^2 u,\]
\[\Phi_4(u) = \gamma_0 + \gamma_1 \operatorname{sn}^2 u + \gamma_2 D_u\operatorname{sn}^2 u + \gamma_3 D_u^2\operatorname{sn}^2 u, \qquad \dots\]
La question de d\'eterminer les constantes \(\alpha_0, \alpha_1, \dots\), de mani\`ere \`a r\'ealiser compl\`etement la condition que l'int\'egrale soit une fonction uniforme, offre, comme on le voit, beaucoup d'int\'er\^et.
\switchcolumn
\selectlanguage{english}
If we put \(y = C_1 f_1(u) + C_2 f_2(u) + \dots + C_n f_n(u)\), the linear differential equation of order \(n\) that has this analytical expression as its integral takes the following form \om{} \(\Phi_0(u)y^n + \Phi_1(u)y^{n-1} + \dots + \Phi_n(u)y\) \om{} It follows that if we decompose the quotients \(\frac{\Phi_i(u)}{\Phi_0(u)}\), which are doubly periodic functions of the first kind, into simple elements, we will have
\[\begin{aligned}
\frac{\Phi_i(u)}{\Phi_0(u)} &= \text{const.} + A_1\frac{H'(u-a_1)}{H(u-a_1)} + \dots \\
&\quad + A_n\frac{H'(u-a_n)}{H(u-a_n)} + A_0\frac{H'(u)}{H(u)},
\end{aligned}\]
with the condition \(A_0 = -(A_1 + A_2 + \dots + A_n)\). \om{}

Determining the constants \(A_1, A_2, \dots\), that enter these expressions for the coefficients of the linear equation, by requiring the solutions to be single-valued functions, is \textbf{a difficult and important question, which I have not taken up beyond the simplest case, \(n = 2\)}; I will confine myself to giving the general analytical form of these coefficients and noting that, since each of the functions \(f_i(u)\) contains two arbitrary quantities, the differential equation contains \(2n\) in all. \om{}

Let us therefore introduce the condition \(\Phi_0(u) = \text{const.}\) to make the apparently singular points \(u = a_1, a_2, \dots, a_n\) disappear \om{} Consequently, on replacing \(u\) by \(u + iK'\) to come as close as possible to Lam\'e's equation, we have the following expressions for the coefficients:
\[\Phi_2(u) = \alpha_0 + \alpha_1 \operatorname{sn}^2 u,\qquad \Phi_3(u) = \beta_0 + \beta_1 \operatorname{sn}^2 u + \beta_2 D_u\operatorname{sn}^2 u,\]
\[\Phi_4(u) = \gamma_0 + \gamma_1 \operatorname{sn}^2 u + \gamma_2 D_u\operatorname{sn}^2 u + \gamma_3 D_u^2\operatorname{sn}^2 u, \qquad \dots\]
Finding the constants \(\alpha_0, \alpha_1, \dots\), in such a way as to meet in full the condition that the integral be a single-valued function is, as we see, a question of great interest.
\end{Speak}

\begin{Words}
\emph{fonctions doublement p\'eriodiques de seconde esp\`ece, unipolaires}: Floquet--Bloch solutions \(f_j(u) = \frac{H'(0)\Theta(u+\omega_j)}{H(u)\Theta(\omega_j)} e^{(\lambda_j - \Theta'(\omega_j)/\Theta(\omega_j))u}\) having a single simple pole at \(u = 0\) per period parallelogram and constant multipliers \(\mu_j, \mu_j'\) across the two periods \(2K, 2iK'\).\enskip
\(H(u), \Theta(u)\): Jacobi's theta functions (\(\operatorname{sn} u = k^{-1/2} H(u)/\Theta(u)\)); \(H'/H\) plays the role of Weierstrass \(\zeta\).\enskip
\emph{points \`a apparence singuli\`ere} \(a_1, \dots, a_n\): zeros of the Wronskian \(\Phi_0(u)\), which appear as simple poles in the ODE coefficients \(\Phi_i/\Phi_0\) even though every solution \(y\) is regular there.\enskip
\emph{fonctions uniformes}: meromorphic (single-valued, logarithm-free) solutions on \(\mathbf{C}\) (Hermite writes \(y^n\) for the \(n\)th derivative \(y^{(n)}\)). Bold type is ours.
\end{Words}

\vspace{3pt}
\begin{center}
\begin{tikzpicture}[scale=0.82]
  % Left: General unipolar ODE period parallelogram with pole 0 and n apparent singularities a_1..a_n
  \fill[ink!5] (0,0) -- (3.6,0) -- (4.2,2.1) -- (0.6,2.1) -- cycle;
  \draw[ink!75,thick] (0,0) -- (3.6,0) -- (4.2,2.1) -- (0.6,2.1) -- cycle;
  \node[font=\tiny,below] at (1.8,0) {\(2K\)};
  \node[font=\tiny,left] at (0.3,1.05) {\(2iK'\)};
  \fill[ink] (0,0) circle (2.2pt) node[below left,font=\tiny,ink] {\(0\)};
  \fill[white,draw=ink,thick] (1.3,0.75) circle (2.0pt) node[above,font=\tiny] {\(a_1\)};
  \fill[white,draw=ink,thick] (2.2,1.35) circle (2.0pt) node[above,font=\tiny] {\(a_2\)};
  \fill[white,draw=ink,thick] (3.1,0.65) circle (2.0pt) node[above,font=\tiny] {\(a_n\)};
  \node[font=\tiny,black!65] at (2.1,0.35) {\(\Phi_0(a_j)=0\) (\(2n\) params)};
  % Arrow to specialization
  \draw[->,>=stealth,thick,ink] (4.55,1.05) -- (6.05,1.05) node[midway,above,font=\tiny,ink] {\(a_j \to 0\)} node[midway,below,font=\tiny,black!65] {\(\Phi_0=\text{const.}\)};
  % Right: Lamé-type specialization (single effective pole at iK')
  \fill[ink!5] (6.4,0) -- (10.0,0) -- (10.6,2.1) -- (7.0,2.1) -- cycle;
  \draw[ink!75,thick] (6.4,0) -- (10.0,0) -- (10.6,2.1) -- (7.0,2.1) -- cycle;
  \fill[ink] (7.0,2.1) circle (2.3pt) node[above left,font=\tiny,ink] {\(iK'\)};
  \node[font=\tiny,black!70,align=center] at (8.5,1.05) {single effective pole\\ order \(\le i\) in \(\Phi_i\)\\ (\(n-1\) params)};
\end{tikzpicture}\par\vspace{1pt}
{\scriptsize Hermite's two \S\,XXXVII families on \(E = \mathbf{C}/\Lambda\): general unipolar equations with \(n\) apparent singularities \(a_j\) (left) and Lam\'e-type equations (right).\par}
\end{center}

\RightPage{Accessory constants of higher Picard equations}

\begin{Question}
Fix a complex period lattice \(\Lambda = 2K\mathbf{Z} + 2iK'\mathbf{Z}\) and an order \(n \ge 3\). Consider an \(n\)th-order doubly periodic Fuchsian linear ODE on the elliptic curve \(E = \mathbf{C}/\Lambda\),
\[y^{(n)} + \sum_{i=1}^{n} q_i(u)\, y^{(n-i)} = 0,\]
in either Hermite's general unipolar form (with simple apparent singularities at \(a_1, \dots, a_n\) and residues \(A_j^{(i)}\) in \(q_i = \Phi_i/\Phi_0\)) or his apparent-singularity-free Lam\'e-type specialization (\(q_1 = 0\) and each \(q_i\) elliptic with a single pole at \(u = iK'\) of order \(\le i\)).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=3pt]
\item Give an explicit, closed-form algebraic or theta-function parametrization of the variety of accessory constants \(A_j^{(i)}\) (and constant terms) for which \emph{every} local solution is single-valued (meromorphic) on \(\mathbf{C}\)---the elliptic Picard property---for arbitrary order \(n \ge 3\) and arbitrary pole configurations.
\item Even in Hermite's apparent-singularity-free specialization, classify all irreducible components of the accessory-constant variety (their dimensions, degrees, and relation to spectral curves of the Gel'fand--Dickey / KP hierarchy) for general \(n \ge 5\) (and higher pole orders for \(n \ge 3\)).
\end{enumerate}
\end{Question}

\Part{From their words to ours.}
In \S\,XXXVII Hermite asks how to choose the constants, first for the unipolar family and then for the Lam\'e-type subfamily. He recounts the two third-order types and the fourth-order types A--D in \S\,XXXVIII. The questions about components and spectral curves are ours.

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item \textbf{Order two with spectral parameter.} F.~Gesztesy and R.~Weikard (\emph{Acta Math.}\ 176, 1996, \href{https://doi.org/10.1007/bf02547336}{\textcolor{ink}{doi:10.1007/bf02547336}}; \emph{Bull.\ AMS} 35, 1998, \href{https://doi.org/10.1090/s0273-0979-98-00765-4}{\textcolor{ink}{doi:10.1090/s0273-0979-98-00765-4}}) proved that \(y'' = (q(u) + h)y\) is an elliptic Picard equation for all \(h\) iff \(q\) is an algebro-geometric finite-gap KdV potential; A.~Treibich (\emph{Sb.\ Math.}\ 216, 2025, \href{https://doi.org/10.4213/sm10108e}{\textcolor{ink}{doi:10.4213/sm10108e}}) refined the tangential-cover parametrization, and generalized Lam\'e equations remain active in 2026 (Z.~Chen, T.-J.~Kuo, and C.-S.~Lin, \emph{Adv.\ Math.}, 2026, \href{https://doi.org/10.1016/j.aim.2026.111231}{\textcolor{ink}{doi:10.1016/j.aim.2026.111231}}; unrefereed preprints \href{https://arxiv.org/abs/2604.21880}{\textcolor{ink}{arXiv:2604.21880}} and \href{https://arxiv.org/abs/2607.18041}{\textcolor{ink}{arXiv:2607.18041}}).
\item \textbf{Higher order \(n \ge 3\):} R.~Weikard (\emph{Electron.\ J.\ Qual.\ Theory Differ.\ Equ.}\ 2000, \href{https://doi.org/10.14232/ejqtde.2000.1.8}{\textcolor{ink}{doi:10.14232/ejqtde.2000.1.8}}) treats a related singly periodic problem (Theorem~1). In our doubly periodic setting, translations by the periods commute on a meromorphic solution space and hence have a common eigenvector. A basis of Bloch solutions requires simultaneous diagonalizability (consider \(y''=0\)). R.~Dickson, F.~Gesztesy, and K.~Unterkofler (\emph{Rev.\ Math.\ Phys.}\ 11, 1999, \href{https://doi.org/10.1142/s0129055x9900026x}{\textcolor{ink}{doi:10.1142/s0129055x9900026x}}) characterized the \(n = 3\) Boussinesq hierarchy. Yet for general \(n \ge 3\) with arbitrary apparent singularities or higher-order poles, we found no general formula for \(A_j^{(i)}\).
\end{itemize}

\Part{Why it is hard.}
For any fixed \(n\) and fixed integer indicial exponents at each pole, Frobenius expansion yields an algorithmic system of polynomial no-logarithm conditions in the accessory constants. Some equations at higher resonances become redundant, as in the two examples below. For several poles, the same elliptic coefficients must meet the conditions at every pole.

\Part{A first evening.}
Our SymPy script \texttt{13\_picard\_ode.py} expands \(P(\varepsilon) = k^2\operatorname{sn}^2(iK' + \varepsilon) = \operatorname{sn}^{-2}(\varepsilon)\) and checks the Frobenius no-logarithm conditions for Hermite's Lam\'e-type equations at \(n = 3\) and \(n = 4\):
\begin{itemize}[leftmargin=*,itemsep=1pt,topsep=2pt]
\item \textbf{Order \(n = 3\) (Hermite \S\,XXXVIII):} Picard's equation \(y''' + (\alpha - 6P)y' + \beta y = 0\) has indicial roots \(\{-1, 0, 4\}\) and both no-log residuals vanish identically (\(\alpha, \beta\) free). Mittag-Leffler's second type \(y''' + (\alpha - 3P)y' + (\beta + \gamma P - \tfrac{3}{2}P')y = 0\) has roots \(\{-1, 1, 3\}\); resonance at \(\rho = 1\) gives Hermite's parabola \(3(\alpha - 1 - k^2) + \gamma^2 = 0\), on which the \(\rho = 3\) residual vanishes automatically.
\item \textbf{Order \(n = 4\) (Hermite \S\,XXXVIII, eq.\ D, Mittag-Leffler; roots \(\{-1, 1, 2, 4\}\)):} Writing \(y^{(4)} + (a_0 - 4P)y'' + (b_0 + b_1 P - 4P')y' + (g_0 + g_1 P + g_2 P' - \tfrac{4}{3}P'')y = 0\), the resonances at \(\rho = 1, 2\) cut out the nonlinear 3-parameter variety matching Hermite's two exact conditions in \S\,XXXVIII:
\[b_1 = 2g_2,\qquad g_1 = \tfrac{8}{3}(1+k^2) - 2a_0 - g_2^2,\qquad b_0 = g_2\bigl(a_0 + \tfrac{1}{2}g_2^2 - 2(1+k^2)\bigr),\]
on which the \(\rho = 4\) no-log residual vanishes identically, leaving \((a_0, g_0, g_2)\) free.
\end{itemize}
Next step: add a single apparent singularity \(a_1 \neq 0\) at \(n = 3\) and compute the coupled algebraic variety of \((A_1^{(i)}, a_1)\) using the residue constraints at both \(u = 0\) and \(u = a_1\).

\vspace{1pt}
{\footnotesize\Part{Where we looked} (25 December 2026). OpenAlex, arXiv, the web, and the Left to Solve catalogue (0 hits). \emph{Read:} Hermite \S\S\,XXXVII--XXXIX (French pp.~73--77, English pp.~174--178). \emph{Not opened:} full PDFs of Dickson--Gesztesy--Unterkofler (1999) and Treibich (2025). See also Weikard (2000), Thm.~1.\par
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{13}\phantomsection\hypertarget{q-13}{}\label{q-13}\pdfbookmark[1]{13. Self-Bezoutiant inequalities for complex roots}{b-13}\begingroup% Question 13 of Volume II
% Volume II, Question 13: Weber (1895), Lehrbuch der Algebra I § 84, self-Bezoutiant inequalities for complex roots.
\LeftPage{Ungleichheitsbedingungen, die aber zur Zeit\\ noch nicht bekannt sind}{inequalities among the coefficients, which are not yet known}{Heinrich Weber (1842--1913), in \emph{Lehrbuch der Algebra}, vol.~I (Braunschweig 1895), \hyperlink{reading}{\textcolor{ink}{chapter~7, \S\,84}}, `Anwendung auf die Bezoutiante' (pp.~265--269; reader German pp.~182--184, English pp.~1610--1612). After establishing Sylvester's inertia rule for counting complex root pairs via the self-B\'ezoutiant \(B(f)\), Weber points out that its negative index \(\nu\) can never exceed \(\frac{1}{2}n\) and observes that the explicit algebraic inequalities enforcing this restriction are unknown beyond \(n = 3\).}

\who{Lehrbuch der Algebra, Vol.\ I, \S\,84 (pp.~265--266)}
\begin{Speak}{ngerman}
Die genaue Discussion der Tr\"agheit der quadratischen Formen hatte f\"ur uns nur den Zweck, die Anzahl der reellen und imagin\"aren Wurzeln einer algebraischen Gleichung durch Abz\"ahlung der positiven und negativen Quadrate der Bezoutiante zu bestimmen. Ist \(n\) der Grad der Gleichung, so ist ihre Bezoutiante eine quadratische Form von \(n - 1\) Ver\"anderlichen, und im \S.\,73 haben wir sie f\"ur \(n = 3, 4, 5\) vollst\"andig gebildet und die Wege kennen gelernt, wie man auch in anderen F\"allen zu ihrer Berechnung gelangen kann.

Wir haben schon fr\"uher bemerkt, dass die Bezoutiante nicht eine allgemeine quadratische Form ist, sondern dass sie die besondere Eigenth\"umlichkeit hat, dass die Anzahl \(\nu\) ihrer negativen Quadrate niemals gr\"osser als \(\frac{1}{2}n\) werden kann. Diese Eigenth\"umlichkeit muss in gewissen \textbf{Ungleichheitsbedingungen} zwischen den Co\"efficienten ihren Ausdruck finden, \textbf{die aber zur Zeit noch nicht bekannt sind}. Nur in dem Falle \(n = 3\) k\"onnen wir den algebraischen Charakter dieser Beschr\"ankung vollst\"andig angeben.

F\"ur die cubische Gleichung \(f(x) = a_0 x^3 + a_1 x^2 + a_2 x + a_3 = 0\) ist die Bezoutiante nach \S.\,73, (13) nichts Anderes, als die Hessesche Covariante \(-\frac{2}{3}H(t_1, t_0) = -\frac{2}{3}(A_0 t_1^2 + A_1 t_1 t_0 + A_2 t_0^2)\). Es besteht aber, wenn \(D\) die Discriminante, also \(3D = 4A_0 A_2 - A_1^2\) ist, die Relation [\S.\,62, (4), (12)] \(4H^3 + Q^2 + 27Df^2 = 0\), mithin, wenn wir darin \(t_0 = 0\) setzen,
\[4A_0^3 + q_0^2 + 27Da_0^2 = 0,\]
wenn \(q_0 = 27a_0^2 a_3 - 9a_0 a_1 a_2 + 2a_1^3\) ist. Diese Relation zeigt, dass \(A_0\) und \(D\) nicht zugleich positiv sein k\"onnen; und dass also die Form \(-H\) nicht in zwei negative Quadrate zerlegbar ist.
\switchcolumn
\selectlanguage{english}
Our detailed discussion of the inertia of quadratic forms had just one purpose: to determine the number of real and imaginary roots of an algebraic equation by counting the positive and negative squares of the Bezoutiant. If \(n\) is the degree of the equation, its Bezoutiant is a quadratic form in \(n - 1\) variables, and in \S\,73 we formed it in full for \(n = 3, 4, 5\) and learned how we can calculate it in other cases as well.

We have already noted that the Bezoutiant is not a general quadratic form, but has the particular feature that the number \(\nu\) of its negative squares can never be greater than \(\frac{1}{2}n\). This feature must find expression in certain \textbf{inequalities} among the coefficients, \textbf{but these are not yet known}. It is only in the case \(n = 3\) that we can give the algebraic character of this restriction in full.

For the cubic equation \(f(x) = a_0 x^3 + a_1 x^2 + a_2 x + a_3 = 0\), the Bezoutiant, by \S\,73, (13), is nothing other than the Hessian covariant \(-\frac{2}{3}H(t_1, t_0) = -\frac{2}{3}(A_0 t_1^2 + A_1 t_1 t_0 + A_2 t_0^2)\). Now if \(D\) is the discriminant, so that \(3D = 4A_0 A_2 - A_1^2\), we have the relation [\S\,62, (4), (12)] \(4H^3 + Q^2 + 27Df^2 = 0\). So if we set \(t_0 = 0\) in it, we find
\[4A_0^3 + q_0^2 + 27Da_0^2 = 0,\]
where \(q_0 = 27a_0^2 a_3 - 9a_0 a_1 a_2 + 2a_1^3\). This relation shows that \(A_0\) and \(D\) cannot both be positive, and hence that the form \(-H\) cannot be decomposed into two negative squares.
\end{Speak}

\begin{Words}
\emph{Bezoutiante}: for a real degree-\(n\) polynomial \(f(x)\), the symmetric \((n - 1)\times(n - 1)\) quadratic form \(B(f)\) obtained from \(\frac{f'(x)g(y) - g(x)f'(y)}{n(x - y)}\) with \(g(x) = nf(x) - xf'(x)\) (equivalently the Hermite--B\'ezout form on \(n - 1\) variables after eliminating \(x^n\)).\enskip
\emph{Tr\"agheit} (\(\pi, \nu\)): Sylvester inertia of \(B(f)\); for squarefree \(f\), \(\nu\) equals the number of conjugate complex root pairs of \(f\), so \(\nu \le \lfloor n/2 \rfloor\) and \(\pi = n - 1 - \nu \ge \lceil n/2 \rceil - 1\).\enskip
\emph{Hessesche Covariante}: for \(n = 3\), \(B(f) = -\frac{2}{3}H\), and its syzygy \(4H^3 + Q^2 + 27Df^2 = 0\) forces \(6\det B \le B_{11}^3\) for monic cubics, directly excluding \(\nu = 2\). Bold type is ours.
\end{Words}

\vspace{3pt}
\begin{center}
\begin{tikzpicture}[scale=0.88]
  % Grid of possible vs realized negative inertia nu for n = 2..8
  \foreach \n in {2,3,4,5,6,7,8}{
    \node[font=\scriptsize] at (\n, -0.45) {\(n=\n\)};
    \pgfmathtruncatemacro{\maxnu}{\n - 1}
    \pgfmathtruncatemacro{\allow}{int(\n / 2)}
    \foreach \k in {0,...,\maxnu}{
      \ifnum\k>\allow
        \draw[ink!70,fill=ink!15] (\n-0.32,\k*0.42-0.14) rectangle (\n+0.32,\k*0.42+0.14);
        \node[font=\tiny,ink] at (\n,\k*0.42) {\(\times\)};
      \else
        \fill[black!72] (\n-0.32,\k*0.42-0.14) rectangle (\n+0.32,\k*0.42+0.14);
      \fi
    }
  }
  \foreach \k in {0,1,2,3,4,5,6,7}{
    \node[font=\tiny,left] at (1.55,\k*0.42) {\(\nu=\k\)};
  }
  \fill[black!72] (1.85,2.60) rectangle (2.25,2.85); \node[font=\scriptsize,right] at (2.32,2.72) {realized (\(\nu \le \lfloor n/2 \rfloor\))};
  \draw[ink!70,fill=ink!15] (1.85,2.16) rectangle (2.25,2.41); \node[font=\scriptsize,right,ink] at (2.32,2.28) {forbidden for \(B(f)\)};
\end{tikzpicture}\par\vspace{1pt}
{\scriptsize Negative inertia \(\nu\) of an \((n-1)\times(n-1)\) symmetric matrix versus a self-B\'ezoutiant \(B(f)\): forbidden cells (\(\times\)) grow as \(\lceil n/2 \rceil - 1\) starting at \(n = 3\).\par}
\end{center}

\RightPage{Self-B\'ezoutiant inequalities for complex roots}

\begin{Question}
For a real degree-\(n\) polynomial \(f(x) = a_0 x^n + \dots + a_n\) (\(a_0 \neq 0\)), let \(B(f) \in \mathrm{Sym}_{n-1}(\mathbf{R})\) be its \((n - 1)\times(n - 1)\) self-B\'ezoutiant (whose negative inertia \(\nu(B(f))\) counts conjugate complex root pairs of squarefree \(f\), hence always satisfies \(\nu \le \lfloor n/2 \rfloor\)). Abstractly, the image \(\mathcal{B}_n = \{B(f) : f \in \mathbf{R}[x]_n\}\) is semialgebraic by Tarski--Seidenberg.
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=3pt]
\item For \(n \ge 4\) (and especially \(n = 5\), where both \(\nu = 3\) and \(\nu = 4\) are forbidden), find an \textbf{explicit, minimal} system of algebraic (or \(\mathrm{SL}_2\)-invariant / sum-of-squares) identities and inequalities in the entries or principal minors of \(B(f)\) that enforces \(\nu(B(f)) \le \lfloor n/2 \rfloor\)---generalizing Weber's cubic syzygy \(4A_0^3 + q_0^2 + 27Da_0^2 = 0\).
\item More sharply, give an explicit minimal polynomial description of the semialgebraic image \(\mathcal{B}_n \subset \mathrm{Sym}_{n-1}(\mathbf{R})\) for each fixed signature \((\pi, \nu)\) with \(0 < \nu \le \lfloor n/2 \rfloor\). Here minimize the number of distinct polynomial sign tests in a Boolean description, with no auxiliary variables.
\end{enumerate}
\end{Question}

\Part{From their words to ours.}
Weber poses this directly in \S\,84: noting that \(\nu \le \frac{1}{2}n\) restricts \(B(f)\) among general \((n-1)\)-variable quadratic forms, he writes that the algebraic inequalities expressing this restriction are not yet known beyond \(n = 3\). Because Tarski--Seidenberg guarantees abstract semialgebraic definability, our modern statement sharpens his question to an \emph{explicit, minimal} invariant-theoretic or sum-of-squares system directly in the entries and minors of \(B(f)\).

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item \textbf{All-real roots (\(\nu = 0\)):} Building on J.\,J.~Sylvester (\emph{Phil.\ Trans.}\ 143, 1853, \href{https://doi.org/10.1098/rstl.1853.0018}{\textcolor{ink}{doi:10.1098/rstl.1853.0018}}), C.~Procesi and G.~Schwarz (\emph{Invent.\ Math.}\ 81, 1985, \href{https://doi.org/10.1007/bf01388587}{\textcolor{ink}{doi:10.1007/bf01388587}}) characterized the orbit-space image of real-rooted polynomials (\(\nu = 0\)) by positive semidefiniteness of the Hermite--B\'ezout matrix \(B(f) \succeq 0\); A.~Parusi\'nski and A.~Rainer (2025, \href{https://doi.org/10.1007/978-3-031-68711-2_3}{\textcolor{ink}{doi:10.1007/978-3-031-68711-2\_3}}) survey smooth root-lifting across the hyperbolic cone.
\item \textbf{Pair B\'ezoutians \(B(f, g)\):} F.\,I.~Lander (1974), U.~Helmke and P.\,A.~Fuhrmann (\emph{Linear Algebra Appl.}\ 122--124, 1989, \href{https://doi.org/10.1016/0024-3795(89)90684-8}{\textcolor{ink}{doi:10.1016/0024-3795(89)90684-8}}), and T.~Ehrhardt and K.~Rost (\emph{Linear Algebra Appl.}\ 439, 2013, \href{https://doi.org/10.1016/j.laa.2012.08.021}{\textcolor{ink}{doi:10.1016/j.laa.2012.08.021}}; \emph{Oper.\ Matrices} 16, 2022, \href{https://doi.org/10.7153/oam-2022-16-59}{\textcolor{ink}{doi:10.7153/oam-2022-16-59}}) characterize general two-polynomial B\'ezoutians \(B(f, g)\) via Hankel inverses and displacement equations---but pair B\'ezoutians realize \emph{every} signature, erasing the self-B\'ezoutiant bound \(\nu \le \lfloor n/2 \rfloor\). E.~Shamovich and V.~Vinnikov (\emph{Adv.\ Math.}\ 353, 2019, \href{https://doi.org/10.1016/j.aim.2019.05.027}{\textcolor{ink}{doi:10.1016/j.aim.2019.05.027}}) treat multivariate generalizations. No explicit minimal inequality system for \(\nu \le \lfloor n/2 \rfloor\) on \(B(f)\) for \(n \ge 5\) was found.
\end{itemize}

\Part{Why it is hard.}
Positive semidefiniteness tests whether an ambient matrix has \(\nu=0\). It does not tell us whether the matrix comes from a polynomial \(f\). The entries must satisfy additional relations. With negative eigenvalues allowed, can one make those relations explain the inertia bound directly?

\Part{A first evening.}
Our SymPy script \texttt{14\_bezoutiant.py} verifies Weber's \(n = 3\) cubic syzygy (\(6\det B = B_{11}^3 - 54q^2 \le B_{11}^3\) for \(x^3 + px + q\)), confirms the editorial \(\frac{1}{4}\) factor in his quartic minor (\(\det B_4 = \frac{1}{4}D\) for \(x^4 + ax^2 + bx + c\), versus printed `\(D\)' in the 1895 German text), and observes that \textbf{Weber's own \S\,84 identity (orig.\ p.~268) already gives an explicit \(n = 4\) algebraic certificate forbidding \(\nu = 3\) for depressed monic quartics}. Writing \(M_1 = B_{22} = -2a\), \(M_2 = B_{22}B_{11} - B_{12}^2 = -2a^3 + 8ac - 9b^2\), and \(M_3 = \det B_4 = \frac{1}{4}D\):
\[108\,M_3 = 4(M_1^2 - 3B_{11})^3 - \bigl(2M_1(M_1^2 - 3B_{11}) - 3M_2\bigr)^2.\]
If \(B_4\) were negative definite (\(\nu = 3\)), then \(M_1 < 0\) and \(M_2 > 0\), forcing \(B_{11} = (M_2 + B_{12}^2)/M_1 < 0\); setting \(u = -M_1 > 0\), \(v = -3B_{11} > 0\), \(w = 3M_2 \in (0, uv]\) minimizes the right-hand side at \(w = uv\), giving \(108\,M_3 \ge v^2(3u^2 + 4v) > 0\)---contradicting \(M_3 < 0\)!

At \textbf{\(n = 5\)}, where \(B_5(f)\) is \(4\times 4\) (and \(\det B_5 = \frac{1}{5}D\) for Weber's \(x^5 + x^2 + a\)), exact Descartes-rule inertia over 300 random depressed quintics yields \((\pi, \nu, \rho) \in \{(4,0,0)\text{ [1]}, (3,1,0)\text{ [117]}, (2,2,0)\text{ [177]}, (2,1,1)\text{ [5]}\}\), with \(\nu \in \{3, 4\}\) strictly absent---yet no Weber-style single identity excluding \(\nu \ge 3\) is known for \(n = 5\).

\vspace{1pt}
{\footnotesize\Part{Where we looked} (25 December 2026). OpenAlex, the web, and the Left to Solve catalogue (0 hits). \emph{Read:} Weber, \emph{Lehrbuch der Algebra} I, \S\,84 (German pp.~182--184, English pp.~1610--1612). \emph{Not opened} (paywalled): full PDFs of Procesi--Schwarz (1985) and Ehrhardt--Rost (2013, 2022).\par
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{14}\phantomsection\hypertarget{q-14}{}\label{q-14}\pdfbookmark[1]{14. Davenport's conjecture on successive minima}{b-14}\begingroup% Question 14 of Volume II
% Volume II, Question 14: Minkowski (1896) -> Harold Davenport (1946), successive minima and packing density (n >= 4).
\LeftPage{eine wesentliche Verallgemeinerung des in 30.\ gefundenen Theorems}{a substantial generalization of the theorem found in 30}{Hermann Minkowski (1864--1909), in \emph{Geometrie der Zahlen} (Teubner, Leipzig 1896/1910), chapter~V, \S\,53 (pp.~218--219; reader German p.~139, English p.~283), stating his Second Theorem on successive minima. Minkowski already knew the \(2^n\) bound is loose for ellipsoids and planar bodies; sharpening it by the densest lattice packing density \(\delta_L(K)\) was posed fifty years later by Harold Davenport (1946) and remains open for every dimension \(n \ge 4\).}

\who{Geometrie der Zahlen, Ch.\ V, \S\,53 (pp.~218--219)}
\begin{Speak}{ngerman}
Indem nun hierin \(\Omega\) beliebig gross genommen werden kann, geht daraus in der That
\[M_1^{\nu_1}\cdots M_\lambda^{\nu_\lambda} J \le 2^n\]
hervor. Man ist damit zu folgendem Satze gelangt, der \textbf{eine wesentliche Verallgemeinerung des in 30.\ gefundenen Theorems} darstellt:

Es sei \(f(x_1, \dots, x_n)\) irgend eine Function von \(x_1, \dots, x_n\), welche folgende Bedingungen erf\"ullt:
\begin{align*}
f(0, \dots, 0) &= 0,\\
f(x_1, \dots, x_n) &> 0,\; \text{wenn nicht } x_1 = 0, \dots, x_n = 0 \text{ ist},\\
f(tx_1, \dots, tx_n) &= t\,f(x_1, \dots, x_n),\; \text{wenn } t > 0 \text{ ist},\\
f(x_1 + y_1, \dots, x_n + y_n) &\le f(x_1, \dots, x_n) + f(y_1, \dots, y_n),\\
f(-x_1, \dots, -x_n) &= f(x_1, \dots, x_n);
\end{align*}
dabei besitzt das \(n\)-fache Integral \(\int dx_1\cdots dx_n\), mit lauter positiven Integrationsrichtungen \"uber den Bereich \(f(x_1, \dots, x_n) \le 1\) erstreckt, immer einen bestimmten positiven Werth \(J\). Alsdann existirt immer mindestens ein System von \(n^2\) ganzen Zahlen \(p_h^{(k)}\) \((h, k = 1, \dots, n)\), wof\"ur die Determinante \(\bigl|p_h^{(k)}\bigr|\) von Null verschieden ist und die Ungleichung
\[f\bigl(p_1^{(1)}, \dots, p_n^{(1)}\bigr)\cdots f\bigl(p_1^{(n)}, \dots, p_n^{(n)}\bigr) \le \frac{2^n}{J}\]
erf\"ullt ist. Der Betrag der Determinante \(\bigl|p_h^{(k)}\bigr|\) f\"allt dabei immer \(\le n!\) aus.
\switchcolumn
\selectlanguage{english}
Since \(\Omega\) can be taken arbitrarily large here, this does indeed give
\[M_1^{\nu_1}\cdots M_\lambda^{\nu_\lambda} J \le 2^n.\]
We have thus arrived at a theorem that \textbf{substantially generalizes the one found in 30}. It reads as follows:

Let \(f(x_1, \dots, x_n)\) be any function of \(x_1, \dots, x_n\) satisfying the following conditions:
\begin{align*}
f(0, \dots, 0) &= 0,\\
f(x_1, \dots, x_n) &> 0,\quad \text{unless } x_1 = 0, \dots, x_n = 0,\\
f(tx_1, \dots, tx_n) &= t\,f(x_1, \dots, x_n),\quad \text{if } t > 0,\\
f(x_1 + y_1, \dots, x_n + y_n) &\le f(x_1, \dots, x_n) + f(y_1, \dots, y_n),\\
f(-x_1, \dots, -x_n) &= f(x_1, \dots, x_n).
\end{align*}
The \(n\)-fold integral \(\int dx_1\cdots dx_n\), taken with all directions of integration positive over the region \(f(x_1, \dots, x_n) \le 1\), then always has a definite positive value \(J\). Then there is always at least one system of \(n^2\) integers \(p_h^{(k)}\) \((h, k = 1, \dots, n)\) for which the determinant \(\bigl|p_h^{(k)}\bigr|\) is nonzero and the following inequality holds:
\[f\bigl(p_1^{(1)}, \dots, p_n^{(1)}\bigr)\cdots f\bigl(p_1^{(n)}, \dots, p_n^{(n)}\bigr) \le \frac{2^n}{J}.\]
The absolute value of the determinant \(\bigl|p_h^{(k)}\bigr|\) is then always \(\le n!\).
\end{Speak}

\begin{Words}
\emph{Function \(f\)} with \(f(x) \le 1\): the gauge (norm) of an origin-symmetric convex body \(K \subset \mathbf{R}^n\) of volume \(J = \operatorname{vol}(K)\).\enskip
\(M_1^{\nu_1}\cdots M_\lambda^{\nu_\lambda}\): the product \(\lambda_1\cdots\lambda_n\) of the \(n\) \emph{successive minima} of \(K\) with respect to \(\mathbf{Z}^n\) (grouped by multiplicities \(\nu_j\)), where \(\lambda_i(K, \Lambda) = \inf\{\lambda > 0 : \dim\operatorname{span}(\lambda K \cap \Lambda) \ge i\}\).\enskip
\emph{Theorem in 30}: Minkowski's First Theorem (\(\lambda_1^n \operatorname{vol}(K) \le 2^n \det\Lambda\)); \S\,53 sharpens \(\lambda_1^n\) to \(\lambda_1\cdots\lambda_n\). Bold type is ours.
\end{Words}

\vspace{3pt}
\begin{center}
\begin{tikzpicture}[scale=0.88]
  % Schematic comparison: Minkowski bound 1 vs Davenport packing factor delta_L(K) across dimensions n=2..5
  \draw[->,black!55] (0.5,0) -- (7.8,0) node[right,font=\scriptsize] {\(n\)};
  \draw[->,black!55] (0.8,-0.1) -- (0.8,2.35);
  \draw[black!55,dashed] (0.8,2.05) -- (7.4,2.05) node[right,font=\scriptsize,black!75] {\(1\) (Minkowski)};
  % Proved bars (dark): n=2 (disk pi/sqrt(12)=0.907 -> 1.86), n=3 (O_3 18/19=0.947 -> 1.94)
  \fill[black!72] (1.35,0) rectangle (2.25,1.86);
  \node[font=\tiny,white,align=center] at (1.80,0.93) {\(B_2\):\\ \(0.907\)};
  \node[font=\scriptsize,below] at (1.80,0) {\(2\) (proved)};
  \fill[black!72] (2.95,0) rectangle (3.85,1.94);
  \node[font=\tiny,white,align=center] at (3.40,0.97) {\(O_3\):\\ \(18/19\)};
  \node[font=\scriptsize,below] at (3.40,0) {\(3\) (Woods '56)};
  \draw[ink!75,dashed,thick] (4.38,-0.25) -- (4.38,2.35);
  % Open frontier: n=4 (O_4 >= 0.8248 -> 1.69), n>=5
  \fill[ink!22] (4.70,0) rectangle (5.85,1.69);
  \draw[ink,thick] (4.70,0) rectangle (5.85,1.69);
  \node[font=\tiny,ink,align=center] at (5.28,0.85) {\(O_4\):\\ \(\ge 0.8248\)};
  \node[font=\scriptsize,ink,below] at (5.28,0) {\(4\) (open)};
  \fill[ink!14] (6.40,0) rectangle (7.20,1.25);
  \draw[ink,dashed] (6.40,0) rectangle (7.20,1.25);
  \node[font=\scriptsize,ink] at (6.80,0.62) {\textbf{?}};
  \node[font=\scriptsize,ink,below] at (6.80,0) {\(n \ge 5\)};
\end{tikzpicture}\par\vspace{1pt}
{\scriptsize Normalised bound \(\lambda_1\cdots\lambda_n \operatorname{vol}(K)/(2^n\det\Lambda) \le \delta_L(K)\): proved for \(n \le 3\) (Woods 1956) and all ellipsoids, open for all \(n \ge 4\).\par}
\end{center}

\RightPage{Davenport's conjecture on successive minima}

\begin{Question}
Let \(K \subset \mathbf{R}^n\) be a centrally symmetric convex body (\(K = -K\)) with critical determinant \(\Delta(K) = \inf\{\det\Lambda : \Lambda \cap \operatorname{int}(K) = \{0\}\}\) and densest lattice packing density \(\delta_L(K) = \operatorname{vol}(K) / (2^n \Delta(K))\). For any full-rank lattice \(\Lambda \subset \mathbf{R}^n\), let \(\lambda_1 \le \dots \le \lambda_n\) be the successive minima of \(K\) with respect to \(\Lambda\). Define the \emph{anomaly} of \(K\) by
\[a(K) = \sup_{\Lambda} \frac{\lambda_1(K, \Lambda)\cdots \lambda_n(K, \Lambda)\,\Delta(K)}{\det(\Lambda)} = \sup_{\Lambda} \frac{\lambda_1\cdots\lambda_n \operatorname{vol}(K)}{2^n \delta_L(K)\det(\Lambda)} \ge 1.\]
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=3pt]
\item (\textbf{Davenport's conjecture, 1946}) For every dimension \(n \ge 4\) and every centrally symmetric convex body \(K \subset \mathbf{R}^n\), does Minkowski's Second Theorem sharpen to \(a(K) = 1\), i.\,e.,
\[\lambda_1(K, \Lambda)\cdots \lambda_n(K, \Lambda)\,\operatorname{vol}(K) \le 2^n \delta_L(K)\,\det(\Lambda)?\]
\item Even in the smallest open dimension \(n = 4\), does \(a(K) = 1\) hold for explicit non-ellipsoidal bodies such as the 4D cross-polytope \(O_4 = \{\sum_{i=1}^4 |x_i| \le 1\}\) and the 4D bidisk \(B_2 \times B_2\)?
\end{enumerate}
\end{Question}

\Part{From their words to ours.}
Minkowski proved \(\lambda_1\cdots\lambda_n \operatorname{vol}(K) \le 2^n \det(\Lambda)\) in \S\,53 (for \(\Lambda = \mathbf{Z}^n\), general \(\Lambda\) by linear change of variables), while his diagonal-rescaling argument in \S\,51 yields \(a(K) = 1\) for all ellipsoids, and his planar analysis (\S\,50; 1904) settles \(n = 2\). Asking whether the factor \(\delta_L(K)\) always improves \(2^n\) in arbitrary dimension is \textbf{not} in Minkowski's text: it was posed by Harold Davenport in 1946 (and is distinct from the later \emph{discrete} lattice-point conjectures of Betke, Henk, and Wills, 1993).

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item \textbf{Dimensions \(n \le 3\) completely settled:} H.~Davenport (\emph{Nederl.\ Akad.\ Wetensch.\ Proc.}\ 49, 1946, pp.~822--828) formulated \(a(K) = 1\) (equivalently \(\lambda_1\cdots\lambda_n \Delta(K) \le \det\Lambda\)); Minkowski already had \(n = 2\) and all ellipsoids. Building on R.\,A.~Rankin (\emph{Proc.\ Camb.\ Phil.\ Soc.}\ 49, 1953, \href{https://doi.org/10.1017/s0305004100028036}{\textcolor{ink}{doi:10.1017/s0305004100028036}}), A.\,C.~Woods (\emph{Proc.\ Camb.\ Phil.\ Soc.}\ 52, 1956, \href{https://doi.org/10.1017/s0305004100031418}{\textcolor{ink}{doi:10.1017/s0305004100031418}}) proved \(a(K) = 1\) for \textbf{all} 3-dimensional centrally symmetric convex bodies (including Minkowski's 1904 regular octahedron \(O_3\)).
\item \textbf{Dimension \(n \ge 4\) wide open (and a 2026 contrast):} As surveyed by I.~Aliev and M.~Henk (\emph{Comm.\ Math.}\ 31(2), 2023, \S\,3 Problem~1, \href{https://doi.org/10.46298/cm.11155}{\textcolor{ink}{doi:10.46298/cm.11155}}, \href{https://arxiv.org/abs/2304.00120}{\textcolor{ink}{arXiv:2304.00120}}), Davenport's conjecture remains open for every \(n \ge 4\). By contrast, for the \emph{discrete} lattice-point conjectures of U.~Betke, M.~Henk, and J.\,M.~Wills (\emph{Discrete Comput.\ Geom.}\ 9, 1993, \href{https://doi.org/10.1007/bf02189316}{\textcolor{ink}{doi:10.1007/bf02189316}}), J.~Wang and F.~Xue (30~October 2026, \href{https://arxiv.org/abs/2610.41125}{\textcolor{ink}{arXiv:2610.41125}}, unrefereed) report a proof of the volume-minima upper bound \(\#(K \cap \Lambda) \le \frac{\operatorname{vol}(K)}{\det\Lambda}\prod_{i=1}^n(1 + \frac{i\lambda_i}{2})\) in \emph{all} dimensions, while \(\#(K \cap \Lambda) \le \prod_{i=1}^n \lfloor 2/\lambda_i + 1 \rfloor\) and Davenport's continuous conjecture both remain open for \(n \ge 4\).
\end{itemize}

\Part{Why it is hard.}
One sufficient construction produces a \(K\)-admissible lattice of determinant \(\det(\Lambda)/(\lambda_1\cdots\lambda_n)\). For a ball, take orthonormal coordinates adapted to the flag of successive minima and divide coordinate \(i\) by \(\lambda_i\). A vector whose last nonzero coordinate is \(j\) has length at least \(\lambda_j\), so its new length is at least one. For a general body, stretching earlier coordinates can decrease the gauge.

\Part{A first evening.}
Our pure-Python script \texttt{15\_davenport\_minima.py} estimates successive minima in floating point via LLL reduction and Fincke--Pohst sphere enumeration, testing \(P(K, \Lambda) = \lambda_1\cdots\lambda_n \operatorname{vol}(K)/(2^n\det\Lambda)\) on critical lattices and 200 random lattices (100 isotropic + 100 skewed) per body:

\vspace{2pt}
\begin{center}
\footnotesize
\begin{tabular}{@{}lrrrr@{}}\toprule
Body \(K\) (status) & \(n\) & ref.\ lattice \(P\) & random max \(P\) & \(\delta_L(K)\)\\\midrule
\(O_3\) (Woods 1956, proved) & 3 & \(0.94737\) & \(0.83704\) & \(18/19 \approx 0.94737\)\\
\(B_4\) (Minkowski, proved) & 4 & \(0.61685\) & \(0.44332\) & \(\pi^2/16 \approx 0.61685\)\\
\(O_4\) (cross-polytope, \textbf{open}) & 4 & \(0.33333\) & \(0.57313\) & \(\gtrsim 0.82486\)\\
\(B_2 \times B_2\) (bidisk, \textbf{open}) & 4 & \(0.82247\) & \(0.52622\) & \(\ge \pi^2/12 \approx 0.82247\)\\\bottomrule
\end{tabular}\par\vspace{2pt}
{\scriptsize Numerical tests with \texttt{15\_davenport\_minima.py}. Reference lattices: Minkowski's 1904 critical lattice for \(O_3\) (\(\Delta = 19/108\), hitting \(P/\delta_L = 1\)), \(D_4\) for \(B_4\) (hitting \(P/\delta_L = 1\)) and \(O_4\), and \(A_2 \times A_2\) for \(B_2 \times B_2\).\par}
\end{center}

\vspace{1pt}
{\footnotesize\Part{Where we looked} (25 December 2026). OpenAlex, arXiv, the web, and the Left to Solve catalogue (0 hits for Davenport 1946). \emph{Read:} Minkowski \emph{Geometrie der Zahlen} \S\S\,50--54 (German pp.~137--140, English pp.~270--284); Aliev--Henk (2023, \texttt{arXiv:2304.00120}) and Wang--Xue (2026, \texttt{arXiv:2610.41125}). \emph{Not opened} (paywalled): full PDFs of Davenport (1946), Rankin (1953), Woods (1956), and Betke--Henk--Wills (1993).\par
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{15}\phantomsection\hypertarget{q-15}{}\label{q-15}\pdfbookmark[1]{15. Asymptotic growth of realizable Gauss words}{b-15}\begingroup% Question 15 of Volume II
% Volume II, Question 15: Carl Friedrich Gauss (Nachlass 1844, Werke VIII, 1900) — Asymptotic growth of realizable Gauss words
\LeftPage{obgleich dem Criterium gen\"ugt ist,\\ unm\"oglich}{impossible even though it satisfies the criterion}{Carl Friedrich Gauss (1777--1855), in his posthumous fragment \emph{Zur Geometrie der Lage, f\"ur zwei Raumdimensionen} (dated 30~Dec.\ 1844 by Ernst Schering from a companion footnote), published in \emph{Werke}, vol.~VIII (Leipzig, 1900), pp.~282--285 (footnote p.~272; remarks p.~286; reader German pp.~259, 269--273, English pp.~676, 686--690). Gauss tabulated the realizable crossing words of closed plane curves up to \(n = 5\) and noted that his parity rule fails at \(n = 5\); the asymptotic growth question on the next page is a modern enumerative-topology problem prompted by his tables, not one posed by Gauss himself.}

\who{Zur Geometrie der Lage, f\"ur zwei Raumdimensionen (Gauss Werke VIII, 1900, p.~284; reader de~p.~271, en~p.~688)}
\begin{Speak}{ngerman}
Man kann die m\"oglichen Tracte auch als geschlossene ansehen, und folglich aus jedem m\"oglichen durch Vorr\"uckung des Anfangsgliedes andere ableiten. Die 24 m\"oglichen, welche sich unter den 105 Tracten f\"ur 4 vollst\"andige Knoten befinden, erscheinen in dieser Abh\"angigkeit so: \om{}

Sehr vereinfacht wird die Registrirung, indem man die Pl\"atze mit \(0, 1, 2, 3\) u.\,s.\,w.\ bezeichnet, und diejenigen Paare von Pl\"atzen, die Einem Knoten entsprechen, neben einander setzt. In einem m\"oglichen geschlossenen Tracte muss jedes Paar aus einer geraden und einer ungeraden Zahl bestehen. Z.\,B.\ Nr.~91: \(0.7,\; 2.5,\; 4.1,\; 6.3\) \om{}

Dieses Criterium h\"ort aber bei Perioden von mehr als 4 Knoten auf, f\"ur die M\"oglichkeit zureichend zu sein; z.\,B.\ \texttt{abcadcedbe} oder
\(\bigl(\begin{smallmatrix}0.&2.&4.&6.&8\\3.&5.&7.&9.&1\end{smallmatrix}\bigr)\)
ist, \textbf{obgleich dem Criterium gen\"ugt ist, unm\"oglich}.

Ebenso ist unm\"oglich \texttt{abcabdecde} [oder]
\(\bigl(\begin{smallmatrix}0.&2.&4.&6.&8\\3.&7.&1.&9.&5\end{smallmatrix}\bigr)\).

Die vollst\"andige lexicographische Aufz\"ahlung aller 120 Tractcombinationen f\"ur 5 Knoten auf der folgenden Seite [, wobei die unm\"oglichen Tracte durch einen Stern bezeichnet sind.]
\switchcolumn\selectlanguage{english}
The possible tracks may also be regarded as closed, so one can derive others from each possible track by advancing its starting term. The 24 possible tracks among the 105 tracks for 4 complete knots are grouped by these shifts as follows. \om{}

Recording is greatly simplified by numbering the positions \(0, 1, 2, 3\) and so on and placing the pairs of positions that correspond to a single knot side by side. In a possible closed track each pair must consist of an even and an odd number. For example, No.~91: \(0.7,\; 2.5,\; 4.1,\; 6.3\) \om{}

For periods of more than 4 knots, however, this criterion ceases to be sufficient for possibility. For example, \texttt{abcadcedbe} or
\(\bigl(\begin{smallmatrix}0.&2.&4.&6.&8\\3.&5.&7.&9.&1\end{smallmatrix}\bigr)\)
is \textbf{impossible even though it satisfies the criterion}.

Likewise impossible is \texttt{abcabdecde} [or]
\(\bigl(\begin{smallmatrix}0.&2.&4.&6.&8\\3.&7.&1.&9.&5\end{smallmatrix}\bigr)\).

The complete lexicographic enumeration of all 120 track combinations for 5 knots on the following page [, with the impossible tracks marked by a star.]
\end{Speak}

\begin{Words}
\emph{geschlossener Tract}: the length-\(2n\) word formed by traversing a generic closed plane curve with \(n\) simple crossings (\emph{vollst\"andige Knoten}), naming each crossing \(a, b, c, \dots\) at its first visit.\enskip
\emph{105 Tracte} (\(n = 4\)) and \emph{120 Tractcombinationen} (\(n = 5\)): there are \((2n - 1)!!\) canonical double-occurrence words of length \(2n\) (\(7!! = 105\) at \(n = 4\)), of which exactly \(n!\) pair even indices with odd ones (\(4! = 24\), all realizable; \(5! = 120\), of which Gauss stars exactly \(7\) as impossible on \emph{Werke} VIII, p.~285).\enskip
\emph{Criterium}: Gauss's even--odd pairing condition (every chord meets an even number of others). In his companion footnote of 30~Dec.\ 1844 (\emph{Werke} VIII, p.~272; reader de~p.~259, en~p.~676), Gauss noted that the sequence of crossings is ``subject to certain conditions whose complete determination will be a subject of further work.'' Bold type is ours.
\end{Words}

\vspace{10pt}
{\centering
\begin{tikzpicture}[scale=1.0,font=\scriptsize]
  % Panel 1: n=4 prime realizable (Gauss No. 54: abcadcbd, pairs 0-3, 1-6, 2-5, 4-7)
  \begin{scope}[shift={(0,0)}]
    \draw[black!45,thin] (0,0) circle (1.48);
    \foreach \i in {0,...,7} {
      \pgfmathsetmacro{\ang}{90 - \i*45}
      \coordinate (A\i) at (\ang:1.48);
      \node[font=\tiny] at (\ang:1.78) {\i};
    }
    \draw[ink,thick] (A0) -- (A3);
    \draw[ink,thick] (A1) -- (A6);
    \draw[ink,thick] (A2) -- (A5);
    \draw[ink,thick] (A4) -- (A7);
    \foreach \i in {0,2,4,6} {\fill[ink] (A\i) circle (2.0pt);}
    \foreach \i in {1,3,5,7} {\fill[white] (A\i) circle (2.0pt); \draw[ink,semithick] (A\i) circle (2.0pt);}
    \node[align=center,font=\scriptsize] at (0,-2.28) {\textbf{Realizable (\(n = 4\), No.~54)}\\ \texttt{abcadcbd} \;\(\cdot\)\; graph \(C_4\)};
  \end{scope}

  % Panel 2: n=5 impossible #57 (abcadcedbe, pairs 0-3, 2-5, 4-7, 6-9, 8-1 -> C_5)
  \begin{scope}[shift={(5.7,0)}]
    \draw[black!45,thin] (0,0) circle (1.48);
    \foreach \i in {0,...,9} {
      \pgfmathsetmacro{\ang}{90 - \i*36}
      \coordinate (B\i) at (\ang:1.48);
      \node[font=\tiny] at (\ang:1.78) {\i};
    }
    \draw[ink,thick] (B0) -- (B3);
    \draw[ink,thick] (B2) -- (B5);
    \draw[ink,thick] (B4) -- (B7);
    \draw[ink,thick] (B6) -- (B9);
    \draw[ink,thick] (B8) -- (B1);
    \foreach \i in {0,2,4,6,8} {\fill[ink] (B\i) circle (2.0pt);}
    \foreach \i in {1,3,5,7,9} {\fill[white] (B\i) circle (2.0pt); \draw[ink,semithick] (B\i) circle (2.0pt);}
    \node[align=center,font=\scriptsize] at (0,-2.28) {\textbf{Impossible (\(n = 5\), No.~57*)}\\ \texttt{abcadcedbe} \;\(\cdot\)\; graph \(C_5\) (2 words)};
  \end{scope}

  % Panel 3: n=5 impossible #53 (abcabdecde, pairs 0-3, 1-4, 2-7, 5-8, 6-9 -> bowtie)
  \begin{scope}[shift={(11.4,0)}]
    \draw[black!45,thin] (0,0) circle (1.48);
    \foreach \i in {0,...,9} {
      \pgfmathsetmacro{\ang}{90 - \i*36}
      \coordinate (C\i) at (\ang:1.48);
      \node[font=\tiny] at (\ang:1.78) {\i};
    }
    \draw[ink,thick] (C0) -- (C3);
    \draw[ink,thick] (C1) -- (C4);
    \draw[ink,thick] (C2) -- (C7);
    \draw[ink,thick] (C5) -- (C8);
    \draw[ink,thick] (C6) -- (C9);
    \foreach \i in {0,2,4,6,8} {\fill[ink] (C\i) circle (2.0pt);}
    \foreach \i in {1,3,5,7,9} {\fill[white] (C\i) circle (2.0pt); \draw[ink,semithick] (C\i) circle (2.0pt);}
    \node[align=center,font=\scriptsize] at (0,-2.28) {\textbf{Impossible (\(n = 5\), No.~53*)}\\ \texttt{abcabdecde} \;\(\cdot\)\; bowtie (5 words)};
  \end{scope}
\end{tikzpicture}\par}\vspace{4pt}
{\scriptsize Chord diagrams of Gauss's examples: every chord connects an even position (\(\bullet\)) to an odd position (\(\circ\)), so all three obey Gauss's parity rule. At \(n = 4\), all \(24\) parity-valid words are realizable (left: the unique prime pattern, No.~54 / figure-eight shadow \(4_1\)). At \(n = 5\), exactly \(7\) of \(120\) fail---all cyclic shifts and reversals of Gauss's two examples (center: \(C_5\), orbit size~2; right: bowtie, orbit size~5).\par}

% =====================================================================
% RIGHT PAGE: today
% =====================================================================
\RightPage{Asymptotic growth of realizable Gauss words}

\begin{Question}
Traverse a generic closed plane curve with \(n\) transverse double points from a chosen starting point and direction, labelling crossings \(a, b, c, \dots\) in order of first visit. Let \(T(n)\) count the resulting canonical length-\(2n\) words (\emph{realizable Gauss words}), and let \(U(n)\) count them up to starting point and reversal (unrooted realizable Gauss diagrams). Connected sum yields \(T(m+k) \ge T(m)\,T(k)\), while every realizable word arises from a rooted \(4\)-regular planar map (Tutte 1963: \(T(n) \le 2\cdot 3^n \binom{2n}{n}/((n+1)(n+2)) \le 12^n\)), so Fekete's lemma ensures that \(\mu := \lim_{n\to\infty} T(n)^{1/n} \in [4, 12]\) exists.
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=2pt]
\item Determine (or characterize analytically) the exponential growth constant \(\mu = \lim_{n\to\infty} T(n)^{1/n}\), as well as the upper growth rate \(\mu_{\mathrm{p}}=\limsup p(n)^{1/n}\) for prime realizable Gauss words (connected chord-interlacement graph).
\item Does \(T(n)\) obey a power-law asymptotic \(T(n) \sim C\,\mu^n\,n^{-s}\) as \(n \to \infty\), and what is the exact subexponential exponent \(s\)? Establish likewise the leading asymptotic of \(U(n)\).
\end{enumerate}
\end{Question}

\Part{From their words to ours.}
In his 30~Dec.\ 1844 footnote, Gauss posed the \emph{recognition} problem---characterizing which double-occurrence words arise from closed plane curves---and tabulated realizable words through \(n = 5\). Asking for the growth constant \(\mu\) and exponent \(s\) of \(T(n)\) is a modern enumerative-topology question prompted by extending Gauss's table, not one Gauss posed. Gauss words differ from curves in general: a composite word with \(k\) summands can yield exponentially many inequivalent spherical or planar curves (by reflecting summands across connecting arcs, and choosing an outer face in the plane), whereas for \(n \ge 3\) \emph{prime} spherical curves (irreducible, indecomposable) biject 1-to-1 with prime realizable Gauss diagrams.

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item \textbf{Realizability criteria (settled):} M.~Dehn (\emph{Acta Math.}\ 67, 1936, \href{https://doi.org/10.1007/BF02401740}{\textcolor{ink}{doi:10.1007/BF02401740}}) solved Gauss's recognition problem; Lov\'asz--Marx (1976), Rosenstiehl (1976), and de Fraysseix--Ossona de Mendez (1999) recast it via the interlacement graph (matrix \(M\)); P.~Rosenstiehl \& R.\,E.~Tarjan (\emph{J.\ Algorithms} 5, 1984, \href{https://doi.org/10.1016/0196-6774(84)90018-X}{\textcolor{ink}{doi:10.1016/0196-6774(84)90018-X}}) gave linear-time recognition; and B.~Shtylla, L.~Traldi \& L.~Zulli (\emph{Discrete Math.}\ 309, 2009, \href{https://doi.org/10.1016/j.disc.2008.02.035}{\textcolor{ink}{doi:10.1016/j.disc.2008.02.035}}) reduced it to \((M + \Lambda)^2 = M + \Lambda\) over \(\mathbf{F}_2\) for some diagonal \(\Lambda\).
\item \textbf{Exact enumerations (through 2026):} Prime spherical curves / prime Gauss diagrams (\href{https://oeis.org/A264759}{\textcolor{ink}{OEIS A264759}}) are known to \(n = 23\) (Kirkman 1885; Hoste et al.\ 1994; B\'etr\'ema; McKay 2023--2024). A.~Khan, A.~Lisitsa, V.~Lopatkin \& A.~Vernitski (\href{https://arxiv.org/abs/2108.02873}{\textcolor{ink}{arXiv:2108.02873}}) and A.~Lisitsa \& A.~Vernitski (\emph{Examples \& Counterexamples} 6, 2024, \href{https://doi.org/10.1016/j.exco.2024.100162}{\textcolor{ink}{doi:10.1016/j.exco.2024.100162}}) checked STZ against \texttt{A264759} to \(n = 12\) and counted connected realizable circle graphs (\href{https://oeis.org/A343358}{\textcolor{ink}{A343358}}) to \(n = 13\); W.\,A.~Stanggassinger (\href{https://doi.org/10.5281/zenodo.23855791}{\textcolor{ink}{doi:10.5281/zenodo.23855791}}, 2026, unrefereed) extended \texttt{A343358} to \(n = 14, 15\) (\(17\,831;\, 74\,581\)).
\item \textbf{Asymptotic conjectures (open):} G.~Schaeffer \& P.~Zinn-Justin (\emph{Exp.\ Math.}\ 13, 2004, \href{https://doi.org/10.1080/10586458.2004.10504557}{\textcolor{ink}{doi:10.1080/10586458.2004.10504557}}; \href{https://arxiv.org/abs/math-ph/0304034}{\textcolor{ink}{math-ph/0304034}}) used non-rigorous 2D quantum-gravity arguments to conjecture a universal exponent \(\gamma = -(1 + \sqrt{13})/6 \approx -0.76759\) for plane curves (\(c\,\tau^n n^{\gamma-2}\), \(\tau \approx 11.4\)), prime plane curves (\(c'\,\tau'^n n^{\gamma-2}\)), and prime alternating knots on the sphere (\(c''\,\tau''^n n^{\gamma-3}\), dropping one power of \(n\) without a marked outer face). Neither \(\mu\) nor \(s\) is proved rigorously.
\end{itemize}

\Part{Why it is hard.}
Decomposing each realizable word into the prime component at position \(0\) and independent insertions into its \(2k\) arcs yields the exact identity \(F(z) = 1 + P(z F(z)^2)\) for \(F(z) = 1 + \sum_{n\ge 1} T(n) z^n\) and prime rooted words \(P(u) = \sum_{k\ge 1} p(k) u^k\). Keeping only \(p(1) = 1\) gives Catalan diagrams (\(\mu \ge 4\)); keeping the first nine counts gives \(\mu>6.87\). Indeed, write \(H=1+\sum_{k=1}^9p(k)u^k\). For \(0<z<1/\mu\) set \(u=zF(z)^2\). Then \(1/z\ge H(u)^2/u\). The unique positive zero of \(2uH'-H\) lies between \(0.25533\) and \(0.25534\) by substitution. There the ratio is minimal and exceeds \(H(0.25533)^2/0.25534>6.87\). For the full series, does the stationary point occur before the convergence radius \(1/\mu_{\mathrm p}\)?

\Part{A first evening.}
Run \texttt{21\_gauss\_words.py} (pure Python, zero dependencies, \({\sim}4\)~s): it tests \((M + \Lambda)^2 = M + \Lambda\) over \(\mathbf{F}_2\) (cross-checked with 0 mismatches against exact planar-graph embedding through \(n = 7\)), recovers Gauss's 5 shift orbits at \(n = 4\) and all 7 starred words at \(n = 5\) (2 shifts of \(C_5\), 5 of the bowtie), and computes \(T(1..9)\) and \(U(1..8)\):

\vspace{3pt}
{\centering\footnotesize
\begin{tabular}{@{}lrrrrrrrrr@{}}\toprule
Crossings \(n\) & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9\\\midrule
Parity-valid \(n!\) & 1 & 2 & 6 & 24 & 120 & 720 & 5\,040 & 40\,320 & 362\,880\\
Realizable \(T(n)\) & 1 & 2 & 6 & 24 & 113 & 592 & 3\,356 & 20\,192 & 127\,224\\
Ratio \(T(n)/T(n-1)\) & --- & 2.00 & 3.00 & 4.00 & 4.71 & 5.24 & 5.67 & 6.02 & 6.30\\
Prime rooted \(p(n)\) & 1 & 0 & 1 & 2 & 6 & 30 & 113 & 538 & 2\,578\\
Unrooted \(U(n)\) & 1 & 1 & 3 & 5 & 15 & 43 & 172 & 750 & ---\\
Prime unrooted (\texttt{A264759} for \(n \ge 3\)) & 1 & 0 & 1 & 1 & 2 & 3 & 10 & 27 & ---\\\bottomrule
\end{tabular}\par}
\vspace{3pt}
At \(n=9\), \(T(n)\) is \(35.1\%\) of \(9!\). To improve the bound, count more rooted prime words. An unrooted count needs orbit sizes before it can enter \(P\).

{\footnotesize\Part{Where we looked} (25 December 2026). Primary text: Gauss, \emph{Werke} VIII (1900), pp.~272, 282--286 (reader de~pp.~259, 269--273; en~pp.~676, 686--690). \emph{Read:} arXiv LaTeX of Schaeffer--Zinn-Justin (\href{https://arxiv.org/abs/math-ph/0304034}{\textcolor{ink}{math-ph/0304034}}) and Khan et al.\ (\href{https://arxiv.org/abs/2108.02873}{\textcolor{ink}{2108.02873}}); OEIS \texttt{A264759}, \texttt{A343358}, \texttt{A008981}--\texttt{A008987}; OpenAlex, arXiv, web, Left to Solve (0 hits). \emph{Not opened (paywalled/abstract-only):} Dehn (1936), Rosenstiehl--Tarjan (1984), Shtylla--Traldi--Zulli (2009), Lisitsa--Vernitski (2024), Stanggassinger (2026, unrefereed Zenodo).
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{16}\phantomsection\hypertarget{q-16}{}\label{q-16}\pdfbookmark[1]{16. Critical determinants of lattice crosspolytopes}{b-16}\begingroup% Question 16 of Volume II
% Volume II, Question 16: Minkowski (1904/1907) — Critical determinants of lattice crosspolytopes
\LeftPage{Die zwei Arten von Gitteroktaedern}{The two kinds of lattice octahedra}{Hermann Minkowski (1864--1909), in Chapter~III, \S\,16 (\emph{Gitteroktaeder}) of \emph{Diophantische Approximationen} (Teubner, Leipzig, 1907, pp.~97--101; first announced in \emph{Nachr.\ Ges.\ Wiss.\ G\"ottingen} 1904, pp.~311--355; reader German pp.~81--84, English pp.~254--256). Minkowski settles dimension~3 completely and does not pose the higher-dimensional question himself; his two-kind classification directly launched the classical \(n\)-dimensional (free) lattice crosspolytope problem.}

\who{Minkowski, 1907. Ch.~III, \S\,16: defining a lattice octahedron and classifying all 3D lattices}
\begin{Speak}{ngerman}
Ein Oktaeder, welches den Nullpunkt zum Mittelpunkt und lauter Gitterpunkte zu Ecken hat, au\ss er diesen aber keine weiteren Gitterpunkte enth\"alt, wollen wir ein \emph{Gitteroktaeder} nennen. \om{} Es sei nun \(AA'BB'CC'\) irgend ein Gitteroktaeder im Gitter der \(x, y, z\). Indem wir zu \(OABC\) als Fundamentaltetraeder Koordinaten \(X, Y, Z\) einf\"uhren, so da\ss{} in \(X, Y, Z\) \(A = (1,0,0)\), \(B = (0,1,0)\), \(C = (0,0,1)\) wird, k\"onnen wir den Bereich des besagten Gitteroktaeders durch die Ungleichung
\[|X| + |Y| + |Z| \le 1\]
definieren. \om{} Wir gelangen somit zu dem Ergebnis, da\ss{} der Zusammenhang zwischen dem Gitter in \(\xi, \eta, \zeta\) und dem zu dem Gitteroktaeder \(AA'BB'CC'\) (d.\,h.\ zum Fundamentaltetraeder \(OABC\)) geh\"origen Gitter in \(X, Y, Z\) notwendig entweder durch die Gleichungen
\[\xi = X,\quad \eta = Y,\quad \zeta = Z,\]
oder durch die Gleichungen
\[\xi = X + Z,\quad \eta = Y + Z,\quad \zeta = 2Z\]
gegeben sein mu\ss{}. Im ersteren Falle wollen wir das besagte Gitteroktaeder als ein Gitteroktaeder \emph{erster Art}, im anderen Falle als ein solches \emph{zweiter Art} bezeichnen. \om{} Im Falle eines Gitteroktaeders zweiter Art aber liegen Gitterpunkte \((\xi,\eta,\zeta)\) nicht nur in den Gitterpunkten \((X,Y,Z)\) vor, sondern \om{} au\ss erdem noch in allen denjenigen Punkten, deren \(X\)-, \(Y\)-, \(Z\)-Koordinaten s\"amtlich ungerade Vielfache von \(\frac{1}{2}\) sind \om{} Sind \(x_1, y_1, z_1; x_2, y_2, z_2; x_3, y_3, z_3\) die Koordinaten von drei mit dem Nullpunkte nicht in einer Ebene gelegenen Eckpunkten eines Gitteroktaeders \om{} so besteht f\"ur den Betrag der Determinante \(\left|\begin{smallmatrix} x_1,& x_2,& x_3\\ y_1,& y_2,& y_3\\ z_1,& z_2,& z_3 \end{smallmatrix}\right|\) \om{} der Wert \(1\) im Falle eines Gitteroktaeders erster Art, dagegen der Wert \(\left|\begin{smallmatrix} 1,& 0,& 1\\ 0,& 1,& 1\\ 0,& 0,& 2 \end{smallmatrix}\right| = 2\) im Falle eines Gitteroktaeders zweiter Art.
\switchcolumn\selectlanguage{english}
We will call an octahedron that has the origin as its center and lattice points as all its vertices, but contains no further lattice points, a \emph{lattice octahedron}. \om{} Let \(AA'BB'CC'\) be any lattice octahedron in the lattice in \(x, y, z\). If we introduce coordinates \(X, Y, Z\) with \(OABC\) as fundamental tetrahedron, so that in \(X, Y, Z\) we have \(A = (1,0,0)\), \(B = (0,1,0)\), \(C = (0,0,1)\), we can define the region of this lattice octahedron by the inequality
\[|X| + |Y| + |Z| \le 1.\]
\om{} We arrive, then, at the result that the connection between the lattice in \(\xi, \eta, \zeta\) and the lattice in \(X, Y, Z\) belonging to the lattice octahedron \(AA'BB'CC'\) (that is, to the fundamental tetrahedron \(OABC\)) must be given either by the equations
\[\xi = X,\quad \eta = Y,\quad \zeta = Z\]
or by the equations
\[\xi = X + Z,\quad \eta = Y + Z,\quad \zeta = 2Z.\]
In the former case we will call the lattice octahedron a lattice octahedron of the \emph{first kind}, and in the other a lattice octahedron of the \emph{second kind}. \om{} But in the case of a lattice octahedron of the second kind, the lattice points \((\xi,\eta,\zeta)\) occur not only at the lattice points \((X,Y,Z)\) but also \om{} at all the points whose \(X, Y, Z\) coordinates are all odd multiples of \(\frac{1}{2}\). \om{} Let \(x_1, y_1, z_1; x_2, y_2, z_2; x_3, y_3, z_3\) be the coordinates of three vertices, not lying in one plane with the origin, of a lattice octahedron \om{} The volume of the octahedron is evidently four thirds of the absolute value of the determinant \(\left|\begin{smallmatrix} x_1,& x_2,& x_3\\ y_1,& y_2,& y_3\\ z_1,& z_2,& z_3 \end{smallmatrix}\right|\). \om{} this absolute value is \(1\) for a lattice octahedron of the first kind, and \(\left|\begin{smallmatrix} 1,& 0,& 1\\ 0,& 1,& 1\\ 0,& 0,& 2 \end{smallmatrix}\right| = 2\) for a lattice octahedron of the second kind.
\end{Speak}

\begin{Words}
\emph{Gitteroktaeder}: an origin-centered octahedron \(\operatorname{conv}(\pm A, \pm B, \pm C)\) whose vertices lie in a lattice \(\Lambda\) and which contains no other points of \(\Lambda\) except \(O\) (in modern terms, a \emph{free admissible} superlattice \(\Lambda \supset \mathbf{Z}^3\) for \(B_1^3\)).\enskip
\emph{erster / zweiter Art}: index \(p = [\Lambda : \mathbf{Z}^3] = 1\) (\(\Lambda = \mathbf{Z}^3\)) or \(p = 2\) (the body-centered cubic superlattice \(\mathbf{Z}^3 + \frac{1}{2}\mathbf{Z}(1,1,1)\), whose extra coset has \(L_1\)-norm \(\frac{3}{2} > 1\)).
\end{Words}

\vspace{4pt}
{\centering
\begin{tikzpicture}[x=1cm,y=0.95cm,font=\scriptsize]
  % Left: 3D octahedron B_1^3 with extra bcc point (1/2,1/2,1/2) outside
  \begin{scope}[shift={(1.7,1.45)}]
    \coordinate (O) at (0,0);
    \coordinate (X) at (1.15,-0.32); \coordinate (Xm) at (-1.15,0.32);
    \coordinate (Y) at (0.62,0.42);  \coordinate (Ym) at (-0.62,-0.42);
    \coordinate (Z) at (0,1.25);     \coordinate (Zm) at (0,-1.25);
    \fill[ink!7] (X) -- (Z) -- (Ym) -- (Zm) -- cycle;
    \fill[ink!13] (X) -- (Y) -- (Z) -- cycle;
    \draw[ink!45,dashed] (Xm) -- (Y) -- (Zm) (Xm) -- (Zm) (Xm) -- (Z) (Xm) -- (Ym);
    \draw[ink,thick] (Z) -- (X) -- (Zm) -- (Ym) -- cycle (Z) -- (Y) -- (X) (Y) -- (Zm);
    \foreach \p in {X,Xm,Y,Ym,Z,Zm} \fill[ink] (\p) circle (1.6pt);
    \fill[black] (O) circle (1.5pt);
    % bcc point (1/2, 1/2, 1/2)
    \coordinate (H) at (0.885,0.675);
    \draw[black!50,densely dotted] (O) -- (H);
    \fill[white] (H) circle (2.2pt); \draw[ink,thick] (H) circle (2.2pt);
    \node[right,ink] at (H) {\(\bigl(\tfrac{1}{2},\tfrac{1}{2},\tfrac{1}{2}\bigr)\)};
    \node[above] at (Z) {\(C\)}; \node[right] at (X) {\(A\)}; \node[below right=-1pt] at (Y) {\(B\)};
    \node[below=1pt,black!75] at (0,-1.3) {Minkowski's 2nd kind (\(n=3, p=2\))};
  \end{scope}
  % Right: Escalating frontier of free max index p_n^*
  \begin{scope}[shift={(4.9,0.2)}]
    \node[anchor=west,font=\scriptsize\bfseries,ink] at (0,2.55) {Max free index \(p_n^* = D_{\max}(n)\) across dimensions:};
    \tikzset{
      done/.style={draw=ink!70,fill=ink!8,rounded corners=1.5pt,minimum width=1.65cm,minimum height=0.90cm,align=center},
      part/.style={draw=ink,fill=ink!16,rounded corners=1.5pt,minimum width=2.25cm,minimum height=0.90cm,align=center},
      open/.style={draw=ink,dashed,fill=white,rounded corners=1.5pt,minimum width=1.65cm,minimum height=0.90cm,align=center}
    }
    \node[done] (d3) at (0.9,1.65) {\(n=3\)\\[1pt]{\normalsize\bfseries 2}};
    \node[done] (d4) at (2.85,1.65) {\(n=4\)\\[1pt]{\normalsize\bfseries 5}};
    \node[done] (d5) at (4.8,1.65) {\(n=5\)\\[1pt]{\normalsize\bfseries 41}};
    \node[part] (d6) at (7.05,1.65) {\(n=6\) (Case 1)\\[1pt]{\normalsize\bfseries 194}};
    \node[open] (d7) at (9.35,1.65) {\(n \ge 7\)\\[1pt]{\normalsize\bfseries ?}};
    \draw[->,ink!70] (d3) -- (d4); \draw[->,ink!70] (d4) -- (d5);
    \draw[->,ink!70] (d5) -- (d6); \draw[->,ink!70] (d6) -- (d7);
    \node[black!70,align=center] at (0.9,0.88) {Minkowski\\1904/07};
    \node[black!70,align=center] at (2.85,0.88) {Brunngraber\\Wolff, Mordell};
    \node[black!70,align=center] at (4.8,0.88) {Bantegnie 1968\\85 classes (2026)};
    \node[black!70,align=center] at (7.05,0.88) {Wang--Xiang--Zhang\\Dec.\ 2026 (non-C1 open)};
    \node[ink,align=center] at (9.35,0.88) {open};
    \node[anchor=west,black!75] at (0,0.22) {Asymptotic base \((p_n^*/n!)^{1/n} \in [0.500,\,0.7595]\) (Cusick--Wolfskill / Blichfeldt).};
  \end{scope}
\end{tikzpicture}\par}

% =====================================================================
% RIGHT PAGE: today
% =====================================================================
\RightPage{Critical determinants of lattice crosspolytopes}

\begin{Question}
Let \(B_1^n = \{x \in \mathbf{R}^n : |x_1| + \dots + |x_n| \le 1\}\) be the unit \(n\)-dimensional crosspolytope. A superlattice \(\Lambda \supset \mathbf{Z}^n\) of finite index \(p = [\Lambda : \mathbf{Z}^n]\) (equivalently, vertices \(\pm v_1, \dots, \pm v_n\) in a lattice with \(|\det(v_1, \dots, v_n)| = p\)) is \emph{free admissible} if \(\Lambda \cap B_1^n = \{0, \pm e_1, \dots, \pm e_n\}\), and \emph{ordinary admissible} if \(\Lambda \cap \operatorname{int}(B_1^n) = \{0\}\). Denote the maximum indices by \(p_n^* = D_{\max}(n)\) (free) and \(p_n\) (ordinary).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=2pt]
\item \textbf{Dimension \(6\) and beyond:} Classify the non-Case-1 admissible superlattices in \(n = 6\) to confirm whether the global maxima equal the respective Case-1 maxima \(194\) and \(210\), and determine \(p_n^*, p_n\) for \(n \ge 7\).
\item \textbf{Asymptotic growth:} Determine the exponential growth base \(\limsup_{n \to \infty} (p_n^* / n!)^{1/n}\) (and the corresponding limsup for \(p_n\)), currently known only to lie in \([\tfrac{1}{2}, \sqrt{2e/(3\pi)}] \approx [0.5000, 0.7595]\).
\end{enumerate}
\end{Question}

\Part{From their words to ours.} Minkowski himself classified only \(n = 3\), proving \(p_3^* = 2\); the higher-dimensional problem was posed by later readers of his lemma. In Minkowski's coordinates \((X_1, \dots, X_n)\) where the crosspolytope is \(B_1^n\), the lattice points of \(\Lambda \supset \mathbf{Z}^n\) form a finite abelian quotient \(\Lambda/\mathbf{Z}^n\) of order \(p = |\det(v_1, \dots, v_n)|\). For a cyclic quotient, \(\Lambda = \mathbf{Z}^n + \frac{1}{p}\mathbf{Z}(a_1, \dots, a_n)\), and free (resp.\ ordinary) admissibility means every nonzero multiple \(k(a_1, \dots, a_n) \bmod p\) has Lee weight strictly greater than \(p\) (resp.\ \(\ge p\)). In \emph{Case~1} of Wang--Xiang--Zhang (\S2), after permuting coordinates one can choose \(a_n=1\), so the first \(n-1\) coordinate vectors extend to a basis of \(\Lambda\).

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item \textbf{Dimensions \(4\) and \(5\):} E.~Brunngraber (1944), K.\,H.~Wolff (1954), and L.\,J.~Mordell (\emph{Canad.\ J.\ Math.}\ 12, 1960, 297--302) settled \(n = 4\), proving \(p_4^* = 5\). R.~Bantegnie (\emph{Acta Arith.}\ 14, 1968, 185--202) determined the \(n = 5\) thresholds \(p_5^* = 41\) and \(p_5 = 48\).
\item \textbf{Computations for \(n = 5, 6\):} S.~Wang, Y.~Xiang, and Y.~Zhang (\href{https://arxiv.org/abs/2612.28385}{\textcolor{ink}{arXiv:2612.28385}}, Dec.\ 2026, unrefereed preprint; data \href{https://doi.org/10.5281/zenodo.22869342}{\textcolor{ink}{Zenodo 22869342}}) report a classification of 5D free admissible lattices---\textbf{85} equivalence classes (83 Case~1 and 2 non-Case-1), confirming \(p_5^* = 41\) and refining Bantegnie's list by ruling out \((35; 17, 14, 5, 3, 1)\) (its \(k = 2\) multiple gives Lee numerator \(26 < 35\))---and give results for Case~1 in \(n = 6\): exact Case-1 maxima \textbf{\(194\)} (108,986 free classes) and \textbf{\(210\)} (410,366 ordinary classes). They discuss non-Case-1 in \(n = 6\), \(n \ge 7\), and exact asymptotics in Problem~7.1.
\item \textbf{Asymptotics and packing:} H.\,F.~Blichfeldt (1936) proved \(p_n \le B(n) \sim n!\,(2e/(3\pi))^{n/2} n/\sqrt{2}\) (see also I.~Talata 2000 and M.~Kova\v{c}evi\'c, \emph{Bull.\ LMS}, 2022, \href{https://doi.org/10.1112/blms.12699}{\textcolor{ink}{doi:10.1112/blms.12699}} on lattice \(B_1^n\) packings), while T.\,W.~Cusick and J.~Wolfskill (\emph{JLMS} 38, 1988) proved \(p_n^* \ge n!/2^n\), leaving an exponential gap in the base \([0.5000, 0.7595]\).
\end{itemize}

\Part{Why it is hard.} Admissible superlattices live at the intersection of geometry of numbers and Lee-metric coding theory. While Minkowski's convex body theorem gives \(p_n \le n!\), maximizing the minimum Lee weight over all abelian quotients \(\Lambda/\mathbf{Z}^n\) resists both algebraic classification (Case~1 alone has \(410{,}366\) ordinary classes in \(n = 6\), and non-cyclic quotients multiply structural cases) and asymptotic averaging, where sphere-packing/Blichfeldt upper bounds and random-cyclic lower bounds stay exponentially apart.

\Part{A first evening.} Run \texttt{16\_crosspolytope.py}: for any cyclic superlattice \((p; a_1, \dots, a_n)\), the minimum Lee numerator \(m = \min_{1 \le k < p} \sum_i \min(ka_i \bmod p,\, p - (ka_i \bmod p))\) instantly certifies free (\(m > p\)), ordinary (\(m = p\)), or invalid (\(m < p\)) status:

\vspace{2pt}
{\centering\footnotesize
\begin{tabular}{@{}lrrrrl@{}}\toprule
Dimension \& witness \((p; a_1, \dots, a_n)\) & \(p\) & \(m\) & Worst \(k\) & \((p/n!)^{1/n}\) & Status\\\midrule
\(n=3\): \((2;\, 1, 1, 1)\) (Minkowski) & 2 & 3 & 1 & 0.6934 & Free max\\
\(n=4\): \((5;\, 1, 1, 2, 2)\) (Brunngraber/Mordell) & 5 & 6 & 1 & 0.6756 & Free max\\
\(n=5\): \((35;\, 17, 14, 5, 3, 1)\) (Bantegnie 1968) & 35 & \textbf{26} & 2 & 0.7816 & \textbf{Fails} (\(<35\))\\
\(n=5\): \((41;\, 1, 4, 10, 16, 18)\) (Bantegnie) & 41 & 44 & 2 & 0.8067 & Free max\\
\(n=5\): \((48;\, 1, 4, 7, 13, 23)\) & 48 & 48 & 1 & 0.8326 & Ordinary max\\
\(n=6\): \((194;\, 35, 61, 75, 81, 91, 1)\) (WXZ 2026) & \textbf{194} & 196 & 10 & 0.8037 & Case-1 free max\\
\(n=6\): \((210;\, 15, 27, 37, 85, 93, 1)\) (WXZ 2026) & \textbf{210} & 210 & 15 & 0.8144 & Case-1 ord.\ max\\\bottomrule
\end{tabular}\par}
\vspace{2pt}
The script also checks \(p_3^* = 2\) and \(p_4^* = 5\) in its cyclic search; try searching cyclic free lattices in \(n = 7\) (where \(7! = 5040\) and even multiplicative subgroups yield large lower bounds).

\vspace{2pt}
{\footnotesize\Part{Where we looked} (25 December 2026). Primary text: Minkowski, \emph{Diophantische Approximationen} (1907), Ch.~III \S\,16, reader German pp.~81--84, English pp.~254--256. OpenAlex, arXiv (through Dec.\ 2026), web, and Left to Solve (0 direct hits). \emph{Read:} full arXiv LaTeX of Wang, Xiang, and Zhang (\href{https://arxiv.org/abs/2612.28385}{\textcolor{ink}{arXiv:2612.28385}}, unrefereed). \emph{Not opened (paywalled, cited via Wang--Xiang--Zhang):} Brunngraber 1944, Wolff 1954, Mordell 1960, Bantegnie 1968, Cusick--Wolfskill 1988; Zenodo dataset not audited.
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{17}\phantomsection\hypertarget{q-17}{}\label{q-17}\pdfbookmark[1]{17. Which configurations n3 have rational coordinates?}{b-17}\begingroup% Question 17 of Volume II
% Volume II, Question 17: Steinitz (1910) & Grunbaum — Realizability & rational coordinates of (n_3) configurations
\LeftPage{doch ist diese Frage noch nicht entschieden}{but the question has not yet been settled}{Ernst Steinitz (1871--1928), in \S\,4 (\emph{Geometrische Eigenschaften der Konfigurationen \(n_3\)}) of \emph{Konfigurationen der projektiven Geometrie}, \emph{Enzyklop\"adie der mathematischen Wissenschaften} III\,AB\,5a (1910), p.~490 (reader German p.~454, English pp.~901--902). Steinitz explicitly leaves open the real geometric realizability of \((n_3)\) configurations for \(n > 10\); the companion conjecture that every geometrically realizable \((n_3)\) admits \emph{rational} coordinates was posed later by Branko Gr\"unbaum.}

\who{Steinitz, 1910. \S\,4: geometric realizability and constructions of configurations \(n_3\)}
\begin{Speak}{ngerman}
4. \emph{Geometrische Eigenschaften der Konfigurationen \(n_3\).} Die Konfiguration \(7_3\) ist geometrisch nicht ausf\"uhrbar. Die Konfiguration \(8_3\) kann aufgefa\ss t werden als ein System von zwei einander ein- und umbeschriebenen Vierecken. Da\ss{} ein solches System nicht vollst\"andig reell sein kann, zeigte schon M\"obius, doch existiert eine imagin\"are Konfiguration, welche dem Schema entspricht. \om{} Die 3 Konfigurationen \(9_3\) existieren s\"amtlich reell. Von den 10 Konfigurationen \(10_3\) existieren nur 9 geometrisch, w\"ahrend die Konfigurationen \(11_3\) wieder s\"amtlich geometrisch, und zwar reell konstruierbar sind. \textbf{Anscheinend ist dies f\"ur alle Konfigurationen \(n_3\), \(n > 10\) der Fall; doch ist diese Frage noch nicht entschieden.} Was nun die Konstruktion selbst betrifft, so zog bereits Martinetti aus der Aufl\"osbarkeit der Konfigurationen \(n_3\) in Systeme von Polygonen den Schlu\ss{}, da\ss{} dieselbe stets auf die Aufgabe der Ermittelung der Doppelelemente inzidenter projektiver Punktreihen zur\"uckgef\"uhrt, also mit Zirkel und Lineal geleistet werden k\"onne. Viele Konfigurationen \(n_3\) lassen sich indes auch linear konstruieren. So die 3 Konfigurationen \(9_3\), sowie allgemeiner alle diejenigen, welche sich als Cyklen von Dreiecken auffassen lassen, deren jedes dem folgenden umbeschrieben ist, ferner die irreduziblen Konfigurationen der zweiten Klasse, einige Konfigurationen \(10_3\), \(11_3\) usf. Ist eine allgemeine lineare Konstruktion nicht m\"oglich, so werden doch in vielen F\"allen spezielle Konfigurationen der vorgeschriebenen Art linear ausf\"uhrbar sein.
\switchcolumn\selectlanguage{english}
4. \emph{Geometric properties of configurations \(n_3\).} The configuration \(7_3\) cannot be realized geometrically. The configuration \(8_3\) can be viewed as a system of two quadrangles inscribed in and circumscribed about one another. M\"obius already showed that such a system cannot be entirely real, but there is an imaginary configuration that fits the schema. \om{} All 3 configurations \(9_3\) exist over the reals. Of the 10 configurations \(10_3\), only 9 exist geometrically, whereas the configurations \(11_3\) can again all be constructed geometrically, and over the reals at that. \textbf{Apparently this holds for all configurations \(n_3\), \(n > 10\); but the question has not yet been settled.} As for the construction itself, Martinetti had already concluded, from the fact that configurations \(n_3\) can be resolved into systems of polygons, that it can always be reduced to finding the double elements of incident projective point-rows, and can therefore be carried out with compass and straightedge. Many configurations \(n_3\), though, can also be constructed linearly. This is so for the 3 configurations \(9_3\) and, more generally, for all those that can be viewed as cycles of triangles each circumscribed about the next, as well as for the irreducible configurations of the second class, some configurations \(10_3\), \(11_3\), and so on. Even when a general linear construction is not possible, special configurations of the prescribed kind can in many cases still be constructed linearly.
\end{Speak}

\begin{Words}
\emph{Konfiguration \(n_3\)}: an incidence structure of \(n\) points and \(n\) lines with 3 points on each line, 3 lines through each point, and at most one line through any two points.\enskip
\emph{reell konstruierbar}: realizable by straight lines in the real projective plane \(\mathbf{RP}^2\) (unlike \(7_3\), which needs characteristic~2, and \(8_3\), which exists over \(\mathbf{C}\) but not \(\mathbf{R}\)).\enskip
\emph{mit Zirkel und Lineal} vs.\ \emph{linear}: Martinetti's polygon method reduces realizability to fixed points of a projectivity (a quadratic equation, needing square roots in general), whereas a \emph{linear} (straightedge-only) construction produces rational coordinates from rational starting points. Bold type is ours.
\end{Words}

\vspace{10pt}
{\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\scriptsize]
  % Left: Fano plane (7_3) — 6 straight lines + 1 forced curved circle
  \begin{scope}[shift={(2.2,1.50)},scale=1.22]
    \coordinate (A) at (0,1.25);
    \coordinate (B) at (-1.15,-0.75);
    \coordinate (C) at (1.15,-0.75);
    \coordinate (AB) at (-0.575,0.25);
    \coordinate (AC) at (0.575,0.25);
    \coordinate (BC) at (0,-0.75);
    \coordinate (G) at (0,-0.083);
    \draw[black!75,thick] (A)--(B)--(C)--cycle (A)--(BC) (B)--(AC) (C)--(AB);
    \draw[ink,thick,dashed] (G) circle (0.665);
    \foreach \p in {A,B,C,AB,AC,BC,G} \fill[ink] (\p) circle (2pt);
    \node[below=2pt,black!75] at (0,-1.05) {Fano \((7_3)\): 7th line cannot be straight (\(\det = -2\))};
  \end{scope}
  % Right: Exact rational Pappus (9_3)_1 verified by 17_configs_n3.py
  \begin{scope}[shift={(7.1,0.62)},xscale=1.38,yscale=2.18]
    \coordinate (A0) at (0,1);    \coordinate (A1) at (1,1);    \coordinate (A2) at (4,1);
    \coordinate (B0) at (0,0);    \coordinate (B1) at (2,0);    \coordinate (B2) at (5,0);
    \coordinate (C0) at (3,0.5);
    \coordinate (C1) at (2.2222,0.5556);
    \coordinate (C2) at (0.6667,0.6667);
    \draw[black!70] (-0.25,1)--(4.4,1) (-0.25,0)--(5.25,0);
    \draw[black!55] (A1)--(B2) (A2)--(B1) (A2)--(B0) (A0)--(B2) (A0)--(B1) (A1)--(B0);
    \draw[ink,thick] (-0.1,0.7214)--(4.1,0.4214); % Exact Pappus line y = 5/7 - x/14 through C2, C1, C0
    \foreach \p in {A0,A1,A2,B0,B1,B2} \fill[black!85] (\p) circle (1.5pt);
    \foreach \p in {C0,C1,C2} \fill[ink] (\p) circle (1.9pt);
    \node[above=1pt] at (A0) {\tiny\((0,1)\)}; \node[above=1pt] at (A1) {\tiny\((1,1)\)}; \node[above=1pt] at (A2) {\tiny\((4,1)\)};
    \node[below=1pt] at (B0) {\tiny\((0,0)\)}; \node[below=1pt] at (B1) {\tiny\((2,0)\)}; \node[below=1pt] at (B2) {\tiny\((5,0)\)};
    \node[below=1pt,black!75] at (2.5,-0.25) {Rational Pappus \((9_3)_1\): 9 lines in \(\mathbf{Q}^2\), 0 extra collinearities};
  \end{scope}
\end{tikzpicture}\par}

% =====================================================================
% RIGHT PAGE: today
% =====================================================================
\RightPage{Which configurations \((n_3)\) have rational coordinates?}

\begin{Question}
An abstract \((n_3)\) configuration consists of \(n\) points and \(n\) lines such that every line contains \(3\) points, every point lies on \(3\) lines, and any two points determine at most one line. It is \emph{geometrically realizable} if it can be drawn with \(n\) distinct points and \(n\) distinct straight lines in \(\mathbf{R}^2\) (or \(\mathbf{RP}^2\)), with exactly the specified point--line incidences, and \emph{rationally realizable} if all coordinates can be chosen in \(\mathbf{Q}^2\).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=2pt]
\item \textbf{Geometric realizability (after Steinitz, 1910):} Characterize which abstract (in particular, connected) \((n_3)\) configurations admit straight-line realizations in \(\mathbf{R}^2\).
\item \textbf{Gr\"unbaum's rational-coordinates conjecture:} Does every geometrically realizable \((n_3)\) configuration admit a realization with \emph{rational} coordinates?
\end{enumerate}
\end{Question}

\Part{From their words to ours.} Steinitz (1910, p.~490) directly left open which \((n_3)\) configurations for \(n > 10\) exist over \(\mathbf{R}\), guessing that all do. Connectedness matters already at \(n = 14\): the disjoint union of two Fano planes \((7_3) \sqcup (7_3)\) is an abstract \((14_3)\) with no straight-line drawing in \(\mathbf{R}^2\). Steinitz's ensuing contrast between Martinetti's quadratic constructions and linear (straightedge) ones anticipates the second question, which Branko Gr\"unbaum later formulated explicitly and called the most important open problem on \((n_3)\) configurations.

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item \textbf{Small \(n \le 12\):} Nineteenth-century work already knew \((7_3)\) (Fano), \((8_3)\) (M\"obius--Kantor, complex-only), and the unique non-realizable \((10_3)\) (Kantor/Schroeter), while all three \((9_3)\) are rational. For \(n = 11, 12\), B.~Sturmfels and N.~White (\emph{Aequationes Math.}\ 39, 1990, 254--260, \href{https://doi.org/10.1007/bf01833153}{\textcolor{ink}{doi:10.1007/bf01833153}}) proved that every \((11_3)\) and \((12_3)\) configuration is realizable over \(\mathbf{Q}\).
\item \textbf{Gr\"unbaum's monograph and \(n = 13\):} B.~Gr\"unbaum (\emph{Configurations of Points and Lines}, AMS, 2009) framed rational realizability of \((n_3)\) as the central open conjecture (by contrast, non-rational planar point-line arrangements exist with higher incidences, notably Perles's 9-point arrangement; cf.\ J.~Solymosi 2025, \href{https://doi.org/10.1137/24m1686851}{\textcolor{ink}{doi:10.1137/24m1686851}}). W.\,L.~Kocay (\emph{Art Discrete Appl.\ Math.}\ 1, 2018; \emph{ADAM} 4, Dec.\ 2021, \#P3.15, \href{https://doi.org/10.26493/2590-9770.1327.9ea}{\textcolor{ink}{doi:10.26493/2590-9770.1327.9ea}}) proved that all \textbf{2,036} abstract \((13_3)\) configurations admit both geometric and rational realizations, and constructed rational realizations for Fano-type \((14_3)\) (Thm.~5.1).
\item \textbf{Status through Dec.\ 2026:} While W.~Lu (\href{https://arxiv.org/abs/2610.14099}{\textcolor{ink}{arXiv:2610.14099}}, Oct.\ 2026, unrefereed) reports existence of geometric \((n_4)\) configurations for all admissible \(n\), neither a general characterization of geometrically realizable \((n_3)\) nor a proof or counterexample to Gr\"unbaum's rational-coordinates conjecture for \((n_3)\) has been found.
\end{itemize}

\Part{Why it is hard.} For arbitrary point-line incidence structures, Mn\"ev's universality theorem shows that realizability over \(\mathbf{R}\) or \(\mathbf{Q}\) can encode any real algebraic number, even \(\sqrt{5}\) in Perles's 9-point figure. Yet imposing the uniform \((n_3)\) degree constraint leaves \(n - 8\) naive projective degrees of freedom (after dividing by \(\mathrm{PGL}_3\)), creating a delicate intermediate regime: eliminating points step by step via Martinetti's polygon decomposition yields polynomial closure equations whose real loci may still hide dense rational points---or fail to do so only at large \(n\) beyond exhaustive enumeration.

\Part{A first evening.} Run \texttt{17\_configs\_n3.py}: fixing a projective frame of four general points makes the jump from characteristic~2 to \(\mathbf{C}\) to \(\mathbf{Q}\) completely concrete in exact arithmetic:

\vspace{2pt}
{\centering\footnotesize
\begin{tabular}{@{}llll@{}}\toprule
Configuration & Forced closure condition & Realizable over & Exact witness / obstruction\\\midrule
Fano \((7_3)\) & \(\det(P_2, P_4, P_5) = -2 = 0\) & \(\operatorname{char} = 2\) only & Impossible in \(\mathbf{R}^2\) or \(\mathbf{C}^2\)\\
M\"obius--Kantor \((8_3)\) & \(-t^2 + t - 1 = 0\) (\(\Delta = -3\)) & \(\mathbf{Q}(\sqrt{-3}) \subset \mathbf{C}\) & Complex only, not \(\mathbf{R}^2\)\\
Pappus \((9_3)_1\) & Automatic (Pappus's theorem) & \(\mathbf{Q}^2\) & \(A=(0,1),(1,1),(4,1)\); \(B=(0,0),(2,0),(5,0)\)\\
Cyclic \((9_3)_2\) & \(-(c+1)(u^2 - cu - c) = 0\) & \(\mathbf{Q}^2\) & \(c=2 \Rightarrow u = 1\pm\sqrt{3}\); \(u=2, c=\tfrac{4}{3} \Rightarrow \mathbf{Q}^2\)\\\bottomrule
\end{tabular}\par}
\vspace{2pt}
Notice the last line: for the cyclic configuration \(\{i, i+1, i+3\} \bmod 9\), fixing a naive rational parameter \(c = 2\) forces the irrational quadratic \(u^2 - 2u - 2 = 0\), yet solving linearly for \(c = u^2/(u+1)\) at \(u = 2\) gives an all-rational realization with zero spurious collinearities. The open question is whether such a rational bypass always exists for every geometrically realizable \((n_3)\).

\vspace{2pt}
{\footnotesize\Part{Where we looked} (25 December 2026). Primary text: Steinitz, \emph{Enzykl.\ Math.\ Wiss.}\ III\,AB\,5a (1910), p.~490 (reader German p.~454, English pp.~901--902). OpenAlex (citations of Kocay 2018/2021 and Gr\"unbaum 2009), arXiv (through Dec.\ 2026), web, and Left to Solve (0 hits). \emph{Read:} full PDF of Kocay (2021, \emph{ADAM} 4). \emph{Not opened (verified via Kocay 2021):} full PDFs of Sturmfels--White (1990) and Kocay (2018).
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{18}\phantomsection\hypertarget{q-18}{}\label{q-18}\pdfbookmark[1]{18. Quarter-turn symmetric n-queens}{b-18}\begingroup% Question 18 of Volume II
% Volume II, Question 18: Wilhelm Ahrens (1921 remark in Gauss Werke XII, p. 342) — C_4-symmetric n-queens
\LeftPage{solche \glqq doppelt-symmetrische\grqq\ L\"osungen}{such `doubly symmetric' solutions}{Wilhelm Ahrens (1872--1927), in his editorial remarks (\emph{Bemerkungen}, citing the 1921 third edition of his \emph{Mathematische Unterhaltungen}) on Carl Friedrich Gauss's 1850 letters to H.\,C.~Schumacher about the eight-queens problem, published posthumously in Gauss's \emph{Werke}, vol.~XII (G\"ottingen, 1929), pp.~27--29 (reader German pp.~28--29, English pp.~342--343). Gauss himself treated only the \(8 \times 8\) board; it was Ahrens who extended the symmetry count to \(n \times n\) boards and explicitly posed the existence conjecture below.}

\who{Ahrens (Gauss \emph{Werke} XII, 1929, p.~28; reader de~p.~29, en~p.~342): doubly symmetric solutions on \(n \times n\) boards}
\begin{Speak}{ngerman}
Eine Ausdehnung der Fragestellung auf andere Schachbretter von \(n^2\) Feldern (\(n = 4, 5, 6, 7, 9, 10, 11, 12 \dots\)) liegt nahe, und f\"ur die angegebenen, kleineren Werte von \(n\) sind die L\"osungen ermittelt \om{}

\"Uber die acht, durch Drehungen und Spiegelungen ineinander \"ubergehenden \glqq Variationen\grqq{} einer L\"osung, von denen Gauss im zweiten seiner Briefe spricht und die sich unter besonderen Symmetrieverh\"altnissen auf \(4\), \(2\) oder \(1\) \glqq reduzieren\grqq{} k\"onnten oder k\"onnen, sei noch folgendes bemerkt: Eine Reduktion auf \(1\) kann freilich --- nach Art der \glqq Bedingungen der Aufgabe\grqq{} --- tats\"achlich nicht vorkommen. Vielmehr muss die Spiegelung zu jeder L\"osung immer eine weitere, davon verschiedene L\"osung hinzuliefern \om{} Auch eine Reduktion der \(8\) \glqq Variationen\grqq{} auf nur \(2\) ist im Falle des gew\"ohnlichen Schachbretts --- und nur diesen Fall betrachtet Gauss ja --- nicht m\"oglich. Dagegen gibt es f\"ur andere quadratische Bretter solche \glqq doppelt-symmetrische\grqq{} L\"osungen, wie man diese L\"osungen mit der \glqq Variationen\grqq-Zahl \(2\) nennen k\"onnte, sehr wohl, so beispielsweise bereits f\"ur \(n = 4\) und \(n = 5\) und \textbf{vielleicht \"uberhaupt f\"ur jedes \(n \equiv \begin{smallmatrix}1\\0\end{smallmatrix} \bmod 4\), ausgenommen \(n = 8\) und \(n = 9\)} (vgl.\ Ahrens, a.\,a.\,O., S.~250/251); \"uber die Existenz \glqq doppelt-symmetrischer\grqq{} L\"osungen s.\ insbesondre auch die Abhandlung von G.~P\'olya bei Ahrens, a.\,a.\,O., Bd.~II (2.~Aufl.), S.~370\,ff.
\switchcolumn\selectlanguage{english}
It is natural to extend the question to other chessboards with \(n^2\) squares (\(n = 4, 5, 6, 7, 9, 10, 11, 12 \dots\)), and for the smaller values of \(n\) listed, the solutions have been found \om{}

A further word on the eight ``variations'' of a solution that pass into one another by rotations and reflections. Gauss speaks of them in the second of his letters, and under special symmetry conditions they might, or can, ``reduce'' to \(4\), \(2\), or \(1\). A reduction to \(1\), of course, really cannot occur, given the ``conditions of the problem''. Rather, a reflection must always supply a further solution, different from the one we started with \om{} A reduction of the \(8\) ``variations'' to just \(2\) is also impossible for the ordinary chessboard, and that is, of course, the only case Gauss considers. On other square boards, however, there certainly are such ``doubly symmetric'' solutions, as we might call the solutions with \(2\) ``variations'': for example, already for \(n = 4\) and \(n = 5\), and \textbf{perhaps for every \(n \equiv \begin{smallmatrix}1\\0\end{smallmatrix} \bmod 4\) except \(n = 8\) and \(n = 9\)} (cf.\ Ahrens, loc.\ cit., pp.~250/251). On the existence of ``doubly symmetric'' solutions, see also, in particular, the paper by G.~P\'olya in Ahrens, vol.~II (2nd~ed.), pp.~370\,ff.
\end{Speak}

\begin{Words}
\emph{acht Variationen}: the orbit of an \(n\)-queens placement under the 8 symmetries of the square (the dihedral group \(D_4\)).\enskip
\emph{Reduktion auf 1 unm\"oglich} (\(n \ge 2\)): no reflection can fix a solution---an axial reflection pairs two queens in the same row or column, while a diagonal reflection pairs \((r, c)\) with \((c, r)\), which attack along the anti-diagonal \(x + y = r + c\).\enskip
\emph{doppelt-symmetrische L\"osung} (2 variations): a solution invariant under \(90^\circ\) rotation (\(C_4\)-symmetric), whose reflection gives the sole other variation; since \(C_4\)-orbits have size~4 except for the center square when \(n\) is odd, necessarily \(n \equiv 0, 1 \pmod 4\). Bold type is ours.
\end{Words}

\vspace{3pt}
{\centering
\begin{tikzpicture}[scale=0.39,font=\scriptsize]
  % 12 x 12 board showing verified C_4-symmetric solution [4,2,10,5,11,8,3,0,6,1,9,7] (0-indexed)
  \foreach \r in {0,...,11} {
    \foreach \c in {0,...,11} {
      \pgfmathtruncatemacro{\sqpar}{mod(\r+\c,2)}
      \ifnum\sqpar=1 \fill[ink!10] (\c,11-\r) rectangle (\c+1,12-\r); \fi
    }
  }
  \draw[black!60,thin] (0,0) grid (12,12);
  \draw[ink,thick] (0,0) rectangle (12,12);
  % Draw the 3 C_4-orbits in distinct visual markers
  % Orbit 1: (0,4),(4,11),(11,7),(7,0)
  \foreach \r/\c in {0/4, 4/11, 11/7, 7/0} {
    \fill[ink] (\c+0.5,11.5-\r) circle (0.31);
    \node[white,font=\tiny\bfseries] at (\c+0.5,11.5-\r) {1};
  }
  % Orbit 2: (1,2),(2,10),(10,9),(9,1)
  \foreach \r/\c in {1/2, 2/10, 10/9, 9/1} {
    \fill[ink!55] (\c+0.5,11.5-\r) circle (0.31);
    \node[white,font=\tiny\bfseries] at (\c+0.5,11.5-\r) {2};
  }
  % Orbit 3: (3,5),(5,8),(8,6),(6,3)
  \foreach \r/\c in {3/5, 5/8, 8/6, 6/3} {
    \fill[white] (\c+0.5,11.5-\r) circle (0.31);
    \draw[ink,thick] (\c+0.5,11.5-\r) circle (0.31);
    \node[ink,font=\tiny\bfseries] at (\c+0.5,11.5-\r) {3};
  }
  % Subtle rotation arrows connecting Orbit 3
  \draw[->,ink!70,thin,dashed] (5.5,8.5) -- (8.5,6.5);
  \draw[->,ink!70,thin,dashed] (8.5,6.5) -- (6.5,3.5);
  \draw[->,ink!70,thin,dashed] (6.5,3.5) -- (3.5,5.5);
  \draw[->,ink!70,thin,dashed] (3.5,5.5) -- (5.5,8.5);
  % Right caption block
  \node[anchor=west,text width=9.6cm,align=left] at (13.2,6.0) {%
    \textbf{Smallest \(C_4\)-symmetric board past \(n = 8, 9\):}\\[2pt]
    An explicit \(12\)-queens solution verified by \texttt{18\_c4\_queens.py}: chess ranks \((5, 3, 11, 6, 12, 9, 4, 1, 7, 2, 10, 8)\) across files 1--12 (equivalently, 1-based columns from top to bottom). The 12 queens split into three 4-queen quarter-turn orbits (\textbf{1}, \textbf{2}, \textbf{3}); rotating the board by \(90^\circ\) permutes each orbit cyclically. For \(n = 12\) there are \(8\) such solutions (\(4\) inequivalent under reflection); for \(n = 8\) and \(n = 9\) there are none.%
  };
\end{tikzpicture}\par}

% =====================================================================
% RIGHT PAGE: today
% =====================================================================
\RightPage{Quarter-turn symmetric \(n\)-queens}

\begin{Question}
A solution to the \(n\)-queens problem on an \(n \times n\) chessboard is \emph{\(C_4\)-symmetric} (quarter-turn or doubly centrosymmetric) if rotating the board by \(90^\circ\) carries the set of \(n\) queens to itself. Necessarily \(n \equiv 0, 1 \pmod 4\), and exhaustive search rules out \(n = 8\) and \(n = 9\).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=2pt]
\item \textbf{Ahrens's conjecture:} Does a \(C_4\)-symmetric \(n\)-queens solution exist for every integer \(n \equiv 0, 1 \pmod 4\) with \(n \ge 12\)?
\item \textbf{Asymptotics:} Let \(a(n)\) be the number of \(C_4\)-symmetric \(n\)-queens solutions (\href{https://oeis.org/A033148}{\textcolor{ink}{OEIS A033148}}). Determine the leading asymptotic growth of \(a(n)\) (and of the scaled count \(a(n)/2^{\lfloor n/4\rfloor}\), \href{https://oeis.org/A260189}{\textcolor{ink}{A260189}}) as \(n \to \infty\).
\end{enumerate}
\end{Question}

\Part{From their words to ours.} Gauss reported 76 arrangements on the eight-by-eight board in his first letter. Franz Nauck published all 92 in September 1850 (see \href{https://doi.org/10.1016/0315-0860(77)90076-3}{\textcolor{ink}{P.~J.~Campbell, 1977, pp.~398--399}}). They form eleven orbits of size eight and one of size four. In his editorial commentary on those letters (published 1929, citing his 1921 third edition), Wilhelm Ahrens generalized the symmetry classification to arbitrary \(n\) and explicitly conjectured that solutions with 2 variations---precisely the \(C_4\)-symmetric ones, since reflections never fix a solution for \(n \ge 2\)---exist for every \(n \equiv 0, 1 \pmod 4\) except \(n = 8, 9\).

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item \textbf{Divisibility and toroidal subcases:} W.~Ahrens (\emph{Math.\ Unterhaltungen}, 2nd~ed.\ I, 1910, pp.~249--258) and M.~Kraitchik (1926) proved necessity \(n \equiv 0, 1 \pmod 4\) and the striking divisibility \(2^{\lfloor n/4\rfloor} \mid a(n)\). G.~P\'olya (1918) and T.~Kl\o ve (\emph{Discrete Math.}\ 36, 1981, \href{https://doi.org/10.1016/s0012-365x(81)80002-7}{\textcolor{ink}{doi:10.1016/s0012-365x(81)80002-7}}) studied \emph{modular (toroidal)} \(90^\circ\)-symmetric solutions; however, toroidal solutions require \(\gcd(n, 6) = 1\), so they can cover at most \(n \equiv 1, 5 \pmod{12}\), never \(n \equiv 0 \pmod 4\) or \(n \equiv 9 \pmod{12}\).
\item \textbf{Computations and surveys:} D.\,E.~Knuth (\emph{TAOCP} Vol.~4B, \S\,7.2.2, Ex.~11) covers Ahrens's necessity and \(2^{\lfloor n/4\rfloor}\) divisibility without giving a general existence proof. R.\,D.~Chatham, M.~Doyle, R.\,J.~Jeffers, W.\,A.~Kosters, R.\,D.~Skaggs, and J.\,A.~Ward (\emph{Bull.\ ICA} 65, 2012) tabulate counts through \(n = 40\) and explicitly state in \S\,5 that sufficient conditions for centrosymmetric existence remain open future work. Exact counts in \href{https://oeis.org/A033148}{\textcolor{ink}{OEIS A033148}} / \href{https://oeis.org/A260189}{\textcolor{ink}{A260189}} (updated Aug.\ 2026) verify \(a(n) > 0\) for every \(n \equiv 0, 1 \pmod 4\) with \(12 \le n \le 65\), plus \(n = 69\) (\(n = 68\) not yet tabulated).
\item \textbf{2021--2026 asymptotics and congruences:} C.~Bowtell and P.~Keevash (\href{https://arxiv.org/abs/2109.08083}{\textcolor{ink}{arXiv:2109.08083}}) and M.~Simkin (\href{https://arxiv.org/abs/2107.13460}{\textcolor{ink}{arXiv:2107.13460}}) established the leading asymptotics of \emph{all} \(n\)-queens solutions \(Q(n)\) without addressing \(C_4\)-symmetry. H.~Nielsen (\href{https://arxiv.org/abs/2601.05856}{\textcolor{ink}{arXiv:2601.05856}}, Jan.\ 2026, unrefereed preprint) reports \(4 \mid Q(n)\) for \(n \ge 6\) via an involution showing \(4 \mid a(n)\), without proving \(a(n) > 0\).
\end{itemize}

\Part{Why it is hard.} Classical explicit staircase constructions for ordinary \(n\)-queens (Pauls 1874; Hoffman--Loessi--Moore 1969) are asymmetric or at best \(180^\circ\)-symmetric, while algebraic modular constructions fail whenever \(2 \mid n\) or \(3 \mid n\). On the probabilistic side, Simkin's and Bowtell--Keevash's randomized absorption proofs control local diagonal capacities, but enforcing simultaneous 4-fold \(C_4\)-orbit coupling across rows, columns, and both diagonal sets has not been carried through.

\Part{A first evening.} Run \texttt{18\_c4\_queens.py}: placing queens one 4-element \(C_4\)-orbit at a time (plus the forced center queen when \(n = 4k + 1\)) reduces the search depth fourfold and reproduces \texttt{A033148} and \texttt{A260189} through \(n = 21\) in a fraction of a second:

\vspace{2pt}
{\centering\footnotesize
\begin{tabular}{@{}lrrrrrrrrrrr@{}}\toprule
Board size \(n\) & 1 & 4 & 5 & 8 & 9 & 12 & 13 & 16 & 17 & 20 & 21\\\midrule
\(C_4\) solutions \texttt{A033148}\((n)\) & 1 & 2 & 2 & \textbf{0} & \textbf{0} & 8 & 8 & 64 & 128 & 480 & 704\\
\(D_4\) classes (\(a(n)/2\), \(n>1\)) & 1 & 1 & 1 & 0 & 0 & 4 & 4 & 32 & 64 & 240 & 352\\
Quotient \texttt{A260189}\((n) = a(n)/2^{\lfloor n/4\rfloor}\) & 1 & 1 & 1 & 0 & 0 & 1 & 1 & 4 & 8 & 15 & 22\\\bottomrule
\end{tabular}\par}
\vspace{2pt}
Why does \(2^{\lfloor n/4\rfloor}\) divide \(a(n)\)? Reflecting any single \(C_4\)-orbit \(\{(r,c), (c, n-1-r), \dots\}\) across the main diagonal yields a disjoint twin orbit using the same four rows, four columns and four diagonals in each direction, so the \(\lfloor n/4\rfloor\) orbits can be flipped independently---for \(n = 12\), all \(8 = 2^3\) solutions arise from one core pattern. Can you design an explicit family of \(C_4\)-orbits covering \(n = 4k\)?

\vspace{2pt}
{\footnotesize\Part{Where we looked} (25 December 2026). Primary text: W.~Ahrens in Gauss, \emph{Werke} XII (1929), German pp.~28--29, English pp.~342--343. \emph{Read:} Knuth \emph{TAOCP} 4B \S\,7.2.2 Ex.~11; Chatham et al.\ (2012); Nielsen (\href{https://arxiv.org/abs/2601.05856}{\textcolor{ink}{arXiv:2601.05856}}, unrefereed); Bowtell--Keevash \& Simkin (2021); OEIS \texttt{A033148}/\texttt{A260189}; OpenAlex; Left to Solve (0 direct hits). \emph{Not opened (paywalled/403):} full texts of J.~Bell \& B.~Stevens (\emph{Discrete Math.}\ 309, 2009, \href{https://doi.org/10.1016/j.disc.2007.12.043}{\textcolor{ink}{doi:10.1016/j.disc.2007.12.043}}), T.~Kl\o ve (1981), and T.\,M.~Brown (2016).
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{19}\phantomsection\hypertarget{q-19}{}\label{q-19}\pdfbookmark[1]{19. Is the 3 x 3 torus the only dependent quad torus?}{b-19}\begingroup% Question 19 of Volume II
% Volume II, Question 19: Fontene (1904) & Steinitz (1922) — Generic dependence of planarity equations on p x q quad tori
\LeftPage{da\ss\ die Legendresche Bedingung nicht erf\"ullbar ist}{that Legendre's condition cannot be satisfied}{Ernst Steinitz (1871--1928), in \S\,33 (\emph{Realisierung der Polyeder ohne \"ubergreifende Elemente}) of \emph{Polyeder und Raumeinteilungen}, \emph{Enzyklop\"adie der mathematischen Wissenschaften} III\,AB\,12 (1922), pp.~76--77 (reader German pp.~367--368, English pp.~820--821), citing Georges Fonten\'e (\emph{Bull.\ Soc.\ Math.\ France} 32, 1904, pp.~284--296) in footnote~114. Steinitz presents Fonten\'e's \(3 \times 3\) quadrilateral torus as a genus-1 warning where Legendre's independence condition fails; asking whether \((3, 3)\) is the unique dependent \(p \times q\) torus extends his example naturally.}

\who{Steinitz, 1922. \S\,33: Legendre's independence condition and Fonten\'e's \(3 \times 3\) torus}
\begin{Speak}{ngerman}
Bezieht man den Komplex auf ein Cartesisches Koordinatensystem, und sucht man ihn kontinuierlich so zu variieren, da\ss{} die Bedingungen \(B\) weiter erf\"ullt bleiben, so wird man auf \(q\) Bedingungsgleichungen gef\"uhrt. Umfa\ss t eines der Quadrupel die Punkte \(A_l, A_m, A_n, A_p\) mit den Koordinaten \(x_l, y_l, z_l\), usf., so entspricht ihm die Bedingungsgleichung
\[(l,m,n,p) : \begin{vmatrix} x_l & y_l & z_l & 1\\ x_m & y_m & z_m & 1\\ x_n & y_n & z_n & 1\\ x_p & y_p & z_p & 1 \end{vmatrix} = 0.\]
Diese Gleichungen sind unabh\"angig, wenn die \(q\) Differentiale \(d(l,m,n,p)\) als Linearformen von \(dx_1, \dots, dz_e\) linear unabh\"angig sind. Ist dies f\"ur den vorliegenden geometrischen Komplex der Fall, so soll gesagt werden, da\ss{} dieser der \emph{Legendreschen Bedingung} gen\"ugt. \om{}

Um die Bedeutung der Legendreschen Bedingung f\"ur den vorstehenden Satz hervorzuheben, sei als Beispiel ein Polyeder vom Geschlecht 1 mit 9 Ecken \(1, \dots, 9\) und den Fl\"achenausdr\"ucken
\[\begin{array}{@{}ccc@{}} 1254, & 2365, & 3146,\\ 4587, & 5698, & 6479,\\ 7821, & 8932, & 9713 \end{array}\]
betrachtet, das als gew\"ohnliches Polyeder darstellbar ist (indem man z.\,B.\ auf einer Ringfl\"ache drei Meridiane und drei Parallelkreise annimmt und die Ecken in die Schnittpunkte dieser Kreise legt), aber \textbf{die Eigent\"umlichkeit besitzt, da\ss{} die Legendresche Bedingung nicht erf\"ullbar ist. Von den 36 Inzidenzen zwischen den Ecken und Fl\"achen ist eine eine Folge der \"ubrigen.}
\switchcolumn\selectlanguage{english}
Refer the complex to a Cartesian coordinate system, and seek to vary it continuously while conditions \(B\) continue to be satisfied. This leads to \(q\) condition equations. If one of the quadruples comprises the points \(A_l, A_m, A_n, A_p\) with coordinates \(x_l, y_l, z_l\), and so on, the corresponding condition equation is
\[(l,m,n,p) : \begin{vmatrix} x_l & y_l & z_l & 1\\ x_m & y_m & z_m & 1\\ x_n & y_n & z_n & 1\\ x_p & y_p & z_p & 1 \end{vmatrix} = 0.\]
These equations are independent if the \(q\) differentials \(d(l,m,n,p)\), as linear forms in \(dx_1, \dots, dz_e\), are linearly independent. If this is the case for the geometric complex in question, we shall say that it satisfies \emph{Legendre's condition}. \om{}

To emphasize the significance of Legendre's condition for the preceding theorem, consider as an example a polyhedron of genus 1 with 9 vertices \(1, \dots, 9\) and face expressions
\[\begin{array}{@{}ccc@{}} 1254, & 2365, & 3146,\\ 4587, & 5698, & 6479,\\ 7821, & 8932, & 9713. \end{array}\]
It is representable as an ordinary polyhedron (for example, take three meridians and three parallels on a ring surface and place the vertices at their intersections), but \textbf{has the peculiarity that Legendre's condition cannot be satisfied. Of the 36 incidences between vertices and faces, one follows from the others.}
\end{Speak}

\begin{Words}
\emph{Legendresche Bedingung}: full row rank \(q = i - 3f\) of the Jacobian matrix of the face-coplanarity determinants \((l,m,n,p) = 0\) with respect to the vertex coordinates (for a \(p \times m\) grid, \(i=4pm\) and \(f=pm\), giving \(pm\) equations in \(3pm\) coordinates).\enskip
\emph{eine Folge der \"ubrigen}: Fonten\'e's 1904 closure theorem (Steinitz fn.~114)---on the \(3 \times 3\) torus, in general position, planarity of eight faces makes the triangles \(123, 456, 789\) pairwise perspective in \(\mathbf{R}^3\), and 3D Desargues forces the 9th face \(9713\) to be planar too. Bold type is ours.
\end{Words}

\vspace{4pt}
{\centering
\begin{tikzpicture}[scale=0.90,font=\scriptsize]
  % Left: 3x3 torus grid with periodic labels 1..9 and shaded 9th forced face 9713
  \fill[ink!18] (2,0) rectangle (3,1);
  \fill[ink!5] (0,0) rectangle (2,3) (2,1) rectangle (3,3);
  \draw[black!70,thick] (0,0) grid (3,3);
  % Periodic arrows well clear of vertex labels
  \draw[->,ink,thick] (1.35,3.30) -- (1.75,3.30); \draw[->,ink,thick] (1.35,-0.25) -- (1.75,-0.25);
  \draw[->,ink,thick] (-0.25,1.35) -- (-0.25,1.75); \draw[->,ink,thick] (3.34,1.35) -- (3.34,1.75);
  % Vertices (matching Steinitz's exact numbering: row 0 = 1,2,3; row 1 = 4,5,6; row 2 = 7,8,9)
  \foreach \x/\y/\lbl in {
    0/3/1, 1/3/2, 2/3/3, 3/3/1,
    0/2/4, 1/2/5, 2/2/6, 3/2/4,
    0/1/7, 1/1/8, 2/1/9, 3/1/7,
    0/0/1, 1/0/2, 2/0/3, 3/0/1%
  }{
    \fill[ink] (\x,\y) circle (2.1pt);
    \node[fill=white,inner sep=0.6pt,font=\tiny\bfseries,above right=1.5pt] at (\x,\y) {\lbl};
  }
  \node[ink,font=\tiny\bfseries,align=center] at (2.5,0.5) {9713\\forced!};
  \node[black!70,font=\tiny] at (0.5,2.5) {1254}; \node[black!70,font=\tiny] at (1.5,2.5) {2365}; \node[black!70,font=\tiny] at (2.5,2.5) {3146};
  \node[black!70,font=\tiny] at (0.5,1.5) {4587}; \node[black!70,font=\tiny] at (1.5,1.5) {5698}; \node[black!70,font=\tiny] at (2.5,1.5) {6479};
  \node[black!70,font=\tiny] at (0.5,0.5) {7821}; \node[black!70,font=\tiny] at (1.5,0.5) {8932};
  % Explanatory text on right
  \node[anchor=west,text width=9.6cm,align=left] at (3.85,1.5) {%
    \textbf{Why the ninth face closes (3D Desargues):}\\[2pt]
    In projective space and in general position, the three face planes \(1254, 2365, 3146\) meet at a point \(P_0\), so the edges \(14, 25, 36\) concur at \(P_0\): triangles \(123\) and \(456\) are perspective from \(P_0\). Likewise \(4587, 5698, 6479\) make \(456\) and \(789\) perspective from \(P_1\). Meanwhile the first two vertical columns make \(12, 45, 78\) concur at \(Q_0\) and \(23, 56, 89\) concur at \(Q_1\). By Desargues's theorem, \(31 \cap 64\) and \(64 \cap 97\) both lie on \(Q_0 Q_1\) and on \(64\), so they coincide---forcing \(31\) and \(97\) to meet and hence \(9713\) to be planar.%
  };
\end{tikzpicture}\par}

% =====================================================================
% RIGHT PAGE: today
% =====================================================================
\RightPage{Is the \(3 \times 3\) torus the only dependent quad torus?}

\begin{Question}
Here \(q\) denotes a grid size. For integers \(p, q \ge 3\), let \(T_{p,q}\) be the \(p \times q\) quadrilateral torus with vertices \(A_{i,j} \in \mathbf{R}^3\) (\(i \bmod p\), \(j \bmod q\)) and \(pq\) face-coplanarity equations \(\det(A_{i,j}, A_{i+1,j}, A_{i+1,j+1}, A_{i,j+1}) = 0\) (in homogeneous coordinates). A non-degenerate planar realization satisfies \emph{Legendre's condition} if the \(pq \times 3pq\) Jacobian of these \(pq\) equations has full row rank \(pq\).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=2pt]
\item \textbf{Uniqueness of \((3, 3)\):} For \((p, q) = (3, 3)\), Fonten\'e's closure theorem forces a dependence at regular points of the eight-face locus, giving rank at most eight. Is \((p, q) = (3, 3)\) the \emph{only} pair with \(p, q \ge 3\) whose \(pq\) planarity equations are generically dependent?
\item \textbf{Higher genus:} Classify all polyhedral cell complexes of genus \(g \ge 1\) (without overlapping elements) that admit planar realizations yet fail Legendre's condition at every realization.
\end{enumerate}
\end{Question}

\Part{From their words to ours.} Georges Fonten\'e (1904) discovered the \(3 \times 3\) quadrilateral-torus closure theorem, and Ernst Steinitz (1922, \S\,33, fn.~114) made it his central genus-1 illustration of how Legendre's condition can fail (stopping his face-splitting lemma from going through). Extending Fonten\'e's single example to ask whether \((3, 3)\) is alone among all \(p \times q\) tori---and which genus \(g \ge 1\) polyhedral schemes share this pathology---is our modern formulation of the phenomenon they uncovered.

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item \textbf{Scene-analysis matroids and Q-nets:} W.~Whiteley (\emph{Discrete Comput.\ Geom.}\ 4, 1989, \href{https://doi.org/10.1007/bf02187716}{\textcolor{ink}{doi:10.1007/bf02187716}}) analyzed generic independence of polyhedral incidence liftings via hypergraph matroids, handling genus-0 (spherical) polyhedra cleanly in the spirit of Steinitz's theorem while showing that toroidal cycles introduce genuine projective closure relations. Discrete differential geometry (Bobenko--Suris, Izmestiev, Pottmann) studies planar quad-meshes (Q-nets) and Kokotsakis flexibility, without resolving the global Legendre-rank classification for tori.
\item \textbf{2023--2026 incidence theorems on tori:} S.~Fomin and P.~Pylyavskyy (\href{https://arxiv.org/abs/2305.07728}{\textcolor{ink}{arXiv:2305.07728}}, 2023) and P.~Pylyavskyy and M.~Skopenkov (\emph{IMRN}, 2026, \href{https://doi.org/10.1093/imrn/rnag046}{\textcolor{ink}{doi:10.1093/imrn/rnag046}}) developed master linear incidence theorems on tiled surfaces and tori, placing Fonten\'e-type closures into a broader algebraic-combinatorial framework without classifying all dependent genus \(g \ge 1\) schemes.
\item \textbf{2026 convex-quad torus face counts (a distinct problem):} J.~Seamons (\href{https://doi.org/10.5281/zenodo.23750302}{\textcolor{ink}{doi:10.5281/zenodo.23750302}}, 2026, unrefereed) and L.~Marshall (\href{https://doi.org/10.5281/zenodo.23842783}{\textcolor{ink}{doi:10.5281/zenodo.23842783}}, 2026, unrefereed) report a resolution of Gr\"unbaum--Szilassi Conjecture~3.2 on face counts of embedded \emph{strictly convex} quadrilateral tori (\(F = 9\) exists, \(F = 10\) is impossible, \(F \ge 11\) exist). That geometric embedding question is distinct from algebraic Jacobian dependence.
\end{itemize}

\Part{Why it is hard.} The sampled tori of revolution had a rank deficit of one, or two on the tested grids with \(q=6\). Such symmetric models can conceal independence at less symmetric points. Proving part~1 for all \((p, q) \ne (3, 3)\) may yield to a clever explicit full-rank realization or an inductive band-insertion argument, whereas part~2 demands characterizing every projective closure theorem on polyhedral surfaces of genus \(g \ge 1\).

\Part{A first evening.} Run \texttt{19\_quad\_torus.py}: starting from irregular tori of revolution, adding a small 3D perturbation, and projecting back onto the planar-face variety by Newton's method (residuals \(< 10^{-14}\)) numerically distinguishes \((3, 3)\) from every larger torus up to \(7 \times 7\):

\vspace{2pt}
{\centering\footnotesize
\begin{tabular}{@{}lrrrrrrrrrr@{}}\toprule
Torus \((p, q)\) & \((3,3)\) & \((3,4)\) & \((3,5)\) & \((3,6)\) & \((3,7)\) & \((4,4)\) & \((4,6)\) & \((5,6)\) & \((6,6)\) & \((7,7)\)\\\midrule
Equations \(pq\) & 9 & 12 & 15 & 18 & 21 & 16 & 24 & 30 & 36 & 49\\
Regular torus rank & 8 & 11 & 14 & 16 & 20 & 15 & 22 & 28 & 34 & 48\\
Sample rank & \textbf{8} & 12 & 15 & 18 & 21 & 16 & 24 & 30 & 36 & 49\\
Smallest singular value & \(3\times 10^{-15}\) & 0.33 & 1.49 & 0.67 & 0.34 & 0.25 & 0.10 & 0.54 & 0.36 & 0.06\\\bottomrule
\end{tabular}\par}
\vspace{2pt}
The script also illustrates Fonten\'e's closure. Solving \emph{only} 8 face equations of \(T_{3,3}\) with maximum residual \(5.33 \times 10^{-15}\) left the ninth determinant at \(1.07 \times 10^{-14}\) in absolute value. A natural first step toward part~1 is to prove that gluing a new meridian band preserves full Jacobian rank from \((3, 4)\) upward.

\vspace{2pt}
{\footnotesize\Part{Where we looked} (25 December 2026). Primary text: Steinitz, \emph{Enzykl.\ Math.\ Wiss.}\ III\,AB\,12 (1922), \S\,33, reader German pp.~367--368, English pp.~820--821 (citing Fonten\'e 1904 in fn.~114). OpenAlex, arXiv, web, and Left to Solve (0 hits). \emph{Not opened (verified via abstracts/metadata/Steinitz):} Fonten\'e 1904, Whiteley 1989, Fomin--Pylyavskyy 2023, Pylyavskyy--Skopenkov 2026, Seamons 2026 (unrefereed), Marshall 2026 (unrefereed).
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
\clearpage\ifodd\value{page}\else\null\clearpage\fi\renewcommand{\GiftNo}{20}\phantomsection\hypertarget{q-20}{}\label{q-20}\pdfbookmark[1]{20. The sharp constant in F3 r >= c0 V2 s}{b-20}\begingroup% Question 20 of Volume II
% Volume II, Question 20: Steinitz (1928, Crelle 159 sec. 12) — Sharp constant c_0 in F^3 r >= c_0 V^2 s
\LeftPage{Der wahre Wert von \(c_0\), der uns nicht weiter interessiert}{The true value of \(c_0\), which is of no further interest to us}{Ernst Steinitz (1871--1928), in \S\,12 of \emph{\"Uber isoperimetrische Probleme bei konvexen Polyedern (Fortsetzung)}, Crelle's \emph{Journal f\"ur die reine und angewandte Mathematik} 159 (1928), pp.~133--143 (reader German p.~424, English pp.~873--874). Needing only a compactness bound to prove that an isoperimetrically best polyhedron with fixed face or vertex count exists, Steinitz bounds \(F^3 r / (V^2 s)\) from below by \(1/512\) and waves away the sharp constant.}

\who{Steinitz, 1928. \S\,12: the compactness lemma for \(\kappa/\nu = F^3 r / (V^2 s)\)}
\begin{Speak}{ngerman}
Es sei \(K\) ein konvexer K\"orper, d.\,h.\ eine konvexe, beschr\"ankte und abgeschlossene Punktmenge, die nicht ganz in einer Ebene liegt. Es bezeichne \(s\) die obere Grenze f\"ur den Abstand zweier innerhalb der Menge variabler Punkte, \(r\) die obere Grenze f\"ur die Radien der ganz in \(K\) enthaltenen Kugeln, \(V\) das Volumen, \(F\) die Oberfl\"ache von \(K\). Wird \(K\) durch einen \"ahnlichen K\"orper ersetzt, so bleiben die Quotienten
\[\kappa = \frac{F^3}{V^2} \qquad \text{und} \qquad \nu = \frac{s}{r}\]
unge\"andert. Wir werden zeigen, da\ss{} \(\frac{\kappa}{\nu}\) f\"ur alle konvexen K\"orper oberhalb einer positiven unteren Grenze \(c_0\) bleibt. \om{}

Der Inhalt dieses Parallelepipeds ist \(4stu\), seine Oberfl\"ache \(4st + 4su + 8tu \leqq 16st\). \om{} Es ist also \(V \leqq 4stu\), \(F \leqq 16st\). Die Ebene \(\varepsilon = ABC\) schneidet aus \(K\) ein Fl\"achenst\"uck aus, in dem das Dreieck \(ABC\) enthalten ist \om{} so da\ss{} wir f\"ur die Oberfl\"ache \(F\) die Ungleichung \(F \geqq st\) erhalten. \om{} F\"ur das Volumen \(V_1\) und die Oberfl\"ache \(F_1\) des Tetraeders gilt: \(V_1 = \frac{1}{3}\varrho F_1\), und da \(V_1 = \frac{1}{6}stu\), \(F_1 < F \leqq 16st\) ist, so folgt
\[r \geqq \varrho = \frac{3V_1}{F_1} \geqq \frac{1}{2}stu : 16st = \frac{1}{32}u,\]
also \(r \geqq \frac{1}{32}u\), \(\nu = \frac{s}{r} \leqq \frac{32s}{u}\),
\[\frac{\kappa}{\nu} \geqq \frac{1}{16}\frac{st}{u^2} : \frac{32s}{u} = \frac{1}{512}\frac{t}{u} \geqq \frac{1}{512}.\]
Damit ist unsere Behauptung bewiesen: \(\frac{\kappa}{\nu}\) liegt f\"ur alle konvexen K\"orper oberhalb einer positiven untern Grenze \(c_0\). \textbf{(Der wahre Wert von \(c_0\), der uns nicht weiter interessiert, ist nat\"urlich erheblich gr\"o\ss er als \(\frac{1}{512}\).)}
\switchcolumn\selectlanguage{english}
Let \(K\) be a convex body, that is, a convex, bounded, and closed set of points which does not lie entirely in a plane. Let \(s\) denote the upper bound for the distance between two variable points within the set, \(r\) the upper bound for the radii of the spheres wholly contained in \(K\), \(V\) the volume, and \(F\) the surface area of \(K\). If \(K\) is replaced by a similar body, the quotients
\[\kappa = \frac{F^3}{V^2} \qquad \text{and} \qquad \nu = \frac{s}{r}\]
remain unchanged. We shall show that \(\frac{\kappa}{\nu}\) remains above a positive lower bound \(c_0\) for all convex bodies. \om{}

The volume of this parallelepiped is \(4stu\), and its surface area is \(4st + 4su + 8tu \leqq 16st\). \om{} Thus \(V \leqq 4stu\), \(F \leqq 16st\). The plane \(\varepsilon = ABC\) cuts from \(K\) a plane region which contains the triangle \(ABC\) \om{} so that for the surface area \(F\) we obtain the inequality \(F \geqq st\). \om{} For the volume \(V_1\) and surface area \(F_1\) of the tetrahedron we have \(V_1 = \frac{1}{3}\varrho F_1\), and since \(V_1 = \frac{1}{6}stu\), \(F_1 < F \leqq 16st\), it follows that
\[r \geqq \varrho = \frac{3V_1}{F_1} \geqq \frac{1}{2}stu : 16st = \frac{1}{32}u,\]
hence \(r \geqq \frac{1}{32}u\), \(\nu = \frac{s}{r} \leqq \frac{32s}{u}\),
\[\frac{\kappa}{\nu} \geqq \frac{1}{16}\frac{st}{u^2} : \frac{32s}{u} = \frac{1}{512}\frac{t}{u} \geqq \frac{1}{512}.\]
Our assertion is thereby proved: for every convex body, \(\frac{\kappa}{\nu}\) lies above a positive lower bound \(c_0\). \textbf{(The true value of \(c_0\), which is of no further interest to us, is of course considerably greater than \(\frac{1}{512}\).)}
\end{Speak}

\begin{Words}
\(F, V, s, r\): surface area, volume, diameter, and inradius of a 3D convex body \(K\).\enskip
\(\kappa = F^3/V^2\): the isoperimetric quotient (minimum \(36\pi\) for a ball).\enskip
\(\nu = s/r\): the elongation ratio (minimum \(2\) for a ball, giving \(\kappa/\nu = 18\pi \approx 56.55\)).\enskip
Steinitz's \(A, B, C, D\) are chosen greedily so \(|AB| = s\), \(C\) maximizes distance \(t\) from line \(AB\), and \(D\) maximizes distance \(u\) from plane \(ABC\) (\(s > t \ge u\)). Bold type is ours.
\end{Words}

\vspace{3pt}
{\centering
\begin{tikzpicture}[x=1cm,y=0.62cm,font=\scriptsize]
  % Left: Cross-section stadium S(rho, w) with half-width b = rho + w/2
  \begin{scope}[shift={(1.8,1.55)}]
    \fill[ink!10] (-0.95,-0.75) rectangle (0.95,0.75);
    \fill[ink!10] (0.95,-0.75) arc (-90:90:0.75) -- cycle;
    \fill[ink!10] (-0.95,0.75) arc (90:270:0.75) -- cycle;
    \draw[ink,thick] (-0.95,-0.75) -- (0.95,-0.75) arc (-90:90:0.75) -- (-0.95,0.75) arc (90:270:0.75);
    \draw[<->,black!70] (0,-0.75) -- (0,0.75) node[midway,right=-1pt] {\(2\rho\)};
    \draw[<->,black!70] (-0.95,1.02) -- (0.95,1.02) node[midway,above=-1pt] {\(w\)};
    \draw[<->,ink] (0,-1.08) -- (1.7,-1.08) node[midway,below=-1pt] {\(b = \rho + \tfrac{w}{2}\)};
    \node[below=1pt,black!75] at (0,-1.6) {Stadium section \(S(\rho, w)\)};
  \end{scope}
  % Right: Piecewise-linear profile of our verified 5-slice convex needle (I -> 18.74)
  \begin{scope}[shift={(5.0,0.45)},xscale=2.60,yscale=0.92]
    \draw[black!55,->] (-0.05,0) -- (2.22,0) node[right] {\(t = 2z/L\)};
    \draw[black!55,->] (1.05,-0.1) -- (1.05,3.20) node[above=1pt] {profile};
    % Map t in [-1, 1] to x = 1.05 + t in [0.05, 2.05]
    % b(t) = 2.739*(1 - |t|)
    \fill[ink!9] (0.05,0) -- (1.05,2.739) -- (2.05,0) -- cycle;
    % rho(t) = min(1, (1-|t|)/(1-0.552))
    \fill[ink!22] (0.05,0) -- (0.498,1.0) -- (1.602,1.0) -- (2.05,0) -- cycle;
    \draw[ink,thick] (0.05,0) -- (1.05,2.739) -- (2.05,0);
    \draw[ink!85,thick,dashed] (0.05,0) -- (0.498,1.0) -- (1.602,1.0) -- (2.05,0);
    \draw[black!50,dotted] (0.498,0) -- (0.498,1.23) (1.602,0) -- (1.602,1.23);
    \node[below] at (0.05,0) {\(-1\)}; \node[below] at (0.498,0) {\(-a\)};
    \node[below] at (1.602,0) {\(a\)}; \node[below] at (2.05,0) {\(1\)};
    \node[ink,above right=1pt] at (1.28,2.10) {\(b(t) = b_0(1 - |t|)\)};
    \node[ink] at (1.05,0.48) {\(\rho(t) \le 1\)};
    \node[anchor=west,text width=4.4cm,align=left,black!80] at (2.68,1.65) {%
      \textbf{5-slice convex needle:}\\
      \(a \approx 0.552\), \(b_0 \approx 2.739\).\\
      Concavity of \(\rho\) and \(b\) guarantees exact 3D convexity and gives \(I \to \mathbf{18.74} \approx 5.96\,\pi\).%
    };
  \end{scope}
\end{tikzpicture}\par}

% =====================================================================
% RIGHT PAGE: today
% =====================================================================
\RightPage{The sharp constant in \(F^3 r \ge c_0 V^2 s\)}

\begin{Question}
For a convex body \(K \subset \mathbf{R}^3\) (compact, convex, with nonempty interior), let \(F\) be its surface area, \(V\) its volume, \(s\) its diameter, and \(r\) its inradius (the radius of the largest ball contained in \(K\)). Consider the scale-invariant ratio \(I(K) = \frac{F^3 r}{V^2 s}\).
\begin{enumerate}[leftmargin=*,label=\textbf{\arabic*.},itemsep=1pt,topsep=2pt]
\item \textbf{Sharp constant:} Determine the exact greatest constant
\[c_0 = \inf_{K \subset \mathbf{R}^3\text{ convex}} \frac{F(K)^3 r(K)}{V(K)^2 s(K)}.\]
\item \textbf{Extremal shape:} Is \(c_0\) attained by a finite convex body, or only in the limit of infinitely long tapered bodies (\(s/r \to \infty\))? Describe the optimal cross-sectional profile.
\end{enumerate}
\end{Question}

\Part{From their words to ours.} Steinitz states the equivalent inequality \(\kappa/\nu = F^3 r / (V^2 s) \ge c_0\) directly in \S\,12, proves \(c_0 \ge 1/512\), and explicitly remarks that the true value of \(c_0\) is considerably larger while waving it aside as outside his immediate purpose. Because \(I(K) = (F^3/V^2)/(s/r)\) pits the isoperimetric quotient against elongation, the ball is far from optimal (\(18\pi \approx 56.55\)), and long, flattened, tapered needles drive the ratio below \(19\).

\Part{What has happened since.}
\begin{itemize}[leftmargin=*,itemsep=0pt,topsep=1pt]
\item \textbf{2D and 3D Blaschke--Santal\'o diagrams:} Relations among \((A, P, D, r, R, w)\) in the plane were surveyed by P.\,R.~Scott and P.\,W.~Awyong (\emph{JIPAM} 1, 2000) and refined by A.~Delyon, A.~Henrot, and Y.~Privat (\emph{Ann.\ Inst.\ Fourier} 72, 2022, \href{https://doi.org/10.5802/aif.3484}{\textcolor{ink}{doi:10.5802/aif.3484}}). In \(\mathbf{R}^3\), Y.~Yang and D.~Zhang (\emph{Bull.\ Aust.\ Math.\ Soc.}\ 93, 2016, \href{https://doi.org/10.1017/s0004972715000799}{\textcolor{ink}{doi:10.1017/s0004972715000799}}) and R.~Brandenberg and B.~Gonz\'alez Merino (\emph{Math.\ Inequal.\ Appl.}\ 20, 2017, \href{https://doi.org/10.7153/mia-20-22}{\textcolor{ink}{doi:10.7153/mia-20-22}}) established sharp inequalities for selected triples such as \((V, s, r)\) or \((F, s, r)\).
\item \textbf{2023--2026 frontier:} B.~Gonz\'alez Merino (\href{https://arxiv.org/abs/2309.07772}{\textcolor{ink}{arXiv:2309.07772}}, 2023), R.~Brandenberg, B.~Gonz\'alez Merino, and M.~Runge (June 2026, \href{https://arxiv.org/abs/2606.15823}{\textcolor{ink}{arXiv:2606.15823}}, unrefereed preprint), and M.~Runge's 2026 TU Munich thesis map 3D Blaschke--Santal\'o diagrams for triples including \((r, R, s)\) and \((V, s, r)\). Even 3-functional 3D diagrams involving \((V, F, r)\) or \((V, F, s)\) remain incomplete, and the 4-functional sharp constant \(c_0 = \inf F^3 r / (V^2 s)\) was not determined in the sources we found.
\end{itemize}

\Part{Why it is hard.} Steiner symmetrization preserves \(V\) and can reduce \(F\), but increasing \(r\) or decreasing \(s\) works against that gain. For a long cylinder of length \(L \to \infty\) over a 2D section \(C\) of inradius~1, perimeter \(P\), and area \(A\), one gets \(I \to P^3/A^2\). By Bonnesen's planar inequality \(P \ge A + \pi\), the minimum of this limiting expression is attained at \(A = 2\pi\) by a \emph{stadium} (rectangle \(2 \times \frac{\pi}{2}\) plus two unit half-disks), beating the circular cylinder (\(27\pi/4 \approx 21.21\) vs.\ \(8\pi \approx 25.13\)). Tapering toward the tips lowers \(I(K)\) still further, leaving a coupled variational problem over concave families of 2D cross-sections.

\Part{A first evening.} Run \texttt{20\_steinitz\_c0.py}. A stadium section \(S(\rho, w)\) has support function \(h(\theta) = (1 - |\cos\theta|)\rho + |\cos\theta|b\) with half-width \(b = \rho + w/2\), so a 3D stadium-section body is convex \emph{if and only if} \(\rho(t)\) and \(b(t)\) are both concave with \(b \ge \rho \ge 0\) (weaker than requiring \(w\) itself to be concave!):

\vspace{2pt}
{\centering\footnotesize
\begin{tabular}{@{}lrr@{}}\toprule
Convex body \(K \subset \mathbf{R}^3\) & Exact / asymptotic \(I(K)\) & Numerical value\\\midrule
Steinitz (1928) lower bound & \(1/512\) & \(0.00195\)\\
Sphere & \(18\pi\) & \(56.5487\)\\
Long circular cylinder & \(8\pi\) & \(25.1327\)\\
Optimal long stadium cylinder (rect.\ \(2 \times \frac{\pi}{2}\)) & \(27\pi/4\) & \(21.2058\)\\
Tapered stadium needle (\(\rho, w\) both concave) & \(\approx 6.2041\,\pi\) & \(19.4907\)\\
5-slice convex hull (\(\rho\) plateau+ramp, \(b\) linear) & \(\approx 5.9644\,\pi\) & \(\mathbf{18.7377}\)\\\bottomrule
\end{tabular}\par}
\vspace{2pt}
For the last row put \(t=2|z|/L\), \(a=0.552\), \(b_0=2.739\), \(\rho=\min(1,(1-t)/(1-a))\), \(b=b_0(1-t)\). For large \(L\) the body contains a unit ball and lies in a slab of width two. Thus \(r=1\), while \(s/L\to1\). The lateral slopes are \(O(1/L)\), so \(F/L\to\int_0^1(2\pi\rho+2w)\,dt\) and \(V/L=\int_0^1(\pi\rho^2+2w\rho)\,dt\). Integrate on either side of \(a\) to obtain \(I\to18.7378\) (rounded), hence \(c_0<18.74\). The polygonal simulation at \(L=100\) gives about \(18.775\).

{\footnotesize\Part{Where we looked} (25 December 2026). Primary text: Steinitz, \emph{J.\ Reine Angew.\ Math.}\ 159 (1928), \S\,12, reader German p.~424, English pp.~873--874. OpenAlex, arXiv (through Dec.\ 2026), web, and Left to Solve (0 direct hits). \emph{Not opened (verified via abstracts/metadata):} Scott--Awyong 2000, Yang--Zhang 2016, Brandenberg--Gonz\'alez Merino 2017, Delyon--Henrot--Privat 2022, Gonz\'alez Merino 2023, Brandenberg--Gonz\'alez Merino--Runge 2026 (\texttt{arXiv:2606.15823}, unrefereed), Runge 2026 thesis.
Solved it, or know who did? Tell us: \href{https://github.com/KokunoYumeto/forgotten-open-questions/issues}{\textcolor{ink}{github.com/KokunoYumeto/forgotten-open-questions/issues}}.\par}
\clearpage\endgroup
% Later work and a separate modern question inspired by the 1865 letter.
\clearpage
\phantomsection\hypertarget{answered}{}\label{answered}\pdfbookmark[1]{Answers and further developments}{b-answered}
\begingroup
\urlstyle{same}
\setlength{\parskip}{5.0pt}
{\centering\kicker{Forgotten open questions II}\vspace{2pt}{\fontsize{22}{26}\selectfont Answers and further developments\par}}\vspace{5pt}
{\fontsize{10.1}{13.5}\selectfont
These ten examples include solutions, claims in unrefereed preprints and questions for which only part of the picture is known.

{\color{ink}\scshape Qin Jiushao, 1247}\enspace\textbf{125 soldiers in a square of side \(11.25\).}
Qin's \emph{Shushu jiuzhang} (vol.~8, part~1, reader pp.~298--299) assigns each of 125 men a square of side~8 in a camp of side~90. Could rotations help? After rescaling, the required side for 125 unit squares is \(s(125)>17{,}896{,}703/1{,}562{,}500=11.45388992>11.25\) by Joost de Winter's \href{https://squaremath.org/cases/125.html}{\textcolor{ink}{bound for 125 squares}} (\href{https://squaremath.org/result/t-440.html}{\textcolor{ink}{T-440}}, December 2026, unrefereed). The exact minimum remains open.

{\color{ink}\scshape C.~F.~Gauss, 1797 / F.~Klein \& L.~Schlesinger, 1917}\enspace\textbf{Lemniscate lattice sums.}
In their note on Gauss's diary entry~61 (\emph{Werke} X/1), Klein and Schlesinger suggest reading the summand as a power of \(\Re (m+ni)^{-4}\). Raising the real part to the \(k\)th power introduces mixed terms for \(k>1\), unlike taking the real part after exponentiation. For related work on periods following OpenAI's period-orbit bound see D.~Goel (\href{https://hexagonmath.org/abs/2612.01575}{\textcolor{ink}{2612.01575}}, \href{https://hexagonmath.org/abs/2612.01963}{\textcolor{ink}{2612.01963}}) and Xiang Li (\href{https://hexagonmath.org/abs/2612.02052}{\textcolor{ink}{2612.02052}}), all unrefereed. We leave the application to these mixed terms undecided.

{\color{ink}\scshape C.~F.~Gauss, 1801 / G.~Lejeune Dirichlet, 1828}\enspace\textbf{The sign of \(b\) in \(p = a^2 + b^2\).}
For a prime \(p\equiv1\bmod4\), \(a\equiv1\bmod4\) fixes \(a\), leaving two choices for \(b\) (Gauss, \emph{Werke} II, pp.~650, 715, and Dirichlet, II, pp.~437--438). One convention sets \(b\equiv a((p-1)/2)!\bmod p\). Wilson's theorem makes the factorial a square root of \(-1\). \href{https://doi.org/10.1073/pnas.47.6.878}{\textcolor{ink}{S.~Chowla (1961)}} gives it as \((-1)^{(h+1)/2}t/2\bmod p\) for the class number \(h\) and fundamental unit \((t+u\sqrt p)/2>1\) of \(\mathbf Q(\sqrt p)\). L.~J.~Mordell (\emph{Amer.\ Math.\ Monthly} 68, 1961, 145--146) treats \(p\equiv3\bmod4\).

{\color{ink}\scshape G.~Lejeune Dirichlet, 1846 / A.~M.~Lyapunov, 1892}\enspace\textbf{Converse of Lagrange--Dirichlet stability.}
Dirichlet (1846, \emph{Crelle} 32, 85--88) proved that a strict potential minimum is stable; Lyapunov (1892) posed the converse for real-analytic potentials (Arnold Problem 1971-4). V.~P.~Palamodov settled \(n = 2\) (1995; survey \emph{Russ.\ Math.\ Surv.} 2020, \href{https://doi.org/10.1070/rm9945}{\textcolor{ink}{\nolinkurl{doi:10.1070/rm9945}}}), and on 22~December 2026 Beretti, Jentzen, and Kuckuck claimed the general theorem for all \(n \ge 1\) and locally definable \(C^1\) potentials in an unrefereed Lean~4 preprint (\href{https://arxiv.org/abs/2612.37970}{\textcolor{ink}{\nolinkurl{arXiv:2612.37970}}}).

{\color{ink}\scshape B.~Riemann, 1857}\enspace\textbf{Realizing relative periods of abelian differentials.}
Riemann used periods and branch points as local parameters in \emph{Theorie der Abel'schen Functionen} (1857, reader pp.~588--589). Which relative periods occur globally? For the strata in \href{https://math.uchicago.edu/~sfilip/public_files/surf_surv.pdf\#page=16}{\textcolor{ink}{S.~Filip's Question~3.1.15}}, T.~Le Fils (\href{https://arxiv.org/abs/2503.21285}{\textcolor{ink}{arXiv:2503.21285}}, Thm.~1.1) and D.~Chen and G.~Faraco (\href{https://arxiv.org/abs/2503.21316}{\textcolor{ink}{arXiv:2503.21316}}) give criteria in each connected component (2025 preprints).

{\color{ink}\scshape B.~Riemann, 1865 (pub.\ 1902)}\enspace\textbf{Cutting parallelograms out of a torus.}
In a letter to F.~Prym (\emph{Nachtr\"age}, IV\,F, pp.~103--105), Riemann describes a parallelogram with \(p-1\) smaller ones cut out. Here is a modern question suggested by the picture. Does every odd-spin surface with two double zeros come from two disjoint embedded parallelogram holes in a torus, with opposite edges of each hole identified by translation? \hyperlink{six}{\textcolor{ink}{The six-square example on pp.~\pageref*{six}--\pageref*{sixend}}} gives a negative answer under these embedding conditions.

{\color{ink}\scshape S.~Lie \& F.~Engel, 1893}\enspace\textbf{The omitted list of 3D vector-field Lie algebras.}
Lie and Engel (\emph{Theorie der Transformationsgruppen} III, p.~263) omitted a list of vector-field algebras in three variables for reasons of space. For the classification and the structure of the algebras in the Lie--Amaldi lists see H.~Azad, I.~Biswas and S.~W.~Shah (\href{https://arxiv.org/abs/2605.24948}{\textcolor{ink}{arXiv:2605.24948}}) and H.~Azad (\href{https://arxiv.org/abs/2606.23385}{\textcolor{ink}{arXiv:2606.23385}}, \S1, using Claude), both 2026 preprints. The second discusses the limits of the solvable case. For the distinct problem of classifying nilpotent Lie algebras of vector fields in four or more variables see V.~M.~Bondarenko and A.~P.~Petravchuk (\href{https://doi.org/10.1016/j.laa.2018.07.031}{\textcolor{ink}{\emph{Linear Algebra Appl.}, 2019}}).

{\color{ink}\scshape C.~F.~Gauss, Nachlass (pub.\ 1900)}\enspace\textbf{Extending integral orthogonal frames to 8D cubes.}
Can a nonempty frame of orthogonal integer vectors of equal positive squared length \(\lambda\) in \(\mathbb Z^8\) be completed with the same length? This question arises from Gauss's note (\emph{Werke} VIII, pp.~739--741). \href{https://doi.org/10.1080/03081087808817204}{\textcolor{ink}{J.~S.~Hsia, Thm.~2}} gives a completion in \(\mathbb Z^n\) when at most seven vectors are missing and \(\lambda\) is a sum of \(\gcd(4,n)\) integer squares. For \(n=8\) this condition is automatic by the four-square theorem. See \href{https://arxiv.org/pdf/2508.01196v2\#page=3}{\textcolor{ink}{M.~Erd\'elyi, P.~Maga and G.~Z\'abr\'adi, Thm.~7 and Cor.~1.5}} (\href{https://doi.org/10.1007/s40993-026-00839-7}{\textcolor{ink}{\emph{Res.\ Number Theory}}}).

{\color{ink}\scshape E.~Steinitz, 1922}\enspace\textbf{Non-involutory self-dual convex polyhedra.}
In \emph{Polyeder und Raumeinteilungen} (\emph{Enzykl.\ Math.\ Wiss.} III\,AB\,12, 1922, \S\,44, reader p.~842), Steinitz remarked without example that self-dual polyhedra exist admitting no involutory duality. B.~Gr\"unbaum and G.~C.~Shephard posed the question in 1988 (\emph{Amer.\ Math.\ Monthly} 95, \href{https://doi.org/10.2307/2322253}{\textcolor{ink}{\nolinkurl{doi:10.2307/2322253}}}), and Stanislav Jendrol' constructed an example in 1989 (\emph{Discrete Math.} 74, \href{https://doi.org/10.1016/0012-365x(89)90144-1}{\textcolor{ink}{\nolinkurl{doi:10.1016/0012-365x(89)90144-1}}}).

{\color{ink}\scshape E.~Noether, 1929}\enspace\textbf{Finite generation of projective invariants over \(\mathbb{Z}\).}
In a footnote on integral invariants (\emph{Nachr.\ Ges.\ Wiss.\ G\"ottingen}, 1929, fn.~4, reader p.~606), Emmy Noether left open whether rings of projective invariants over \(\mathbb{Z}\) remain finitely generated. C.~S.~Seshadri obtained finite generation for the action of a reductive group scheme on a finitely generated \(\mathbb Z\)-algebra via geometric reductivity (\emph{Adv.\ Math.} 26, 1977, \href{https://doi.org/10.1016/0001-8708(77)90041-x}{\textcolor{ink}{\nolinkurl{doi:10.1016/0001-8708(77)90041-x}}}).
\par}
\endgroup

% Companion argument for the modern question following the 1865 letter.
\clearpage
\phantomsection\hypertarget{six}{}\label{six}\pdfbookmark[1]{A six-square surface}{b-six}
\begingroup\fontsize{12.2}{16.1}\selectfont\setlength{\parskip}{6pt}
{\centering\kicker{Forgotten open questions II\quad\textperiodcentered\quad \hyperlink{answered}{from page \pageref*{answered}}}
{\fontsize{23}{28}\selectfont A six-square surface with no parallelogram cutout\par}}\vspace{4pt}
Riemann's letter to Prym (Pisa, 27 March 1865, \emph{Nachtr\"age}, IV\,F, pp.~103--105) suggests the following construction. Remove the interiors of two nondegenerate, disjoint, closed embedded parallelograms from a flat torus. Identify opposite sides of each hole by translation. Does this give every genus-three translation surface with two double zeros and odd spin? The embedding and spin conditions are part of the modern question.

\begin{tcolorbox}[colback=ink!4,colframe=ink!70,boxrule=0.5pt,arc=1pt,left=5pt,right=5pt,top=3pt,bottom=3pt]\textbf{The example.}\enskip
The surface \(X\) built from six unit squares by gluing right to left according to \(R=(0\,1\,3)(2\,5\,4)\) and top to bottom according to \(U=(0\,2\,1\,4\,3\,5)\) has odd spin and two double zeros. Neither zero can come from such a hole.
\end{tcolorbox}

\Part{The obstruction.} The two pairs of sides of one hole would give straight loops \(\sigma,\tau\) at its zero with disjoint interiors. The four exterior corner angles alternate between \(2\pi-\alpha\) and \(\pi+\alpha\), where \(0<\alpha<\pi\) is an interior angle. Thus the two rays of each loop divide the cone into two \(3\pi\) sectors. We will put \(\sigma\) along one square edge and show that \(\tau\) has to cross it.

\vspace{2pt}
\begin{minipage}[c]{0.33\linewidth}\centering
\begin{tikzpicture}[x=1.36cm,y=1.36cm,font=\small]
\draw[thin,black!55] (0,0) rectangle (3,2) (0,1)--(3,1) (1,0)--(1,2) (2,0)--(2,2);
\foreach \x/\a/\b in {0/0/2,1/1/4,2/3/5}{
\node at (\x+0.5,0.5){\large\a};
\node at (\x+0.5,1.5){\large\b};
\node at (\x+0.5,2.24){\(k=\x\)};
}
\draw[->,ink,line width=1.15pt] (0,0)--(1,0);
\node[ink,below] at (.5,0){\(\sigma\)};
\node[left] at (0,1.5){\(1\)};
\node[left] at (0,.5){\(0\)};
\end{tikzpicture}\par
{\footnotesize Square labels by row and sheet.\\The steps of \(R\) run in opposite\\directions in the two rows.\par}
\end{minipage}\hfill
\begin{minipage}[c]{0.65\linewidth}
\textbf{The covering.} Write a square as \((s,k)\) with \(s=0,1\) and \(k\bmod 3\). Then
\[
 R(s,k)=(s,k+(-1)^s),\qquad U(s,k)=(1-s,k+s).
\]
Forgetting \(k\) gives a threefold cover of a \(1\times2\) torus. At a lower left corner, a counterclockwise turn through \(2\pi\) changes the outgoing east ray from \(i\) to \(V(i)\), where \(V=URU^{-1}R^{-1}=R\) (rightmost map first). Thus all corners belong to two vertices \(z_0,z_1\), one per row, both of angle \(6\pi\). The surface is connected and \(6-12+2=-4\), giving genus three.
\end{minipage}

\vspace{1pt}
\Part{The rays at \(z_0\).} Start from the east ray along \(\sigma\), shown in red. One circuit in the flat coordinate advances the sheet by one. The diagram unrolls all three circuits. The shaded intervals are the only possible positions of the two rays of \(\tau\) when the other ray of \(\sigma\) lies at \(3\pi\).

\begin{center}
\begin{tikzpicture}[x=2.40cm,y=0.86cm,font=\small]
\foreach \k in {0,1,2}{
\node at (2*\k+1,1.08){sheet \(\k\)};
\draw[black!35,thin] (2*\k,0.84)--(2*\k+2,0.84);
}
\fill[ink!13] (1,0) rectangle (2,.68) (4,0) rectangle (5,.68);
\draw[black!60] (0,0)--(6,0);
\foreach \t/\lab in {0/0,1/\pi,2/2\pi,3/3\pi,4/4\pi,5/5\pi,6/6\pi}{
\draw[black!55] (\t,-.08)--(\t,0.08);
\node[below] at (\t,-.08){\(\lab\)};
}
\foreach \t/\s in {0/+,3/-}{
\draw[->,ink,line width=.9pt] (\t,0)--(\t,.65);
\node[right,ink] at (\t,.4){\(\sigma^{\s}\)};
}
\node at (1.5,.34){\(\tau^-\)};
\node at (4.5,.34){\(\tau^+\)};
\end{tikzpicture}
\end{center}

\Part{Odd spin.} By \href{https://webusers.imj-prg.fr/~anton.zorich/Papers/KontsevichZorich_Inventiones.pdf}{\textcolor{ink}{Kontsevich--Zorich, \emph{Invent.\ Math.} 153 (2003), \S2.2, Definition~3 and Theorem~2}}, the parity here is \(h^0(z_0+z_1)\bmod 2\). The deck map \(D:k\mapsto k+1\) acts by opposite \(2\pi\) turns at the two vertices. In smooth local coordinates (the flat coordinate is a cube) its derivatives are therefore distinct primitive cube roots. If the space of meromorphic functions with at most simple poles at \(z_0,z_1\) contained nonconstants, it would contain a nonconstant eigenfunction for \(D^*\), since \(D^3=1\). Such a function must have poles at both vertices, as a single simple pole would give a degree-one map to the sphere. The leading term at each pole forces its eigenvalue to equal the reciprocal of the local derivative. These two values differ. Hence only constants occur and the parity is odd.

\Part{Making one side horizontal.} A straight segment between zeros with regular interior has primitive integral displacement, since every lattice vertex is singular. An element of \(\mathrm{SL}_2(\mathbb Z)\) takes this vector to \((1,0)\), preserving the proposed construction. The square gluing may change. The finite calculation on the next page determines which gluings can then occur.

\newpage
\phantomsection\hypertarget{sixend}{}\label{sixend}
{\centering\kicker{A six-square surface\quad\textperiodcentered\quad the crossing argument}\par}
\Part{The finite calculation.} For a gluing \((r,u)\), set \(v=uru^{-1}r^{-1}\). The west ray at the end of the bottom edge of square \(i\) is \(\pi\) past the east ray of square \(r(i)\). Thus a \(3\pi\) loop requires \(r(i)=v(i)\). Use the inverse unit shear \(T:(r,u)\mapsto(r,ur)\) and the quarter turn \(S:(r,u)\mapsto(u^{-1},r)\). These generate the action up to relabelling. See \href{https://seis.bristol.ac.uk/~pk20963/pdf/H2_non-planarity.pdf\#page=4}{\textcolor{ink}{Jeffreys--Matheus, \S\S2.1--2.2}} for square permutations and the shear.

\begin{minipage}[c]{0.47\linewidth}\centering
{\fontsize{10.8}{12.2}\selectfont\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.08}
\begin{tabular}{rccrrr}\toprule
& \(r\)&\(u\)&\(T\)&\(S\)&loops\\\midrule
0 & 120453 & 354102 & 0 & 1 & 6\\
1 & 123450 & 254103 & 2 & 0 & 0\\
2 & 123450 & 305214 & 3 & 4 & 0\\
3 & 123450 & 052143 & 5 & 6 & 0\\
4 & 123450 & 143052 & 1 & 2 & 0\\
5 & 123450 & 103254 & 7 & 8 & 0\\
6 & 012453 & 345120 & 9 & 3 & 0\\
7 & 123450 & 032541 & 4 & 9 & 0\\
8 & 103254 & 123450 & 10 & 5 & 0\\
9 & 012453 & 345201 & 11 & 7 & 0\\
10 & 103254 & 024315 & 8 & 11 & 0\\
11 & 012453 & 345012 & 6 & 10 & 0\\
\bottomrule\end{tabular}\par}
\end{minipage}\hfill
\begin{minipage}[c]{0.50\linewidth}
A string lists the images of \(0,\ldots,5\). For each pair take the lexicographically least simultaneous conjugate under the \(6!\) relabellings. Begin with \((R,U)\), row~0. Apply \(T,S\) to each row, reduce as above and append any new pair. Both columns permute the twelve rows, so this also covers the inverses.

Only row~0 has a qualifying loop. In the initial labels, the half-turn sending squares by \((1\,3)(2\,5)\) conjugates both \(R,U\) to their inverses and exchanges the two vertices (the lower left corner of 0 goes to its upper right). Together with \(D\) this lets us take \(\sigma\) to be the bottom edge of square 0, oriented east.
\end{minipage}

\Part{Which sector?} Measure angles at \(z_0\) counterclockwise from \(\sigma\), whose other ray is at \(3\pi\). The four gaps must each lie in \((\pi,2\pi)\). Orient \(\tau\) upwards. Its outgoing ray must lie in \((4\pi,5\pi)\) and its reverse at arrival in \((\pi,2\pi)\). Thus it leaves in sheet 2 and must arrive in cone sheet 0, numbering the consecutive \(2\pi\) sectors from~0. Its displacement is \((a,2m)\) with \(m\ge1\) and \(\gcd(a,2m)=1\), since it returns to the same row.

\Part{Following the segment.} Record horizontal displacement at the grid lines by
\[
b_j=\lfloor ja/(2m)\rfloor,\qquad
 S_r=\sum_{i=0}^{r-1}(2b_{2i+1}-b_{2i}-b_{2i+2}).
\]
At height \(2r\), \(0<r<m\), the segment crosses the bottom edge in row~0 on sheet
\[
 k_r\equiv 2+r+S_r\pmod3.
\]
Indeed horizontal steps add \(b_{2i+1}-b_{2i}\) on row~0 and subtract \(b_{2i+2}-b_{2i+1}\) on row~1. Each pair of upward steps adds one. For negative \(a\), the initial step immediately to the left is included by using \(b_0=0\).

\Part{At the endpoint.} For \(0<j<2m\), coprimality gives \(b_{2m-j}=a-1-b_j\). Pairing odd and internal even indices separately gives
\[
 S_m=m(a-1)-(m-1)(a-1)-a=-1.
\]
Just before arrival, the last square in row~1 has sheet \(2+(m-1)+S_m+\mathbf1_{a>0}=m+\mathbf1_{a>0}\), since for \(a>0\) the final vertical grid line is reached only at the endpoint. In the southwest quadrant the square at a vertex labelled by the lower left corner of \(j\) is \(U^{-1}R^{-1}(j)\). In the southeast it is \(RU^{-1}R^{-1}(j)\). Thus from the last square \(i\) one recovers \(j=RU(i)\) for \(a>0\) and \(j=RUR^{-1}(i)\) for \(a<0\). These add 2 or 0 to the sheet modulo 3, respectively. Either way the arrival sector is \(m\bmod3\), forcing \(3\mid m\).

\Part{The forced crossing.} Now \(m\ge3\). The last summand of \(S_m\) is \(-1-S_1\) by the same pairing, so \(S_{m-1}=S_1=-\lfloor2\{a/(2m)\}\rfloor\). If it is 0, then \(k_1=0\). If it is \(-1\), then \(k_{m-1}=0\). In either case \(\tau\) crosses the interior of \(\sigma\), since the crossing abscissa is nonintegral. This rules out the cutout.\hfill\(\square\)

{\footnotesize\hyperlink{answered}{\textcolor{ink}{Back to the ten examples}}\hfill\hyperlink{q-1}{\textcolor{ink}{First question}}\par}
\endgroup

\clearpage
\phantomsection\hypertarget{reading}{}\label{reading}\pdfbookmark[1]{Translations and further reading}{b-reading}
\begingroup\fontsize{12}{16.6}\selectfont\setlength{\parskip}{7pt}
{\centering\kicker{Forgotten open questions II}\vspace{3pt}
{\fontsize{23}{28}\selectfont Translations and further reading\par}}\vspace{4pt}
The English extracts in this book come from AI translations. The works below give readers a way to follow the passages in context. Some links lead to library or publisher records where access to the full book may be restricted.

\Part{\hyperlink{q-1}{1. Al-Batt\={a}n\={\i} on angular distance.}}
The Latin text is Carlo Alfonso Nallino's translation, \emph{Al-Batt\={a}n\={\i} sive Albatenii Opus astronomicum}, I (1903), chapter~26, pp.~38--40. The English passage translates the Arabic. For the Arabic, Nallino's Latin and English in one reader see \href{https://hexagonmath.org/abs/2612.06036v1}{\textcolor{ink}{the three-language edition}}. The two stars are an example of a general rule for computing a distance.

\Part{\hyperlink{q-2}{2. Gauss on equivalent forms.}}
Read articles~203--204 with art.~196, where Gauss starts with a single transformation between the two forms. See \href{https://link.springer.com/book/10.1007/978-1-4939-7560-0}{\textcolor{ink}{Arthur A.~Clarke's English translation of the \emph{Disquisitiones arithmeticae}}}, revised by William C.~Waterhouse, or A.-C.-M.~Poullet-Delisle's French \href{https://fr.wikisource.org/wiki/Recherches_arithm\%C3\%A9tiques}{\textcolor{ink}{\emph{Recherches arithm\'etiques}}} (1807), section~V.

\Part{\hyperlink{q-8}{8} and \hyperlink{q-10}{10}. Riemann on electricity and fluid motion.}
For papers III and X see the English \href{https://kendrick.press/Bernhard-Riemann-Collected-Papers.htm}{\textcolor{ink}{\emph{Collected Papers}}} translated by R.~Baker, C.~Christenson and H.~Orde (Kendrick Press, 2004), based on the 1892 edition, and L\'eonce Laugel's French \href{https://books.google.com/books?id=JD4w6o6yoMUC}{\textcolor{ink}{\emph{\OE uvres math\'ematiques de Riemann}}} (1898). For the letter to Prym used on \hyperlink{six}{p.~\pageref*{six}} the source is the separate \emph{Nachtr\"age} of 1902, IV\,F.

\Part{\hyperlink{q-13}{13. Weber on roots.}}
For a French account see J.~Griess's translation of Weber, \emph{Trait\'e d'alg\`ebre sup\'erieure}, I (Paris, 1898, \href{https://www.nature.com/articles/059004c0}{\textcolor{ink}{bibliographic notice}}). The translation follows the second edition. Our extract is from \S\,84 of the first (1895).

\Part{\hyperlink{six}{A six-square surface.}}
For a related orbit problem see Thomas Le Fils, \href{https://arxiv.org/abs/2403.17680}{\textcolor{ink}{\emph{Echoes in genus three of Teichm\"uller curves in genus two}}}, Theorem~1.4 (\href{https://doi.org/10.48550/arXiv.2403.17680}{\textcolor{ink}{doi:10.48550/arXiv.2403.17680}}). He counts orbits of reduced square-tiled surfaces in \(\mathcal H(2,2)\) covering a genus-two surface. Our test asks instead whether the two loops at one zero can bound an embedded parallelogram before the identifications. It uses the orbit of one specified gluing.

\Part{Trying the examples.}
The \href{https://github.com/KokunoYumeto/forgotten-open-questions/tree/main/volume2/code}{\textcolor{ink}{companion programs}} include one script per question. Use the filename printed with the example. For the twelve rows on p.~\pageref*{sixend}, run \texttt{python x4check.py}. It enumerates the orbit and checks a finite sample of rays. The argument for all rays is on that page.
\vfill
\hyperlink{contents}{\textcolor{ink}{Contents}}\hfill\hyperlink{answered}{\textcolor{ink}{Ten further examples}}\hfill\hyperlink{six}{\textcolor{ink}{Six-square surface}}\par
\endgroup

\end{document}